\documentclass[11pt,a4paper]{article}

\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=23pt,headsep=8mm]{geometry}
\usepackage{microtype,booktabs,enumitem,xcolor}
\usepackage{tikz}
\usepackage{fancyhdr,titlesec}
\usepackage[bookmarksnumbered=true,linktoc=all]{hyperref}
\usepackage{bookmark,needspace}
\usetikzlibrary{arrows.meta}
\usepackage{array}
\definecolor{accent}{HTML}{155967}
\definecolor{ink}{HTML}{182D38}
\definecolor{grayline}{HTML}{AABCC0}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={Low-Complexity Coding, the Continuum Function, and Definable Structures},
  pdfsubject={Set forcing, hereditary structures and large cardinals},
  pdfauthor={Serafim Batzoglou},pdfkeywords={forcing, continuum, definability, Suslin trees, singular cardinals, stationary almost disjoint families}}
\setlist{leftmargin=2em,topsep=4pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{accent}{\thesection.}}{.5em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.45em}{}
\titlespacing*{\section}{0pt}{15pt plus 4pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{11pt plus 3pt minus 1pt}{4pt}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{grayline}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\small\thepage}\renewcommand{\headrulewidth}{0pt}}
\newtheoremstyle{statement}{6pt plus 2pt}{6pt plus 2pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{statement}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}

\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\CH}{\mathsf{CH}}
\newcommand{\Ord}{\mathrm{Ord}}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\AAp}{\mathbb A}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\RR}{\mathbb R}
\newcommand{\JJ}{\mathbb J}
\newcommand{\TT}{\mathbb T}
\newcommand{\forces}{\Vdash}
\newcommand{\name}[1]{\dot{#1}}
\newcommand{\restr}{\mathbin{\upharpoonright}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\DeclareMathOperator{\otp}{otp}

\DeclareMathOperator{\cf}{cf}
\DeclareMathOperator{\Fn}{Fn}
\DeclareMathOperator{\Add}{Add}
\DeclareMathOperator{\val}{val}
\newcommand{\readbit}{\mathsf{Read}}
\newcommand{\ksel}{\mathsf{Key}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}

\newcommand{\pow}{\mathcal P}
\newcommand{\ns}{\mathrm{NS}}
\newcommand{\Vtx}{\mathcal V}
\newcommand{\TreeFam}{\mathcal T}
\newcommand{\gr}{\operatorname{graph}}
\newcommand{\SegRange}{\mathcal I}
\newcommand{\headerline}[1]{\par\addvspace{7pt}\noindent{\bfseries\color{ink}#1.}\enspace\ignorespaces}
\newcommand{\guideentry}[2]{\noindent\hyperref[#1]{\makebox[1.65em][l]{\ref*{#1}.}#2}\nobreak\hfill\pageref{#1}\par}
\title{Low-Complexity Coding, the Continuum Function, and Definable Structures}
\author{Serafim Batzoglou}
\date{27 December 2026}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.5em}\setlength{\rightmargin}{1.5em}}\item\small\noindent\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}
\begin{document}
\thispagestyle{firstpage}
\pdfbookmark[1]{Title and abstract}{title}
\noindent{\small\color{accent}\textsc{Set theory}\hfill Version 3\quad 27 December 2026}\par
\vspace{2pt}
\noindent{\color{accent}\rule{\linewidth}{.75pt}}\par
\vspace{9pt}
{\centering\fontsize{19.4}{23.6}\selectfont\bfseries\color{ink}
Low-Complexity Coding, the Continuum Function,\\[2pt]
and Definable Structures\par}
\vspace{7pt}
{\centering\large\href{https://orcid.org/0009-0009-1513-8452}{Serafim Batzoglou}\par}
\vspace{3pt}
{\centering\small Developed with OpenAI Codex\par}
\vspace{5pt}
\begin{abstract}
Can one count all the reals without ever quantifying over a set
large enough to contain them? The difficulty is to prove an upper
bound. The sets of hereditary size less than \(\aleph_3\) form
a structure \(H(\aleph_3)\) containing every ordinal position on
a list of length \(\aleph_3\), though it cannot contain the list.
We give a rule for checking one entry at a time. If every real
occurs and any two witnesses at the same position give the same
real, there are at most \(\aleph_3\) reals.

We express both bounds by one parameter-free \(\Pi_2\) sentence,
of the form \emph{for every \ldots\ there exists \ldots} followed
by tests confined to given sets. We prove in ZFC that the sentence
implies \(2^{\aleph_0}=\aleph_3\) and that forcing can make it true.
This answers a question of Asper\'o and Schindler.

For each fixed finite \(n\ge3\) a corresponding sentence implies
\(2^\nu=\aleph_n\) for every infinite cardinal \(\nu<\aleph_n\).
A different construction gives one parameter-free \(\Pi_2\)
sentence over \(H(\aleph_{\omega+1})\) determining infinitely many
values at once, including the value at the first singular cardinal.
\[
       2^{\aleph_0}=2^{\aleph_1}=\cdots=2^{\aleph_\omega}
                 =\aleph_{\omega+1}.
\]
We can force this sentence over any model of ZFC, allowing
preliminary collapses. Under the continuum hypothesis we can preserve
all cardinals and cofinalities exactly when the last equality already holds.

What if we cannot ask for a witness? In separate forcing extensions
we construct a family of \(2^{\aleph_1}\) stationary subsets of
\(\omega_1\) with countable pairwise intersections. Each member
encodes its own evidence. Only universal set quantifiers, bounded
tests and the parameter \(\omega_1\) are needed to define the family.
This answers a question of L\"ucke and M\"uller for large cardinals
that preclude the corresponding existential definition.
\end{abstract}

\section{Introduction}\label{sec:intro}

Write \(H(\lambda)\) for the sets whose transitive closures have
size less than \(\lambda\), and identify reals with subsets of
\(\omega\). Consider the following assertion in \(H(\aleph_3)\).
\[
            \forall Y\ \exists x\ (x\subseteq\omega\land x\notin Y).
\]
It says exactly that there are at least \(\aleph_3\) reals.
If there were fewer, we could take \(Y\) to be the set of all reals.
Conversely, every candidate \(Y\) has size at most \(\aleph_2\).

Now suppose we could also ask, for each ordinal \(b\) in the
structure, for a real \(x\) and evidence \(w\) that \(x\) belongs
at position \(b\). The crucial test compares \emph{two} proposed
answers. From \(R(b,x,w)\) and \(R(b,x',w')\) we must get \(x=x'\).
The evidence may differ. With a further demand that every real
appear somewhere, we obtain a surjection in the surrounding universe.
Its domain consists of exactly the ordinals below \(\aleph_3\).
Neither the domain nor the surjection belongs to the structure.

The test \(R\) must be bounded. In the whole sentence, after a
universal block and an existential block, every quantifier must
range over a set already in hand. Such a sentence is called
\(\Pi_2\). We use only equality and membership. Even the cardinals
used to interpret the evidence have to be identified internally.

\Needspace{10\baselineskip}
\subsection{The finite heights and the first singular cardinal}
We identify cardinals with their initial ordinals, writing
\(\omega_\alpha\) and \(\aleph_\alpha\) for the same object.
Asper\'o and Schindler~\cite[Question~5.3]{AS} ask for a \(\Pi_2\)
sentence over \(H(\omega_3)\) implying in \(\ZFC\) that the continuum
is \(\aleph_3\), with forceability provable from a reasonable
large-cardinal axiom. The question arises from the consequences of
forcing axioms at this level of complexity. The implication must
hold wherever the sentence is true. To establish forceability
we exhibit an order such that adjoining a generic filter makes
the sentence true. We prove both assertions in \(\ZFC\) alone.

\begin{mainthm}\label{thm:main}
For each fixed finite \(n\ge3\) there is a parameter-free \(\Pi_2\)
sentence \(\sigma_n\) in the language of membership for which
\(\ZFC\) proves both of the following.
\begin{enumerate}
\item If \(H(\omega_n)\models\sigma_n\), then
\[
             2^{\aleph_0}=2^{\aleph_1}=\cdots=2^{\aleph_{n-1}}=\aleph_n .
\]
\item There is a set forcing \(\mathbb S\) such that
\(\mathbf 1_{\mathbb S}\forces H(\omega_n)\models\sigma_n\).
\end{enumerate}
\end{mainthm}

The construction of the formula from \(n\) is effective. The forcings
are separate for different \(n\), and all cardinals in the forcing
conclusion are computed in the extension. The preliminary adjustment
of cardinal arithmetic can collapse larger ground cardinals. All
subsequent steps preserve the cardinals of the adjusted ground.
No large-cardinal hypothesis is used for Theorem~\ref{thm:main}.

The case \(n=3\) uses precisely~\eqref{eq:actual}, with the graph of
Definition~\ref{def:graph} and all six clauses of Section~\ref{sec:logic}.
Section~\ref{sec:lean} describes the Lean verification.

\headerline{What happens at the limit}
In Theorem~\ref{thm:main} the list actually covers every subset
of \(\aleph_{n-1}\). The upper bound at the top and the lower bound
at the bottom determine all the intermediate powers by monotonicity.
Can one sentence control an \emph{infinite} interval this way?
The first singular cardinal \(\aleph_\omega=\sup_{n<\omega}\aleph_n\)
cannot be the continuum, by K\"onig's theorem.
At its successor Theorem~\ref{thm:singular} gives a single
parameter-free \(\Pi_2\) sentence over \(H(\aleph_{\omega+1})\)
implying
\[
                 2^{\aleph_0}=2^{\aleph_1}=\cdots
                     =2^{\aleph_\omega}=\aleph_{\omega+1}.
\]
One can force it over any ground, possibly collapsing cardinals
first. Under \(\CH\), preservation of all cardinals and cofinalities
is possible precisely when \(2^{\aleph_\omega}=\aleph_{\omega+1}\)
in the ground.

If \(2^{\aleph_n}=2^{\aleph_0}\) for every finite \(n\), the same
holds at the limit. A subset of \(\aleph_\omega\) is determined
by its countably many restrictions, and
\((2^{\aleph_0})^{\aleph_0}=2^{\aleph_0}\). The problem is to
enforce the equalities in the first place. The finite sentences
prescribe different continua. Their proof passes from each
regular cardinal to its successor. No such step reaches
\(\aleph_\omega\), and the rule for reading the top table
requires regularity there.

We list the subsets of \(\aleph_\omega\) directly, putting the
positions on branches of a tree of height \(\omega_1\) with
countable levels. How can a branch say where it occurs on the
list? For a position \(b\), record comparisons in a short enumeration
of its predecessors. These comparisons recover the order type \(b\).
One comparison takes just three branches, one for \(b\) and
two for indices in the enumeration. Four suffice to read a bit
of a tree relation used to recover the entry. The proof must also exclude
every unintended branch, even after the forcing that writes the list.

\subsection{A test for countable ordinals}

In Sections~\ref{sec:logic}--\ref{sec:cohen} write
\begin{equation}\label{eq:heights}
 \begin{gathered}
 m=n-1,\qquad r_i=\omega_i\quad(0\le i\le m+1),\\
 \mu=r_1=\omega_1,\qquad \kappa=r_2=\omega_2,\qquad
 K=r_m,\qquad \lambda=K^+=\omega_n,\qquad H=H(\lambda).
 \end{gathered}
\end{equation}
In particular \(\kappa\) stays fixed when \(K\) varies. We use the L\'evy hierarchy. An existential
test means a \(\Sigma_1\) formula, with a block of existential
quantifiers and then a formula with only bounded quantifiers.

There are two parts to the coding. With a suitable parameter
\(a\subseteq\mu\) we can recover the entry at any given ordinal
\(b<\lambda\) by asking for branches through certain trees. The
difficulty is to recover \(a\) itself by positive witnesses, even
after the iteration which writes the entries. We give a result
for this purpose at the same two small cardinals for all \(n\).

Call the following an iteration of choices of trees. In a model \(M\)
take a sequence of pairs of normal trees of height \(\mu\), with
countably infinite levels at infinite heights. The iteration has finite
supports. At each stage a name over its prefix chooses one of the
two trees for that stage, and the forcing consists of the nodes of
the chosen tree, ordered by extension. The pair belongs to \(M\).
The choice can depend on the entire preceding generic.

\begin{mainthm}\label{thm:prescribe}
There is a fixed \(\Sigma_1\) formula \(E(i,\mu,\kappa)\) with the
following property. Assume \(\CH\) and let \(S\subseteq\mu\).
There is a countably closed \(\kappa\)-Knaster forcing \(\AAp\),
followed by a Knaster forcing \(\QQ\), each of size at most \(\kappa\)
in its own ground, such that
\begin{equation}\label{eq:target}
     \{i<\mu:H(\chi)\models E(i,\mu,\kappa)\}=S
             \qquad\text{for every cardinal }\chi\ge\kappa^+ .
\end{equation}
This remains true if we take the product of \(\QQ\) with Cohen forcing
of any size and, over that product extension \(M\), perform any ccc
iteration of choices of trees as above whose ordinal length is fixed
in the \(\AAp\)-extension.
\end{mainthm}

We assign two indices to each bit of \(a\) and put just the index of
the correct side in \(S\). A single list of positive certificates
then identifies \(a\). Showing that the other side remains false takes
most of the proof of Theorem~\ref{thm:prescribe}. A name for an
incorrect positive answer would supply \(\kappa\) reals and colorings
at all countable thresholds. We obtain a common bound for certain
triples of names \emph{before} asking for the coloring at that bound.
Two different countable levels of the trees allow us to read the reals
and select indices of one color.

\subsection{Well-orders with one cardinal parameter}

For a strict well-order \(\prec\) of a set \(D\), put
\[
         \SegRange(\prec)=\bigl\{\{x\in D:x\prec y\}:y\in D\bigr\}.
\]
Following L\"ucke and Schlicht~\cite[Definition~1.1]{LuS}, the order is
\emph{good \(\Sigma_1(K)\)} if the set \(\SegRange(\prec)\) of all proper
initial segments is \(\Sigma_1\)-definable in the universe with \(K\)
as its sole parameter. Thus the definition must reject \emph{every}
set which is not such a segment. Write \(\ns_K\) for the ideal of
subsets of \(K\) disjoint from a closed unbounded subset of \(K\).

\begin{mainthm}\label{thm:good}
For the sentence in Theorem~\ref{thm:main}, \(\ZFC\) proves that
\(H(\lambda)\models\sigma_n\) implies the following assertions.
\begin{enumerate}
\item There are good \(\Sigma_1(K)\) well-orders of \(\pow(K)\)
and \(H(\lambda)\), both of order type \(\lambda\).
The orders themselves are \(\Delta_1(K)\)-definable over \(H(\lambda)\).
\item The ideal \(\ns_K\) is \(\Delta_1(K)\)-definable over \(H(\lambda)\).
\end{enumerate}
If \(\Delta\) is supercompact, the forcing in
Theorem~\ref{thm:main} can be chosen to preserve the supercompactness
of this same \(\Delta\).
\end{mainthm}

At \(K=\omega_2\), part~(i) gives the consistency with a supercompact
of a good \(\Sigma_1(\omega_2)\) well-order of \(\pow(\omega_2)\)
asked for in \cite[Question~3]{LuS}. Holy and L\"ucke
\cite[Question~1.10]{HL} ask about a universal exclusion of locally
definable well-orders of \(H(K^+)\) from \(K\) when
\(\omega_1<K<\Delta\) is regular and \(\Delta\) is supercompact.
The order on the whole hereditary structure gives a counterexample
in the same extension. Section~\ref{sec:large} spells out the
consistency statements and the application to stationary sets.

\subsection{The successor of the first singular cardinal}

Here and in Theorems~\ref{thm:singular} and~\ref{thm:tau} let
\(K=\aleph_\omega\), \(\lambda=K^+\). Call the assertion
\[
        2^\nu=K^+\quad\text{for every infinite cardinal }\nu\le K
\]
the \emph{plateau} at \(K\). Full preservation means preservation of
all cardinals and all ordinal cofinalities of the starting universe.

\begin{mainthm}[Arbitrary grounds]\label{thm:singular}
There is a single parameter-free \(\Pi_2\) sentence \(\sigma\) such that
\(\ZFC\) proves the following.
\begin{enumerate}
\item \(H(\lambda)\models\sigma\) implies the plateau at \(K\).
\item Over every ground one can force \(H(\lambda)\models\sigma\),
preserving \(\aleph_1\) and allowing preliminary collapses.
Here \(K\) and \(\lambda\) are computed in the extension.
\item Under \(\CH\), one can force \(H(\lambda)\models\sigma\) with full
preservation if and only if \(2^K=K^+\) in the ground. In that
case the forcing can have size at most \(K^+\).
\end{enumerate}
\end{mainthm}

In particular, under \(\CH\) one need place no further restriction
on \(2^{\aleph_1}\) once the upper endpoint is correct. Necessity
comes from the survival of the old subsets. Sufficiency requires
control of \emph{new} subsets, including those introduced by the
very forcing that assigns them positions. We make no necessity
claim for \(\CH\).

\begin{mainthm}[Constructible names]\label{thm:tau}
There is a parameter-free \(\Pi_2\) sentence \(\tau\) such that
\(H(\lambda)\models\tau\) implies the plateau and good
\(\Sigma_1(K)\) well-orders of both \(H(\lambda)\) and \(\pow(K)\),
each of type \(\lambda\). Over \(L\) a forcing of size at most
\(\lambda\) with full preservation forces this sentence.
The same holds if every subset of \(K\) is constructible, and also
over any intermediate model of an extension of \(L\) by at most
\(K\) Cohen reals.
\end{mainthm}

The two sentences use different witnesses. For \(\sigma\), each
ordinal has an entry. For \(\tau\), a single subset of \(K\) gives
instructions for evaluating constructible names. Reading the names
in their canonical order yields the additional conclusion. This
explains why the second proof has a ground restriction. There are
universes where no set forcing can achieve the required coverage by
constructible names. We infer no good orders from \(\sigma\).

\begin{mainthm}[One cardinal parameter]\label{thm:uniform}
There is one \(\Pi_2\) formula \(\Phi(k)\) such that, for every
infinite cardinal \(K\), truth of \(\Phi(K)\) in \(H(K^+)\)
implies the plateau and the two good orders of Theorem~\ref{thm:tau}
at \(K\). In \(L\), for each singular \(K\) of countable cofinality
separately, a forcing of size at most \(K^+\) with full preservation
realizes this truth. It can also be realized with full preservation
over any extension of \(L\) by forcing of \(L\)-density below this \(K\).
\end{mainthm}

The parameter in Theorem~\ref{thm:uniform} names the predecessor.
Truth of parameter-free \(\Pi_2\) sentences descends to smaller
successor heights. Thus one such sentence cannot give two different
unconditional prescriptions and be realized at the larger height. We give parameter-free
instances at further specified heights and treat arbitrary
set-generic extensions of \(L\) in Section~\ref{sec:bounds}.

\subsection{When the set itself must supply the proof}

For an entry on a list we could ask for evidence \(w\) after
seeing the position. Now we ask whether \(X\) belongs to a family
and may quantify only universally over auxiliary sets. We can
challenge a proposed answer with any counterexample, but cannot
ask for a code to justify the answer. Instead we arrange that
\(X\) itself records the code. The analogue of uniqueness at a
position is agreement between the records decoded from
\emph{different} members. At \(\omega_1\) this separates universal
from existential definability in the presence of large cardinals.

A family of unbounded subsets of \(\omega_1\) is \emph{almost disjoint}
if distinct members have bounded intersection. A stationary set meets
every closed unbounded set, or \emph{club}. Thus the members
can each meet every club even though any two have only countably
many common points. L\"ucke and M\"uller~\cite[Question~10.5(i)]{LM}
ask whether sufficiently strong large cardinals rule out an almost
disjoint family of size \(>\aleph_1\) with a \(\Pi_1\) definition
allowing parameters from \(H(\aleph_1)\cup\{\omega_1\}\).

\begin{mainthm}[Almost disjoint families]\label{thm:ad}
Two fixed \(\Pi_1\) formulas in the universe, with sole parameter
\(\omega_1\), define almost disjoint families of size \(2^{\aleph_1}\)
in each of the following extensions. Every member of the second
family is stationary.
\begin{enumerate}
\item From a ground with \(\diamondsuit_{\omega_1}\) there is a ccc
forcing of size \( (2^{\aleph_1})^{\rm ground}\) making both
\(2^\omega\) and \(2^{\aleph_1}\) equal to that ground value.
\item Assuming also \(2^{\aleph_1}=\aleph_2\), there is a proper
\(\aleph_2\)-cc forcing with a presentation of size \(\aleph_2\)
adding no reals and preserving \(\CH\) and \(2^{\aleph_1}=\aleph_2\).
In this extension the first family contains a closed copy of
\(2^{\omega_1}\) in the bounded topology.
\end{enumerate}
Both constructions, including preparation, can retain infinitely
many Woodin cardinals, a measurable above them and higher supercompact
cardinals, if present.
\end{mainthm}

This answers the question negatively for these large-cardinal
hypotheses. With the indicated Woodins and measurable,
\cite[Theorem~1.6(ii)]{LM} excludes even a large \(\Sigma_1\)
almost disjoint family with the additional parameters. The remark
after their question excludes our conclusion under Woodin's
axiom \((*)\). Part (ii) of their question concerns largeness
of the index cardinal itself. The families here are nonmaximal.
For overlapping results on maximal families in mice and the role
of the parameters see Section~\ref{sec:ad}.

These are separate forcing arguments. In particular the arithmetic
in Theorem~\ref{thm:ad}(ii) is incompatible with any of the preceding
plateaux at \(K\ge\aleph_2\). Here agreement will come from rigidity
of a pattern of trees. The challenge is to control even descriptions
which first appear after forcing.

\subsection{How to read the proofs}

L\"ucke, Schindler and Schlicht~\cite[Theorem~1.2]{LSS} give an
obstruction at \(\omega_1\). A Woodin cardinal with a measurable above
it rules out even a \(\Sigma_1(\omega_1)\) well-order of the reals.
For the use of \(\omega_2\) as a parameter in well-ordering the reals,
see L\"ucke~\cite[Theorem~6.2 and Remark~6.3]{Lu}. In Theorem~\ref{thm:good} the domain
includes sets of hereditary size \(\aleph_2\) already in the first
case, and we obtain a definition of the entire collection of
proper initial segments. The parameter \(K\) in this conclusion
and the absence of parameters in \(\sigma_n\) play different roles.

In the finite argument our tables use the comparison of canonical functions on a club,
as in the work of Asper\'o and Friedman~\cite{AF} and
Larson and Shelah~\cite{LS}. For coding by independent Suslin trees
see Hoffelner~\cite{Hof}. Fischer, Friedman and
Zdomskyy~\cite[Theorem~2.9]{FFZ} obtain, over \(L\), Martin's axiom,
continuum \(\aleph_3\) and a projective well-order of the reals.
The present construction works over arbitrary grounds and leaves
Suslin trees. Our use of isomorphisms of countable supports is
related to Juh\'asz, Soukup and Szentmikl\'ossy~\cite{JSS}. In the
forcing of Section~\ref{sec:pos}, the labels on triples that meet
several supports must be controlled in addition to each individual
name.

It is helpful to distinguish the order of forcing from the order of
reading. The forcing first builds the highest family of trees and
descends through finitely many cardinals. To read a single entry
one first reconstructs a finite sequence of tables from the small
parameter, then uses the top table to identify individual trees, and
finally reads branches at successively smaller heights. All access
to the families is by individual ordinal indices. The full families
have size \(\lambda\).

For the singular result one can go directly from the conventions
of Section~\ref{sec:logic} to Section~\ref{sec:singular}, using
Theorem~\ref{thm:prescribe} and Lemma~\ref{lem:trees} as inputs.
For good orders start with Section~\ref{sec:names}. Only the
height test from Section~\ref{sec:height} is needed from the proof
of Theorem~\ref{thm:singular}. The almost disjoint families require neither
continuum construction. Start with the markers in Section~\ref{sec:ad}.

\begin{center}
\begin{minipage}{.958\linewidth}
\small\setlength{\parindent}{0pt}
{\color{grayline}\hrule}\vspace{6pt}
{\color{ink}\textsc{Guide to the proof}}\hfill{\color{ink}\textsc{Page}}\par
\vspace{3pt}
\guideentry{sec:logic}{What an existential enumeration gives}
\guideentry{sec:pattern}{An existential test using triples of reals}
\guideentry{sec:pos}{Prescribing the positive instances}
\guideentry{sec:projection}{Reading names at one level of the trees}
\guideentry{sec:exclude}{Excluding unintended witnesses}
\guideentry{sec:tables}{Tables and the recursive definition of the graph}
\guideentry{sec:indep}{Independent trees and branch preservation}
\guideentry{sec:prep}{The forcing induction through finitely many heights}
\guideentry{sec:assembly}{Enumerating all subsets in the final model}
\guideentry{sec:large}{Preserving a supercompact and applications}
\guideentry{sec:cohen}{Limits of the method}
\guideentry{sec:singular}{Counting through the first singular cardinal}
\guideentry{sec:names}{Well-orders from constructible names}
\guideentry{sec:forest}{Selecting branches at cofinally many heights}
\guideentry{sec:variable}{A variable singular cardinal}
\guideentry{sec:bounds}{Other grounds and the role of the parameter}
\guideentry{sec:ad}{Stationary almost disjoint families}
\guideentry{sec:rigidity}{Rigidity and the finite-support construction}
\guideentry{sec:proper}{The construction preserving the continuum hypothesis}
\guideentry{sec:consequences}{Closed copies, projections and large cardinals}
\guideentry{sec:lean}{Verification in Lean}
\vspace{6pt}{\color{grayline}\hrule}
\end{minipage}
\end{center}

\subsection{Forcing conventions}
We use the convention that \(q\le p\) means that \(q\) is stronger.
A poset is \(\tau\)-Knaster if every family of \(\tau\) conditions has a
pairwise compatible subfamily of size \(\tau\). Without a subscript,
Knaster means \(\aleph_1\)-Knaster. We use the following form of the
\(\Delta\)-system lemma. If \(\tau\) is infinite regular and
\(\tau^{<\tau}=\tau\), a family of \(\tau^+\) sets of size less than
\(\tau\) has a \(\Delta\)-subsystem of size \(\tau^+\), allowing repetitions.
Indeed, code the union in \(\tau^+\). On a club of indices all previous
sets are subsets of the index. At indices in this club of cofinality
\(\tau\), the part of the current set below its index is bounded there.
Press down a bound and thin to a common part using the exponent
hypothesis. This part is exactly the intersection of any two remaining
sets. We call it the root and the disjoint remainders the petals.

By \(<\tau\)-closed we mean closed under decreasing sequences of
length less than \(\tau\). A poset is \(\tau\)-cc if it has no
antichain of size \(\tau\). We adjoin largest conditions as needed.
For regular \(\tau\), \(<\tau\)-closed forcing adds no new sequences
of ordinals of length less than \(\tau\). We use the forcing theorem
and the ccc finite-support iteration theorem in their usual forms.

\section{What an existential enumeration gives}\label{sec:logic}

Fix \(n\) and the notation of~\eqref{eq:heights}. We describe the
sentence first in terms of a graph formula. This separates the
argument in an arbitrary model of the sentence from the proof that
the graph can be forced to have the required interpretation.

\subsection{Certificates and ordinal indices}

All formula complexities refer to the L\'evy hierarchy in the language
of membership. A bounded formula has only quantifiers restricted to
elements of a displayed set. We use finite ordered tuples coded by sets.
The property of being an ordinal is bounded, as is the property of
being the least nonzero limit ordinal. A formula may therefore use
\(\omega\) by including a variable for it and checking this property.

For a fixed finite positive arity, order tuples of ordinals first by
maximum and then lexicographically. Let \(\pi\) denote the rank in this
order, with the arity supplied by its arguments. If all entries are
below an infinite cardinal \(\chi\), the rank is below \(\chi\)
since the set of predecessors has size less than \(\chi\).
For \(\rho\) an infinite cardinal set
\[
       \pi_\rho(\vec u)=\rho+\pi(\vec u).
\]
This is an injection on tuples of any one fixed arity below \(\rho^+\)
into \([\rho,\rho^+)\). To verify a rank one exhibits the finite power of
the maximum plus one, the predecessor set and an order isomorphism to
the rank. Both directions of the definition of the finite power are
bounded tests. Addition is verified by an isomorphism from the tagged
ordered sum. In particular these computations have existential
certificates in \(H\) for all tuples used below.

We use Kuratowski pairs and fixed finite nestings for tuples. To
recognize the entries of a proposed pair one can quantify over elements
of members of the pair. A graph is verified by checking its entries,
single-valuedness and its full domain. If an ambient range is not
already given, include a set of values and check that it is exactly
the range. These conventions only require bounded quantifiers. For
example, to verify that a displayed set is the full \(k\)-th power of
an ordinal, check each member and demand the corresponding member for
every \(k\)-tuple of ordinals below it, with \(k\) fixed.

We will use the following size observation repeatedly. Suppose an
existential certificate is required for each element of an explicitly
given set in \(H\), and each certificate belongs to
\(H\). The axiom of choice supplies a list of them and that list belongs
to \(H\), since the union of at most \(K\) sets of size at most
\(K\) has size at most \(K\). Verification of the list requires
only bounded quantifiers in addition to those in the local verification.
The same applies to any fixed finite nesting of such requests.

Thus a single existential block can supply all the certificates
for one graph request. Completeness of their domains will
matter both for the graph and for definitions of initial segments.

\subsection{A sentence from a graph}

Let \(\vec r=(r_0,\ldots,r_m)\). Consider a fixed bounded formula
\(R\) and write
\begin{equation}\label{eq:G}
 G(\vec r,b,X,d)\quad\longleftrightarrow\quad
               \exists w\,R(\vec r,b,X,d,w).
\end{equation}
Include in \(R\) the bounded requirements that \(b\) is an ordinal,
\(X\subseteq K\) and \(d\in 2\). The intended output is the pair
\((X,d)\), with \(d=1\) exactly when \(X\) is stationary in \(K\).
For the particular formula used in the paper see
Definition~\ref{def:graph}. Until then the arguments apply to any
bounded \(R\) with these type checks.

Write \(\mathsf{Club}(C,K)\) for the bounded test that \(C\subseteq K\)
is unbounded in \(K\) and contains every nonzero limit point below
\(K\). Suppress \(\vec r\) in \(R\). Over \(H\) impose the following
requirements, with separate bound variables on each line.
\begin{align}
 &\forall Y\ \exists x\ (x\subseteq r_0\land x\notin Y),
     \tag{L}\label{eq:L}\\
 &\forall b\ \exists X,d,w\
     \bigl(b\in\Ord\ \longrightarrow R(b,X,d,w)\bigr),
     \tag{T}\label{eq:T}\\
 &\forall X\ \exists b,d,w\
     \bigl(X\subseteq K\ \longrightarrow R(b,X,d,w)\bigr),
     \tag{S}\label{eq:S}\\
 &\forall b,X,d,w,Y,e,u\
   \bigl(R(b,X,d,w)\land R(b,Y,e,u)\ \longrightarrow X=Y\land d=e\bigr),
     \tag{U}\label{eq:U}\\
 &\forall b,X,w,C\
  \bigl(R(b,X,1,w)\land\mathsf{Club}(C,K)\ \longrightarrow C\cap X\ne\varnothing\bigr),
     \tag{P}\label{eq:pos}\\
 &\forall b,X,w\ \exists C\
  \bigl(R(b,X,0,w)\ \longrightarrow\mathsf{Club}(C,K)\land C\cap X=\varnothing\bigr).
     \tag{N}\label{eq:neg}
\end{align}
Here \(b\in\Ord\) abbreviates the bounded ordinal test. All clubs of
\(K\) are individually in \(H\). The last two lines have the required
complexity because the putative graph witness is universally
quantified. We do not use a stationarity predicate in the language.

Combine the six matrices into
\(\Theta(\vec r,\vec y,\vec z)\) with universal variables \(\vec y\)
and existential variables \(\vec z\). To remove the cardinal arguments,
let \(\mathsf{Lists}(\vec a,\vec L)\) check increasing ordinals
\(a_0<\cdots<a_m\) beginning at the least nonzero limit ordinal,
and for \(1\le i\le m\) a list \(L_i\) with domain \(a_i\)
whose entry at each \(\xi<a_i\) is an injection of \(\xi\) into
\(a_{i-1}\). Let \(\mathsf{Escape}(\vec a,f)\) say that for some
\(1\le i\le m\), \(f\) injects \(a_i\) into \(a_{i-1}\). This is a
finite disjunction. Both tests are bounded. Define
\begin{equation}\label{eq:sigma}
 \sigma_n[R]\ \equiv\
 \forall\vec a,\vec L,\vec y\ \exists f,\vec z\
 \bigl[\neg\mathsf{Lists}(\vec a,\vec L)\lor
  \mathsf{Escape}(\vec a,f)\lor\Theta(\vec a,\vec y,\vec z)\bigr].
\end{equation}
Here \(K\) has been replaced by \(a_m\) and all other cardinal
arguments have been replaced as well. Unused existential variables
can be filled with the empty set. The notation in~\eqref{eq:sigma}
stands for one parameter-free \(\Pi_2\) sentence for each fixed \(n,R\).

\begin{proposition}\label{prop:bound}
In \(\ZFC\), \(H\models\sigma_n[R]\) is equivalent to the conjunction
of \(2^\omega\ge\lambda\) and the following condition on the
interpretation of \(G\) over \(H\). Each ordinal \(b<\lambda\) has
exactly one output \((X_b,d_b)\), every subset of \(K\) occurs as
\(X_b\), and \(d_b\) correctly records stationarity of \(X_b\) in
\(K\). In particular, the sentence implies
\(2^{\aleph_i}=\aleph_n\) for every \(i<n\).
\end{proposition}
\begin{proof}
The correct lists exist in \(H\) by choice and the size bound, with no
escape possible. Conversely, suppose there are valid lists and no
escape. Inductively, if \(a_{i-1}=r_{i-1}\), then \(a_i>r_i\)
would require a listed injection of \(r_i\) into \(r_{i-1}\).
If \(a_i<r_i\), an escape exists and belongs to \(H\). This proves
\(a_i=r_i\), starting from \(a_0=\omega\). Thus~\eqref{eq:sigma}
is equivalent to the six requirements at the true cardinals.

If \(2^\omega\le K\), the set of all reals belongs to \(H\) and
violates~\eqref{eq:L}. Conversely no \(Y\in H\) contains \(\lambda\)
different reals. The ordinals of \(H\) are exactly those below
\(\lambda\), and each subset of \(K\) belongs to \(H\).
Consequently the remaining requirements say exactly what was asserted
about \(G\). In the universe, satisfaction for the fixed formula
gives a surjection \(F:\lambda\to\pow(K)\), \(F(b)=X_b\). Thus
\[
              \lambda\le 2^\omega\le 2^{\aleph_1}
                  \le\cdots\le 2^K\le\lambda .\qedhere
\]
\end{proof}

\subsection{Recovering the smaller cardinals from the largest one}

For the next argument \(K\) is given and we need an \emph{existential}
definition. The universal challenge in~\eqref{eq:sigma} is no longer
available.

\begin{lemma}\label{lem:sole}
With \(a_m=K\) fixed, \(\mathsf{Lists}(\vec a,\vec L)\) alone forces
\(\vec a=\vec r\). If the hypotheses on \(G\) in
Proposition~\ref{prop:bound} hold, its graph and that of \(F\) are
\(\Sigma_1(K)\)-definable in \(V\) with the exact domain \(\lambda\).
For arguments in \(H\) the same definitions work over \(H\).
\end{lemma}
\begin{proof}
Starting from \(a_0=\omega\), the lists give \(a_i\le r_i\) by
upward induction. Now work downwards. If \(a_i=r_i\), the entry of
\(L_i\) at \(r_{i-1}\) injects \(r_{i-1}\) into \(a_{i-1}\).
Hence \(a_{i-1}=r_{i-1}\). This proves the first claim and explains
the role of the top parameter.

Existentially supply these lists and the lower candidates, an injection
\(b\to K\) for the ordinal input, and a witness \(w\) for \(R\).
Also supply a transitive set \(Z\) containing the data as elements
and an injection \(Z\to K\). Each member of \(Z\) is in \(H\),
so a successful check in \(V\) gives a genuine instance in \(H\)
by bounded absoluteness. Conversely, take the transitive closure
of the finite set of data in a genuine instance. It has size at
most \(K\), and both it and the injection belong to \(H\).
All the extra checks have bounded matrices. Existentially forgetting
the bit \(d\) gives the graph of \(F\).
\end{proof}

\Needspace{9\baselineskip}
\subsection{Proper initial segments}

\begin{proposition}\label{prop:good}
If \(H\models\sigma_n[R]\), then conclusions~\textup{(i)} and
\textup{(ii)} of Theorem~\ref{thm:good} hold.
\end{proposition}
\begin{proof}
Let \(F\) be as above. For \(X\subseteq K\) put
\(e(X)=\min\{b<\lambda:F(b)=X\}\) and order subsets by increasing
\(e(X)\). This order has type \(\lambda\), since the image of \(e\)
is a subset of \(\lambda\) of cardinality \(\lambda\).
The crucial identity is
\begin{equation}\label{eq:initial}
         \SegRange(\prec)=\{F[b]:b<\lambda\},
        \qquad F[b]=\{F(c):c<b\}.
\end{equation}
Every such range is downward closed, and it is proper by size.
It is the segment preceding its least omitted set. Conversely
the segment preceding \(Y\) is \(F[e(Y)]\). With repetitions,
\(F(b)\) itself need not be the first omitted set.

For an arbitrary set \(A\), exhibit an ordinal \(b\) injecting into
\(K\), a function \(f\) on exactly \(b\), and a list witnessing
the graph at \((c,f(c))\) for every \(c<b\) as in
Lemma~\ref{lem:sole}. Require
\[
    (\forall c\in b)\ f(c)\in A,\qquad
    (\forall X\in A)(\exists c\in b)\ f(c)=X .
\]
All checks are bounded once these lists are given. A common transitive
set of size at most \(K\) suffices for the entire list, even when
\(\abs b=K\). This proves the required definition in \(V\), including
the empty segment.

To obtain the order on \(H\), use each \(X\subseteq K\) to code a
binary relation on \(K\) with distinguished point \(0\), putting
\(u\,R_X\,v\) iff \(\pi(u,v)\in X\). The pair ranking is a bijection
onto \(K\) since it has \(K\) many ranks, all below \(K\). Certify
a well-founded extensional code by an isomorphism onto membership
on a transitive set, and return the image of \(0\). For any other
code give a failure of extensionality or an infinite descending
sequence and return \(\varnothing\). These alternatives are exhaustive
by choice and the Mostowski collapse theorem. They give a unique
output by foundation and uniqueness of the collapse. The isomorphism,
the transitive set and the list of pair computations all fit in \(H\).

Every \(x\in H\) occurs, since \(K\cup\operatorname{tc}(\{x\})\)
is transitive of size \(K\) and we may transport membership along
a bijection sending \(0\) to \(x\). Composing with \(F\) therefore
gives a total existential enumeration of \(H\), with the same
certification in \(V\). The argument of~\eqref{eq:initial} applies
because \(H\) contains all subsets of \(K\).

In either domain, \(x\prec y\) says that some certified segment
contains \(x\) and omits \(y\), with both elements in the domain.
All positive witnesses belong to \(H\). On the domain the complementary
test is equality or the reverse comparison. The type checks over
\(H\) are bounded. Finally, on subsets of \(K\) one asks for a
certified occurrence with bit \(0\) for nonstationarity and bit \(1\)
for stationarity. Outside \(\pow(K)\) reject membership in the ideal
by the bounded type test. This proves both conclusions.
\end{proof}

It remains to construct a particular \(R=R_n\) and force the
hypotheses of Proposition~\ref{prop:bound}. The proof of the coding
theorem in the next four sections can be read independently of the
rest of the construction.

\section{An existential test using triples of reals}\label{sec:pattern}

We need one test for every countable ordinal \(i\). A real presenting
\(i\) may be chosen by the witness, so the construction must handle
presentations that first appear in a later extension. We start with a
countable hypergraph that accommodates all such presentations.

\subsection{Recognizing a presentation}

Fix the Cantor pairing of natural numbers. Say \(t\in 2^\omega\)
\emph{presents} \(i\) if the binary relation on \(\omega\) coded by \(t\)
is a strict well-order of type \(\omega+i\). Every \(i<\mu\) has such a
presentation, and the types are distinct. In this section all hypergraphs
are 3-uniform. A copy is an injection preserving edges, without any
requirement on nonedges.

For a simple graph \(D\), define \(J(D)\) on its vertices and two new
vertices \(c,d\). Include every triple containing \(c\), and include
\(\{d,v,w\}\) for each edge \(\{v,w\}\) of \(D\). These are all the edges.
For \(t\in 2^\omega\) form a graph \(D(t)\) from a one-way infinite path
\(v_0,v_1,\ldots\). At \(v_n\) attach a cycle of length
\[
             \ell(n,t(n))=5+2n+t(n)
\]
by identifying one vertex of the cycle with \(v_n\). All other cycle
vertices are fresh. Put \(H_t=J(D(t))\). See Figure~\ref{fig:cycles}.

Two elementary features will be useful. First, every pair of vertices
of \(H_t\) generates all vertices under the operation of adjoining all
third vertices completing an edge. A pair missing \(c\) generates \(c\),
and a pair containing \(c\) generates every remaining vertex. Second,
when \(D\) is triangle-free, any copy of \(H_t\) in \(J(D)\) carries
\(c,d\) to \(c,d\) respectively. In fact the link of \(c\), the graph
formed by deleting \(c\) from its incident triples, contains a clique
of size four. The link of \(d\) consists of \(D\) with a universal
vertex. At any graph vertex the link after deleting \(c\) is contained
in a star. Neither of these links has a clique of size four. Once \(c\)
is fixed, delete it from both hypergraphs. The link of \(d\) in the
source still contains two disjoint edges, whereas the remaining link at
each graph vertex in the target has no such pair. This proves the second
feature, and the restriction of the copy is a graph embedding preserving
the edges of \(D(t)\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick,line cap=round,line join=round]
\foreach \pos/\len/\ix in {0/5/0,3/8/1,6/9/2,9/12/3}{
  \begin{scope}[shift={(\pos,0)}]
   \draw[accent] (0,0) \foreach \j in {1,...,\len}
      { -- ({.76*cos(-90+360*\j/\len)},{.76+.76*sin(-90+360*\j/\len)}) };
   \foreach \j in {1,...,\len}{
      \fill[accent] ({.76*cos(-90+360*\j/\len)},{.76+.76*sin(-90+360*\j/\len)}) circle (1.42pt);}
   \node[font=\small,text=accent] at (0,.76) {\(\len\)};
   \node[below=2pt] at (0,0) {\(v_{\ix}\)};
  \end{scope}
}
\draw[ink] (0,0) -- (9.85,0);
\draw[ink,densely dotted] (9.85,0) -- (10.7,0);
\foreach \x in {0,3,6,9} \fill[ink] (\x,0) circle (2pt);
\end{tikzpicture}
\caption{The start of \(D(t)\) for \(t\restr 4=(0,1,0,1)\). Each length
determines both the position and the bit. The edges between
cycles force successive choices to follow one path.}
\label{fig:cycles}
\end{figure}

\begin{lemma}\label{lem:univ}
For each \(j<\mu\) there is a countable hypergraph \(\mathcal K_j\) such that in
every forcing extension preserving \(\mu\), for every \(t\in 2^\omega\),
\[
     H_t\text{ has a copy in }\mathcal K_j
              \quad\Longleftrightarrow\quad t\text{ presents }j .
\]
\end{lemma}
\begin{proof}
Fix one presentation \(u\) of \(j\). Make a tree of finite attempts to
give \(t\) and an isomorphism between the relations coded by \(t\) and
\(u\). At level \(n\) specify \(n+1\) bits of \(t\) and the first \(n+1\)
values of two maps \(\omega\to\omega\). Check both inverse identities
wherever their terms are present. For arguments in the domain of the
finite forward map whose comparison bit is present, require that bit to
agree with the comparison of their images in \(u\). Order by extension.
Paths are exactly complete presentations together with the isomorphism
and its inverse.

Join each node to its immediate successors. At each level-\(n\) node
attach a cycle of length \(\ell(n,b)\) where \(b\) is the last bit of
the node. Call this graph \(D_j\). Its only simple cycles are the
attached cycles, since all parent-child edges are bridges. In particular
\(D_j\) is triangle-free. Set \(\mathcal K_j=J(D_j)\).

A copy of \(H_t\) gives a copy of \(D(t)\) in \(D_j\) by the link
argument. Each cycle must map onto a whole cycle at the prescribed
level with the prescribed bit. Edges joining successive cycles must use
their attachment vertices and be parent-child edges. Hence the image
selects a path with bits \(t\). Conversely a path with bits \(t\) gives
the copy. All finite nodes are already present in the ground model,
so the argument works for new paths and new \(t\) as well.
\end{proof}

For each \(i<\mu\) take \(G_i\) to be the disjoint union of the \(\mathcal K_j\)
for \(j<\mu\), \(j\ne i\), with vertices labeled by ordinals below
\(\mu\). Fix the inclusions \(\iota_{ij}:\mathcal K_j\longrightarrow G_i\)
for \(j\ne i\). Every pair of vertices of \(H_t\) belongs to an edge,
so any copy must lie in a single component. Thus \(G_i\) omits every
\(H_t\) with \(t\) presenting \(i\), in all the extensions of the lemma.

\subsection{First differences}

For three distinct functions from \(\mu\) to \(\mu\), their
\emph{splitting height} is the first ordinal at which their values are
not all equal. Call the triple \emph{free for \(i\)} if at this height
the three values are distinct and form an edge of \(G_i\).

\begin{lemma}\label{lem:free}
If \(t\) presents \(i\), there is no copy of \(H_t\) on distinct
functions from \(\mu\) to \(\mu\) all of whose edges are free for \(i\).
\end{lemma}
\begin{proof}
Consider the least height at which the functions in a proposed copy
are not all equal. Partition the vertices according to their values
there. If two vertices lie in the same class, every third vertex
completing an edge with them lies in that class. Otherwise the edge
would split at that height with two equal values. The generation
property of \(H_t\) would then put all vertices in one class. Hence
all classes are singletons, and the values at the chosen height
themselves give a copy in \(G_i\), a contradiction.
\end{proof}

\subsection{The formula}

Identify a real with a subset of \(\omega\times\omega\) using the fixed
pairing. For reals \(x,y,z\) put
\[
 B(x,y,z)=\{m<\omega:(\exists^\infty k)\ (m,k)\in x\cap y\cap z\}.
\]
We use a second convention for coding arbitrary countable ordinals.
In a real \(r\), even positions give the domain of a relation on a
subset of \(\omega\), and odd positions indexed by pairs give the
relation. Require all its ordered pairs to be on the domain. Write
\(\val(r)\) for the order type if this is a strict well-order, and put
\(\val(r)=0\) for every invalid code. For a sequence
\(\vec x=(x_\xi:\xi<\kappa)\) define
\[
    d_{\vec x}(\{\xi,\zeta,\eta\})
        =\val\bigl(B(x_\xi,x_\zeta,x_\eta)\bigr)
        \qquad(\{\xi,\zeta,\eta\}\in[\kappa]^3).
\]
Assigning a value to invalid codes lets us apply the same bound to
arbitrary names for reals.

\begin{definition}\label{def:E}
For \(i<\mu\), \(E(i,\mu,\kappa)\) says that there are a presentation
\(t\) of \(i\) and a sequence \(\vec x\) of \(\kappa\) reals such that
for each \(\delta<\mu\) there is a coloring \(h_\delta:\kappa\to\mu\)
with the following property. No color class contains a copy of \(H_t\)
in the hypergraph on \(\kappa\) with edge set
\[
              \{u\in[\kappa]^3:d_{\vec x}(u)<\delta\}.
\]
\end{definition}

In particular indices in a copy must be distinct, but the sequence may
repeat reals. The graphs \(\mathcal K_j,G_i\) and the fixed presentations used to
construct them are absent from the definition.

\begin{lemma}\label{lem:Esyntax}
The test \(E\) is uniformly \(\Sigma_1\) over every \(H(\chi)\) for \(\chi\ge\kappa^+\).
For the indicated arguments its truth is equivalent to the
combinatorial assertion of Definition~\ref{def:E} in the universe.
\end{lemma}
\begin{proof}
Supply the presentation isomorphism and all colorings together.
The computation of \(B\) uses quantifiers bounded by \(\omega\).
Give for each triple either a domain error or a defect of strict linear order,
an infinite descending sequence, or an isomorphism onto an ordinal
below \(\mu\).
This verifies all values of \(d_{\vec x}\) by bounded checks.

Fix an enumeration of the vertices of \(H_t\) without repetition.
For each \(\delta\) and each color, take the tree of finite injections
of initial segments of this enumeration into the color class that send
every edge so far to a triple of value below \(\delta\). A path is
exactly a prohibited copy. Supply the tree and an ordinal rank strictly
decreasing under proper extension. If no copy exists the tree is
well-founded and its size is at most \(\kappa\), so it admits such a
rank taking values in some ordinal below \(\kappa^+\), by regularity. Conversely a rank rules
out a path, even in the universe.

To check completeness of the tree, include the finite powers of
\(\kappa\) in a list indexed by \(\omega\). Verify the empty tuple,
and in both directions the rule of extending a tuple by one entry.
Over these powers test tree membership in both directions. To be explicit about the countable computations, give addition
and multiplication on \(\omega\) by their graphs and check totality
and the recursion equations. For the Cantor pairing of \(a,l<\omega\), verify
\(2\langle a,l\rangle=(a+l)(a+l+1)+2l\). Take vertices \((l,k)\) with \(k<5+2l+t(l)\) on the cycle
at \(l\), with \(v_l=(l,0)\), and separate tags for \(c,d\).
Verify the list of vertices in both directions against
\(\omega\times\omega\) and these tags, check the edge rules on this
list and give a bijection with \(\omega\). Likewise verify the
isomorphism of the presentation with the tagged ordered sum of
\(\omega\) and \(i\). These are bounded tests on the data.

All lists and ranks have hereditary size at most \(\kappa\)
by the size argument of Section~\ref{sec:logic}. Hence they are already
available in \(H(\kappa^+)\) whenever the combinatorial assertion holds.
In the other direction, the bounded verification in any \(H(\chi)\)
gives genuine colorings and genuine ranks. Enlarging the hereditary
structure therefore does not change the test.
\end{proof}

\begin{lemma}\label{lem:positive}
Suppose \((z_\xi:\xi<\kappa)\) consists of distinct functions
\(\mu\to\mu\) with at most \(\mu\) different initial segments at each
height below \(\mu\). If on each triple not free for \(i\) the value
of \(d_{\vec x}\) is its splitting height in the \(z\)-sequence, then
\(E(i,\mu,\kappa)\) holds.
\end{lemma}
\begin{proof}
Choose any presentation of \(i\). Color \(\xi\) by a label below
\(\mu\) for \(z_\xi\restr\delta\), using distinct labels for distinct
initial segments. Within a class the splitting height is at least
\(\delta\). Thus every triple of value below \(\delta\) in that class
is free for \(i\). Apply Lemma~\ref{lem:free}.
\end{proof}

\section{Prescribing the positive instances}\label{sec:pos}

We begin the proof of Theorem~\ref{thm:prescribe}. Let \(W\) be a ground
universe satisfying \(\CH\) and fix \(S\subseteq\mu\) in \(W\).
The models and forcings for this proof are
\[
 W\ \xrightarrow{\ \AAp\ }\ N\
   \xrightarrow{\ \PP=\QQ\times\CC\ }\ M\
   \xrightarrow{\ \RR\ }\ M[G].
\]
Here \(\CC\) is any Cohen forcing, including the trivial forcing, and
\(\RR\) is a tree iteration of the kind in the theorem. We first work with \(\AAp\) and \(\QQ\).

\subsection{Adding the splitting data}

In \(W\) fix \(\mathcal K_j,G_i,\iota_{ij}\) as in Section~\ref{sec:pattern},
and choose for each \(\nu<\mu\) a real \(w_\nu\) coding a well-order of
type \(\nu\) in the convention for \(\val\). Set \(\Vtx=S\times\kappa\)
and call \(i\) the tag of the vertex \(v=(i,\xi)\).
Force with
\[
     \AAp=\Fn(\Vtx\times\mu,\mu,{<}\mu),
\]
the countable partial functions ordered by extension. This forcing is
countably closed and \(\kappa\)-Knaster by \(\CH\) and the
\(\Delta\)-system lemma, thinning to a common assignment on the root.
Its size is at most \(\kappa\), since \(\mu^\omega=\mu\)
and every countable subset of \(\kappa\) is bounded, giving
\(\kappa^\omega=\kappa\). It preserves
cardinals and \(\CH\). In \(N\) write \(z_v:\mu\to\mu\) for the
generic function at \(v\). They are total and pairwise distinct by
density.

The next lemma is the reason for using a separate forcing \(\AAp\).
It applies to lists chosen \emph{after} seeing all the \(z_v\).
Their positions will later be the coordinates of countable names
outside a common root.

\begin{lemma}\label{lem:groups}
In \(N\), suppose \(j\in\mu\setminus S\), \(A\subseteq\kappa\) has
size \(\kappa\), and for \(\xi\in A\) we have injections
\(v_\xi:L\to \Vtx\) with pairwise disjoint ranges. Here \(L\) is finite
or countable, and the tag \(i_l\) of \(v_\xi(l)\) depends only on
\(l\in L\). There are disjoint infinite \(Y_b\subseteq A\), one for each
vertex \(b\) of \(\mathcal K_j\), with the following property. Whenever
\(\{b_0,b_1,b_2\}\) is an edge of \(\mathcal K_j\) and
\(\xi_m\in Y_{b_m}\) for \(m<3\), for every \(l\in L\) the three
functions
\[
      z_{v_{\xi_0}(l)},\qquad z_{v_{\xi_1}(l)},\qquad z_{v_{\xi_2}(l)}
\]
are free for \(i_l\).
\end{lemma}
\begin{proof}
By reindexing in the extension we may take \(L\) to be an initial
segment of \(\omega\), possibly all of \(\omega\). In \(W\) start below any condition forcing the hypotheses
for names of the data. Strengthen to decide \(j,L\) and the list
\((i_l:l\in L)\), by countable closure. There are \(\kappa\) possible
indices \(\xi\) in the named \(A\), since a smaller ground set cannot
cover it. For each such \(\xi\) choose a stronger condition \(p_\xi\)
forcing \(\xi\in A\) and deciding the list \(v_\xi\). Here and below we
write a decided list without a dot. Strengthen \(p_\xi\) to have domain
\(s_\xi\times\nu_\xi\), with \(s_\xi\) countable and containing the entire
range of \(v_\xi\), and \(0<\nu_\xi<\mu\).

Thin to \(\kappa\) indices with one length \(\nu\) and with the \(s_\xi\)
forming a \(\Delta\)-system. By \(\CH\) we may also assume that the
conditions agree on the root times \(\nu\). They are pairwise compatible.
A vertex of the root can occur in the range of at most one \(v_\xi\),
since a common extension of two conditions would otherwise contradict
the forced disjointness. Discard the at most countably many offending
indices. Finally thin to identical lists
\[
            \bigl(p_\xi(v_\xi(l),\cdot):l\in L\bigr)
\]
of length-\(\nu\) sequences. There are only \(\mu\) possibilities by
\(\CH\).

Choose disjoint countably infinite sets \(Y_b\) from the remaining
indices. Take the union of \(p_\xi\) for all these indices. There are
only countably many, so this union is still a condition. At the fresh
height \(\nu\) extend it by setting
\begin{equation}\label{eq:fresh}
      z_{v_\xi(l)}(\nu)=\iota_{i_lj}(b)
           \qquad (\xi\in Y_b,\ l\in L).
\end{equation}
All assignments are consistent because the coordinates are distinct
and outside the root. They are available for every tag, since
\(i_l\in S\) and \(j\notin S\). For an edge and any three choices
as in the statement, the functions at a fixed position agree below
\(\nu\) and split there into precisely the three labels of the edge
in the copy of \(\mathcal K_j\) in \(G_{i_l}\). The condition forces the
conclusion for all these choices simultaneously. If \(L\) is empty
the requirement is vacuous. Density completes the proof.
\end{proof}

\subsection{Writing labels on triples of reals}

In \(N\) define a label \(a(u)\in 2^\omega\) for each \(u\in[\Vtx]^3\).
If its vertices have the same tag \(i\) and their functions are
\emph{not} free for \(i\), set \(a(u)=w_\nu\), where \(\nu\) is
their splitting height. In every other case set \(a(u)=w_0\).
In particular a free triple always receives the same label even when
its splitting height varies.

A condition of \(\QQ\) has a finite support \(s\subseteq \Vtx\), a length
\(n<\omega\), and a string in \(2^n\) at each vertex of \(s\). Index
string positions by \((m,k)\) using the fixed pairing, so that length
refers to the corresponding natural numbers. Extension enlarges the
support, increases length weakly and keeps old strings as initial
segments. For each new position \((m,k)\) and each triple \(u\) in
the \emph{old} support, simultaneous ones on all three vertices are
permitted only if \(m\in a(u)\). There are no other restrictions.

\begin{lemma}\label{lem:Q}
The poset \(\QQ\) is Knaster and has size at most \(\kappa\). For any
\(\Vtx'\subseteq \Vtx\), the corresponding poset on \(\Vtx'\) with the induced
labels is a complete suborder. For the generic reals \(x_v\),
\[
       B(x_{v_0},x_{v_1},x_{v_2})=a(\{v_0,v_1,v_2\})
       \qquad\bigl(\{v_0,v_1,v_2\}\in[\Vtx]^3\bigr).
\]
\end{lemma}
\begin{proof}
Conditions of equal length agreeing on the intersection of their
supports admit their union. Apply the finite \(\Delta\)-system lemma.
The size bound follows by counting finite data.

Restrict a condition to \(\Vtx'\) keeping the same length, even if the
support becomes empty. Any extension of the restriction lifts by
using the new entries on \(\Vtx'\) and putting zeros at all new positions
on the old vertices outside \(\Vtx'\). This respects every old triple.
Restriction also preserves common extensions of conditions from the
suborder. This proves completeness.

Lengths are unbounded and every finite set of vertices can be included
densely. Once a triple is present, bits absent from its label cannot
appear in any new position of the corresponding column as simultaneous
ones. For a bit present in the label, at an arbitrarily late position
in that column put ones at exactly those three vertices and zeros
elsewhere. Fill all other new positions with zeros. This respects every
restriction and proves the equality by density.
\end{proof}

For \(i\in S\), apply Lemma~\ref{lem:positive} to the reals on
\(\{i\}\times\kappa\). The functions there have at most \(\mu\)
prefixes at any countable height by \(\CH\) in \(N\). The same lists
of prefixes suffice in all subsequent ccc extensions. We have proved
the inclusion from right to left in~\eqref{eq:target} at every
specified height in the final model.

\section{Reading names at one level of the trees}\label{sec:projection}

We give a projection argument for the last step of
Theorem~\ref{thm:prescribe}. Its conclusion concerns the reals and
individual decisions in the iteration. The following distinction is important. A branch determines
one node on each level. Conversely, given a single level number
at each coordinate, we must reconstruct enough of the side choices
to interpret those numbers. The dependence on earlier coordinates
is handled by induction along the iteration.

Work in \(M\). Let \(\RR\) be a ccc finite-support iteration indexed by
an ordinal \(I\). For each \(i\in I\) fix two normal trees
\(T_i^0,T_i^1\) of height \(\mu\) in \(M\), each with countably infinite
levels at infinite heights. We use normality here in the form of unique
predecessors at lower levels and an extension of every node at every
higher level. A name \(\dot{s}_i\) over the iteration up to \(i\)
chooses the tree \(T_i^{\name s_i}\). The iterand is its node forcing,
longer nodes stronger. Fix in \(M\) bijections from \(\omega\) to all
the indicated infinite levels in both trees.

Write \(\FF=\Fn(I,\omega,{<}\omega)\) for finite partial functions with
extension as the order. For an \(\RR\)-generic \(G\), let
\(c_\gamma(i)\) be the number of the node at height \(\gamma\) on
the generic branch of the selected tree, for \(\omega\le\gamma<\mu\).

\begin{lemma}\label{lem:level}
Each \(c_\gamma\) is \(\FF\)-generic over \(M\). Every finite prescription
of its values is forced by some condition. For every \(\RR\)-name
\(\name x\) for a real there is an infinite \(\gamma_0<\mu\) such that
for every \(\gamma\in[\gamma_0,\mu)\) there is an \(\FF\)-name
\(\name y_\gamma\) in \(M\) satisfying
\[
           \name x^G=\name y_\gamma^{c_\gamma}
           \quad\text{for every such }G .
\]
\end{lemma}
\begin{proof}
Fix \(\gamma\). There is a dense set of conditions given by finite
supports of actual nodes at heights at least \(\gamma\), with the side
at each supported coordinate decided by the preceding restriction.
To see this, induct on the length of the iteration. At a successor
strengthen the prefix to decide the side and the node if the last
coordinate occurs, extend that node to the desired height and then
use density for the prefix. At a limit each support is bounded.

Such a condition fixes the level numbers on its support. Extend this
finite list into any given dense open subset of \(\FF\).
At each new coordinate use the name for the node with the prescribed
number at level \(\gamma\) in whichever tree is selected. The name
is valid for either side. Inserting these coordinates only strengthens
the prefixes at old coordinates, so all old decisions remain valid.
This proves genericity. The same construction starting with the empty
support realizes any finite prescription.

For reconstruction, take countable maximal deciding antichains for
the bits of \(\name x\), using the dense description at height at least
\(\omega\). For every side name do the same in its own prefix. A
condition in such an antichain belongs to the generic precisely if the
indicated sides are selected and the indicated nodes belong to the
branches on its finite support. This follows by induction on the
support from the definition of the two-step generic, since in a node
forcing the branch determines the filter. At a limit every condition
comes from a bounded prefix.

Collect the coordinates in the antichains for \(\name x\), then the
coordinates needed for their side decisions, and repeat for \(\omega\)
steps. This gives a countable set of coordinates and a countable list
of required node heights. Let \(\gamma_0<\mu\) bound these heights.
Given \(c_\gamma\) for \(\gamma\ge\gamma_0\), evaluate the side
decisions on this set in increasing order of the coordinates. At each
step the decisions queried are strictly earlier. A known side and
level number give the node at height \(\gamma\), hence every queried
predecessor and the test at height \(\gamma\) itself. Thus the
appropriate deciding antichain can be evaluated. Induction recovers
all the actual sides and then all the bits of \(\name x\). This is a
recipe in \(M\) for an \(\FF\)-name, with arbitrary defaults if a
deciding antichain ever gives an ambiguous or missing answer.
The argument shows that no default is used in the actual projection.
\end{proof}

We need the choices of bounds and names one model earlier. Let
\(\PP\in N\) be ccc, let \(g\) be \(\PP\)-generic over \(N\), and let
\(M=N[g]\). Suppose \(\PP\) forces the hypotheses of
Lemma~\ref{lem:level} for \(\name\RR\) with \(I\in N\) fixed.
Then \((g,c_\gamma)\) is \(\PP\times\FF\)-generic over \(N\) at
each height. Denote its product filter by \(g_\gamma\).
Every condition of \(\PP\times\FF\) can belong to such a projected
filter by the finite prescription assertion.

\begin{corollary}\label{cor:level}
In \(N\) we have the following two conclusions.
\begin{enumerate}
\item\label{item:seq}
For a \(\PP*\name\RR\)-name for a sequence of \(\kappa\) reals there
are \(A\in[\kappa]^\kappa\), a single height \(\gamma<\mu\), and
\(\PP\times\FF\)-names \(\name y_\xi\) for \(\xi\in A\) such that in
every full generic extension the real at \(\xi\) equals
\(\name y_\xi^{g_\gamma}\).
\item\label{item:condition}
For any condition \(p\in\PP*\name\RR\) there is an infinite ordinal
bound below \(\mu\) such that at every height \(\eta<\mu\) at or above
this bound, some \(q\in\PP\times\FF\) has the property
\[
        q\in g_\eta\quad\Longrightarrow\quad p\in g*G
\]
in every full generic extension.
\end{enumerate}
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:level} in the \(\PP\)-extension to one real name
at a time. Choose \(\PP\)-names for the resulting bounds. By the ccc
each has countably many possible values, so has an upper bound below
\(\mu\) already in \(N\). For the sequence, thin in \(N\) to \(\kappa\)
indices with a common such bound, using regularity of \(\kappa\).
At a fixed sufficient height the reconstruction gives a
\(\PP*\check{\FF}\)-name, which is the same as a product name up to
dense equivalence.

For the second assertion use the name for the bit that says
\(p\in g*G\). At each sufficient height its reconstructed product
name must have a condition forcing value one. Otherwise a full
generic containing \(p\) would project to a product generic in which
the value is zero. A condition forcing value one is the required
\(q\).
\end{proof}

Only separate genericity at each height has been proved or will be
used. In particular a sufficient height for reading the reals can be
chosen without knowing a later condition whose membership in the
generic must also be witnessed.

\section{Excluding unintended witnesses}\label{sec:exclude}

We finish Theorem~\ref{thm:prescribe}. Return to \(N\) of
Section~\ref{sec:pos} and let \(\PP=\QQ\times\CC\), with
\(\CC=\Fn(J,2,{<}\omega)\) for an arbitrary set \(J\). The product
is Knaster by the finite \(\Delta\)-system argument. Let \(\name\RR\)
be the name for the last iteration and let \(\FF\) and \(g_\gamma\)
be as in Section~\ref{sec:projection}. Write
\[
                  \mathbb B=\QQ\times\CC\times\FF .
\]
The product is Knaster, as each factor is Knaster. We will use
the same poset at two heights.

\subsection{What must be uniform}

It is tempting to decide one color at each of many indices and
then compute a bound for triples among the resulting names. The
coloring itself is indexed by the proposed bound, so that procedure
would not suffice. Instead we keep the following data separate.
\begin{enumerate}
\item On the first level \(\gamma\), fix a common description of the
real names. For each eligible triple the bound will be forced by
\emph{the largest condition} of \(\mathbb B\).
\item After that bound is known, choose conditions deciding a color.
Use a second level \(\eta\) to realize enough of these conditions
in a full generic extension.
\end{enumerate}
This order allows the eligible triples to be chosen using the
second projection. They need not have been selected in the model
generated by the first one.

\subsection{A uniform bound on triples}

A nice name for a real on \(\mathbb B\) is supported on countably many
coordinates. Take the union of the supports of the conditions in its
deciding antichains, keeping the three sorts \(\Vtx,J,I\) disjoint.
By Lemma~\ref{lem:Q}, restriction to any choice of coordinates in
each factor gives a complete suborder. In particular a name supported
there is evaluated in the restricted generic extension. The value
\(\val(r)\) for an old real is absolute to any further forcing
extension. A well-order retains its isomorphism to an ordinal, and
a failure of well-order has a persistent defect or a descending
sequence.

\begin{lemma}\label{lem:delta}
Let \(A\in[\kappa]^\kappa\) and let
\((\name y_\xi:\xi\in A)\) be \(\mathbb B\)-names for reals. There are
\(A'\in[A]^\kappa\), \(0<\delta<\mu\) and a family of lists
\(v_\xi:L\to \Vtx\) for \(\xi\in A'\) as in Lemma~\ref{lem:groups}
such that the following holds. For any three distinct
\(\xi_0,\xi_1,\xi_2\in A'\), if the three functions at every
corresponding list position \(l\) are free for \(i_l\), then
\begin{equation}\label{eq:bound}
  \mathbf 1_{\mathbb B}\forces
       \val\bigl(B(\name y_{\xi_0},\name y_{\xi_1},\name y_{\xi_2})\bigr)
                <\check\delta .
\end{equation}
\end{lemma}
\begin{proof}
Take nice names and thin to \(\kappa\) indices whose countable supports
form a \(\Delta\)-system. Thin further to constant petal cardinality,
allowing empty petals. Enumerate the supports by one countable set
of positions, with the root identified pointwise at fixed positions.
Thin so that the sorts, the tags at the \(\QQ\) positions, and the nice
names written on the enumerated supports are identical. This uses
\(\CH\) in \(N\). Indeed finite conditions on numbered positions have
only countably many possible descriptions, and a countable list of tags
has at most \(\mu^\omega=\mu\) possibilities. The \(\QQ\) positions
in the petals give \(L\) and \(v_\xi\) in the statement.

In each support choose a countable length separating the functions
\(z_v\) at distinct \(\QQ\) positions. There is such a length since
the support is countable. Thin again to a common length \(\nu_*\)
and an identical list of length-\(\nu_*\) prefixes at all these
positions, including the root. There are only \(\mu\) choices by
\(\CH\). Denote the surviving set by \(A'\).

Consider the union of the supports for three indices as in the
hypothesis of the lemma. We claim that the induced labels on all
triples of \(\QQ\) coordinates in this union are fixed by the numbered
positions. Mixed tags always give \(w_0\). For a triple of one tag
there are two cases.
\begin{enumerate}
\item At least two positions differ. The splitting height is strictly
below \(\nu_*\), so the three fixed prefixes determine the label.
This covers in particular a triple with two occurrences of one
position and one of another.
\item All three positions coincide. Since the vertices are distinct,
this is a petal position, with one occurrence in each support. By
hypothesis the triple is free, and its label is \(w_0\).
\end{enumerate}
The root occurs just once. Thus the product restricted to the union,
with the three names distinguished, is isomorphic for all such triples
of indices. Indeed the coordinate bijections preserve the labels,
so they preserve precisely the extension restrictions defining
\(\QQ\). They also preserve the two ordinary Cohen factors.

Take one such triple if any exists. Its restricted product is countable.
The name on the left of~\eqref{eq:bound} has only countably many
possible ordinal values, all below \(\mu\). Take \(\delta<\mu\)
positive and strictly above all of them. Transport the bound by the
isomorphisms and then use completeness of the restrictions and
absoluteness of \(\val\). If there are no triples satisfying the
hypothesis, take \(\delta=1\). Empty lists and repeated supports with
empty petals are covered by the same argument.
\end{proof}

\subsection{Deciding the color after choosing the bound}

Suppose towards a contradiction that \(p\in\PP*\name\RR\) forces
\(E(j,\mu,\kappa)\) for some \(j\notin S\). Strengthen to decide \(j\) first if needed. Fix names for a witnessing
\(t,\vec x\) and all the colorings. Give the sequence of reals default
values off \(p\) so that it is a name on the whole forcing.
By Corollary~\ref{cor:level}\ref{item:seq} there are \(\kappa\) many
indices in \(N\) on which the reals are read by \(\mathbb B\)-names
at one height \(\gamma\). Apply Lemma~\ref{lem:delta} to these names
in \(N\), obtaining \(A',\delta\) and the disjoint lists \(v_\xi\).
By absoluteness,~\eqref{eq:bound} bounds the values in the full
extension whenever the three lists satisfy the hypothesis.

For each \(\xi\in A'\) choose \(p_\xi\le p\) deciding \(h_\delta(\xi)\).
Thin to a set \(A''\) of size \(\kappa\) with one decided color and
one common sufficient height \(\eta\) in
Corollary~\ref{cor:level}\ref{item:condition}. For each such \(\xi\)
choose \(q_\xi\in\mathbb B\) so that
\begin{equation}\label{eq:color}
        q_\xi\in g_\eta\quad\Longrightarrow\quad p_\xi\in g*G .
\end{equation}
Thin further, retaining the name \(A''\), so that the finite supports
of the \(q_\xi\) form a \(\Delta\)-system, their \(\QQ\) lengths are
equal, and all data on the root agree. Write \(q_*\) for the common
restriction to the root, keeping the length. This is a new
\(\Delta\)-system of finite conditions. Its root need have no relation
to the root of the countable name supports.

\begin{lemma}\label{lem:predense}
For every infinite \(Y\subseteq A''\) in \(N\), the conditions
\(\{q_\xi:\xi\in Y\}\) are predense below \(q_*\) in \(\mathbb B\).
\end{lemma}
\begin{proof}
Let \(q\le q_*\). Its finite support misses the petal of some
\(q_\xi\) with \(\xi\in Y\). Take unions in the Cohen factors. On the
\(\QQ\) petal of \(q_\xi\) use its strings, padding to the length of
\(q\) with zeros. This extends \(q\) since no positions have been
added to its old strings. It extends \(q_\xi\) as well. For every
additional position its triples on the root are respected by \(q\le q_*\),
and each other old triple has a zero in that position.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:prescribe}]
Apply Lemma~\ref{lem:groups} in \(N\) to the lists restricted to
\(A''\) and to \(j\). Obtain the disjoint infinite sets \(Y_b\) indexed
by the vertices of \(\mathcal K_j\). All the thinning so far was in \(N\), so
the lemma applies even though these lists were chosen using names for
the later generics.

By Lemma~\ref{lem:level} a full generic can be taken with
\(q_*\in g_\eta\). In this extension, for every vertex \(b\) of
\(\mathcal K_j\), pick \(\xi_b\in Y_b\) with \(q_{\xi_b}\in g_\eta\), using
Lemma~\ref{lem:predense}. We have used predensity for each group
separately, without asking a single finite condition to decide
countably many indices. By~\eqref{eq:color}, \(p\in g*G\) and the
\(\xi_b\) all have one \(h_\delta\)-color. They are distinct.

Every edge of \(\mathcal K_j\) yields three indices whose lists split freely
at each corresponding position. In \(N[g_\gamma]\), inequality~\eqref{eq:bound} holds simultaneously
for all such triples, since each inequality is forced by the top
condition. The triples of indices are finite tuples of ground ordinals.
The bound thus applies to each chosen triple in the full model by
absoluteness of \(\val\), even though the choices used \(g_\eta\). We obtain a monochromatic copy of
\(\mathcal K_j\) on triples of value below \(\delta\). The actual \(t\)
presents \(j\), so it gives a copy of \(H_t\) in \(\mathcal K_j\) by
Lemma~\ref{lem:univ}. Composition contradicts the witness at \(p\).

This proves that all tests outside \(S\) fail. Section~\ref{sec:pos}
established the positive tests, completing the proof.
\end{proof}

\section{Tables and the recursive definition of the graph}\label{sec:tables}

We now specify the particular \(R_n\) in~\eqref{eq:G}.
Put \(D=K+1\) (ordinal successor). The coordinates \(\eta<K\)
will represent the elements of a subset of \(K\), and the last
coordinate \(K\) its stationarity bit. For \(X\subseteq K\), \(d<2\),
write \(y_{X,d}:D\to 2\) for this string, so that
\[
        y_{X,d}\restr K=\chi_X,\qquad y_{X,d}(K)=d .
\]
We will need \(\lambda\) trees at each of the \(m\) heights.
A certificate for a single output may name at most \(K\) of them.
The purpose of the tables is to make the relevant trees accessible
without supplying a family of length \(\lambda\).

\subsection{Reading a table on a club}

For \(\rho\) regular uncountable, a \(\rho\)-table is a partial map
\(P:\rho\times\rho\to 2\). For \(\rho\le b<\rho^+\) define
\(\readbit_\rho(P,b,d)\) to mean that there are a bijection
\(e:\rho\to b\) and a club \(C\subseteq\rho\) such that
\begin{equation}\label{eq:read}
      P\bigl(\xi,\otp(e[\xi])\bigr)=d
                  \qquad\text{for all }\xi\in C.
\end{equation}
Here \(e[\xi]\) is the image of the set of ordinals below \(\xi\),
ordered by the ordinal order. For two such bijections the initial
images agree on a club, by closure under both changes of enumeration.
Intersecting with the two witnessing clubs shows that the value is
unique. In any extension where \(\rho\) remains regular uncountable,
the old witnesses still work and the comparison applies also to new
bijections.

For \(\rho=r_i\), \(1\le i\le m\), this is an existential test over \(H\).
Supply the enumerating function and club and the order isomorphisms
witnessing the indicated order types. The club property is bounded
by \(\rho\). No symbol for \(\rho^+\) is needed, since \(b\) is an
ordinal at least \(\rho\) and the bijection supplies the upper bound.

\begin{lemma}\label{lem:table}
Suppose \(\rho^{<\rho}=\rho\). Given bits \(d_b\) for
\(\rho\le b<\rho^+\), there is a \(<\rho\)-closed,
\(\rho^+\)-Knaster forcing adding a table \(P\) with
\(\readbit_\rho(P,b,d_b)\) for every such \(b\).
\end{lemma}
\begin{proof}
Fix bijections \(e_b:\rho\to b\) and write \(f_b(\xi)=\otp(e_b[\xi])\).
A condition consists of a height \(h<\rho\), a partial binary table
on \((h+1)\times\rho\) of size less than \(\rho\), a support
\(u\subseteq[\rho,\rho^+)\) of size less than \(\rho\), and for each \(b\in u\) a closed
set \(c_b\subseteq h+1\) with maximum \(h\). Writing \(P_p\) for the
table of the condition, require
\[
 \begin{aligned}
   P_p(\xi,f_b(\xi))&=d_b && (b\in u,\ \xi\in c_b),\\
   e_b[h]&\subseteq e_{b'}[h],\qquad b\in e_{b'}[h]
                        && (b<b',\ b,b'\in u).
 \end{aligned}
\]
The second line implies \(f_b(h)<f_{b'}(h)\), since \(b\) lies
above all points of \(e_b[h]\). Extension increases the height
weakly, preserves every old row exactly, enlarges \(u\), and
end-extends all old closed sets.

For any larger support of size less than \(\rho\), choose a new
height above the old height and above every relevant
\(e_{b'}^{-1}(b)\), closed under the maps \(e_{b'}^{-1}\circ e_b\)
for pairs \(b<b'\) in the larger support. Such heights are unbounded
by regularity and uncountability. Append this point to every old closed set and start
each new closed set with just this point. The top row admits the
required assignments at distinct positions. Intervening rows may
be empty.

For a descending sequence of length less than \(\rho\) take unions.
If the heights have a new supremum, append that point to every
closed set and fill its row. The second line passes to the supremum
since each pair is present on a tail. If the height stabilizes, the
existing row works. This proves closure.

Among \(\rho^+\) conditions thin to a common height and an identical
partial table, using \(\rho^{<\rho}=\rho\). Thin the supports to a
\(\Delta\)-system and make the closed sets on the root identical.
Given two remaining conditions, keep the common table and all their
closed sets, then jump to a new height for the union of the supports
as above. Only the new top must respect the second line for pairs
from different petals. This proves the Knaster property. In the
generic union each \(b\) occurs and its closed set becomes a club
by end-extension and unboundedness of the heights.
\end{proof}

\Needspace{8\baselineskip}
\subsection{The two kinds of indices}

A tree of height \(\rho\) will have nodes from \(\rho\). Represent it
by three binary predicates \(M_k(u,v)\) on \(\rho\), for \(k<3\).
The first says that \(u\) is a node and \(v=0\), the second that
\(u\) is a strict predecessor of \(v\), and the third that \(u\) is
a node of height \(v\). Require a strict tree order on the node set,
a height function onto \(\rho\) increasing on that order, and for a
node of height \(\nu\) exactly one predecessor at each height
less than \(\nu\). Require the predecessors of a node to be linearly
ordered. All these conditions are bounded tests. A cofinal branch
is certified by an increasing choice of one node at every height.

The families of trees will be denoted
\(\TreeFam_i=(T^i_j:j<\lambda)\), with \(T^i_j\) of height \(r_i\).
Use \(M_h^T(u,v)\) also for the truth value in \(2\) of the
indicated predicate. We will specify entire predicates, including
the false instances. The following distinction prevents a size
problem at the lower heights.

\begin{itemize}
\item To read the next table, use the local index
\(\pi_{r_i}(u,v,s)\), where \(u,v<r_{i+1}\) and \(s<2\).
These indices lie in \([r_i,r_{i+1})\).
\item For trees, use the offset \(K\) at \emph{every} height.
For instance, a predicate of \(T^i_j\), even for \(i=1\),
may have \(j\ge K\). Its two possible values are assigned to
two distinct trees at height \(r_{i+1}\), with indices
\(\pi_K(j,h,u,v,0)\) and \(\pi_K(j,h,u,v,1)\).
\end{itemize}
At each height there is only one use of tree indices, with fixed
arity. The same ordinal at two different heights refers to different
families. The top table itself reads the predicates of the top trees.

\subsection{The fixed formula}

\begin{definition}\label{def:graph}
The formula \(G_n(\vec r,b,X,d)\) includes the type checks
\(b\in\Ord\), \(X\subseteq K\), \(d<2\). It asserts the existence
of the following data satisfying the indicated tests.
\begin{enumerate}
\item Give \(a\subseteq\mu\) and require \(\ksel(a)\), where
\begin{equation}\label{eq:key}
          \ksel(a)\quad\longleftrightarrow\quad
           (\forall l\in\mu)\ E\bigl(\pi(l,\chi_a(l)),\mu,\kappa\bigr).
\end{equation}
Here \(E\) is exactly the formula of Definition~\ref{def:E}.
\item Give partial binary tables \(P_i\) on \(r_i\times r_i\)
for \(1\le i\le m\). For \(u,v<\mu\) and \(s<2\) require
\[
        (u,v,s)\in\gr(P_1)\ \longleftrightarrow\ \pi(u,v,s)\in a.
\]
For \(1\le i<m\), \(u,v<r_{i+1}\), \(s<2\), require a reading
\begin{equation}\label{eq:tableaddress}
 \readbit_{r_i}\bigl(P_i,\pi_{r_i}(u,v,s),e\bigr),
 \qquad e=1\ \longleftrightarrow\ (u,v,s)\in\gr(P_{i+1}) .
\end{equation}
Each \(e\) here and below is a bit. A missing entry is certified
by two zero readings, one for each \(s\).
\item With these same tables define the request \(C_i(j,T)\)
for a tree \(T\) at height \(r_i\). Require the tree tests above,
and for each \(h<3\), \(u,v<r_i\) set \(e=M_h^T(u,v)\).
At the top require
\begin{equation}\label{eq:upper}
             \readbit_K\bigl(P_m,\pi_K(j,h,u,v),e\bigr).
\end{equation}
For \(i<m\) require a tree \(U\) and a cofinal branch through \(U\)
with
\begin{equation}\label{eq:between}
            C_{i+1}\bigl(\pi_K(j,h,u,v,e),U\bigr).
\end{equation}
These are finite recursive instructions for expanding a formula.
\item For each \(\eta\in D\) give a tree \(T\) and a cofinal branch
through \(T\) satisfying
\begin{equation}\label{eq:bottom}
            C_1\bigl(\pi_K(b,\eta,y_{X,d}(\eta)),T\bigr).
\end{equation}
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:Dsyntax}
The formula \(G_n\) is equivalent over \(H\) to
\(\exists w\,R_n(\vec r,b,X,d,w)\) with \(R_n\) bounded.
The same construction works for each fixed finite \(n\).
\end{lemma}
\begin{proof}
Give the characteristic functions and the bit computations in
both directions. Certify every tuple rank and every reading
positively. At a tree request supply a branch on the side indicated
by the proposed predicate bit. There is no test of the absence of
a branch. The formula asks for the witnesses to~\eqref{eq:key}
only on the proposed sides. By Lemma~\ref{lem:Esyntax} these
witnesses have hereditary size at most \(\kappa\).

All request domains are given sets, each of size at most \(K\).
For example, at height \(r_i\) the next list has domain
\(3\times r_i\times r_i\). Replacing each existential test in such
a list by a component of \(w\) and verifying the domain in both
directions gives bounded checks. Each ordinal computation remains
below \(\lambda\). As there are only finitely many levels of lists,
the total hereditary size is at most \(K\), by Section~\ref{sec:logic}.
Conversely the checks on \(w\) give every requested witness.
\end{proof}

We now fix
\begin{equation}\label{eq:actual}
                    \sigma_n=\sigma_n[R_n]
\end{equation}
using~\eqref{eq:sigma}. In particular the sentence places no
extra requirement on the choice of a key or of families of trees
in an arbitrary universe. Functionality is imposed directly by
\eqref{eq:U}. In the extension it will follow from the next simple
criterion.

\begin{lemma}\label{lem:decode}
Suppose that in a model of \(\ZFC\) the following data and facts
are available.
\begin{enumerate}
\item For a fixed \(a_*\subseteq\mu\), the truth set of \(E\) in \(H\)
is precisely
\(\{\pi(l,\chi_{a_*}(l)):l<\mu\}\).
There is a sequence of tables satisfying Definition~\ref{def:graph}
\textup{(ii)} with \(a=a_*\).
\item There are tree families \(\TreeFam_i\) with all the indicated
top readings~\eqref{eq:upper}. For each lower predicate bit, the
tree at the index in~\eqref{eq:between} has a cofinal branch for
the true value of the bit, and its opposite has none.
\item For each \(b<\lambda\) there is a pair \((X_b,d_b)\) such
that the same branch rule holds for every position
of \(y_{X_b,d_b}\) in~\eqref{eq:bottom}.
\end{enumerate}
Then \(H\models G_n(\vec r,b,X,d)\) if and only if
\((X,d)=(X_b,d_b)\) for \(b<\lambda\).
\end{lemma}
\begin{proof}
Injectivity for pairs in~\eqref{eq:key} forces \(a=a_*\).
It fixes \(P_1\), and uniqueness of readings then fixes each successive
table. For any \(j<\lambda\), prove downwards from \(m\) that
\(C_i(j,T)\) holds exactly for \(T=T^i_j\). At the top each predicate
is fixed by the table. At a lower height the induction hypothesis
identifies the tree proposed for a predicate bit, and a branch through
it certifies exactly the true value. The genuine trees have all these
witnesses by assumption. At the bottom the same argument determines
each of the \(K+1\) positions. All necessary lists exist in \(H\)
by Lemma~\ref{lem:Dsyntax}. The branches themselves need not be unique.
\end{proof}

\section{Independent trees and branch preservation}\label{sec:indep}

In the remaining construction a pair of trees represents the two
possible values of a bit. The forcing adds a cofinal branch on the
selected side. We use the chain condition of products to protect the
other side during this step. At later stages a weaker preservation
argument often suffices.

\subsection{Preservation facts}

\begin{lemma}\label{lem:preserve}
Let \(\rho\) be regular uncountable.
\begin{enumerate}
\item Both \(<\rho\)-closed and \(\rho\)-Knaster forcings preserve the
\(\rho\)-chain condition of a fixed ground poset.
\item For a \(\rho\)-cc poset \(P\) and a ground poset \(U\),
\(P\times U\) is \(\rho\)-cc if and only if \(P\) forces that \(U\)
is \(\rho\)-cc.
\item If \(\tau<\rho\) is an infinite regular cardinal, a \(\tau\)-cc
forcing cannot add a first cofinal branch through a ground tree of
height \(\rho\) with unique predecessors at every smaller height.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), in the closed case decide a proposed \(\rho\)-antichain
entry by entry along a decreasing sequence, taking lower bounds
only at proper initial segments. The decided entries form a ground
antichain. In the Knaster case choose a condition deciding each entry
and thin to \(\rho\) pairwise compatible conditions. The decided entries
must again be incompatible in the ground poset.

For (ii), a name for a \(\rho\)-antichain below some \(p\) gives
incompatible pairs by separately deciding the entries below \(p\).
Conversely, from a product antichain \((p_\xi,u_\xi)_{\xi<\rho}\)
take the name for the set of indices with \(p_\xi\) in the generic.
The corresponding \(u_\xi\)'s are pairwise incompatible. If \(U\)
is forced \(\rho\)-cc, the index set is forced bounded in \(\rho\).
By the chain condition of \(P\), a maximal antichain deciding a
bound yields a uniform bound. This contradicts the possibility
of selecting each individual \(\xi\).

For (iii), below a condition forcing a branch, collect the possible
nodes of the branch at each level. Each such set has size less than
\(\tau\). The predecessor projections between these sets are onto,
since a decision of a lower node can be extended to a decision of
a higher one. If the projections are not eventually all injective,
choose \(\tau\) successive disjoint intervals of levels on which the
projection from upper to lower endpoint is noninjective. There is a
level above all endpoints since \(\tau<\rho\). On its set of possible
nodes, equality of projections gives refining equivalence relations,
strictly refining across each interval by surjectivity. This separates
\(\tau\) distinct pairs from a set of size less than \(\tau\), which
is impossible. On a tail the projections are therefore bijective.
The unique possible extensions of any possible node there, with its
predecessors, give a ground branch.
\end{proof}

\subsection{Sealing products at a successor cardinal}

Let \(\theta\) be infinite regular and put \(\rho=\theta^+\).
For the construction of the family assume
\[
                 \theta^{<\theta}=\theta,\qquad 2^\theta=\rho.
\]
In particular \(\rho^{<\rho}=\rho\). Node forcing is always ordered
by extension. A splitting tree has at least two immediate successors
above every node. A cofinal branch in such a tree gives an antichain
of size \(\rho\), by taking at each level an immediate successor
off the branch. Consequently the \(\rho\)-chain condition suffices
to exclude a cofinal branch.

\begin{lemma}\label{lem:trees}
For any index set \(I\) a \(<\rho\)-closed, \(\rho^+\)-Knaster forcing
adds a family \((T_i:i\in I)\) of normal splitting trees of height
\(\rho\) with levels of size at most \(\theta\) such that
\begin{enumerate}
\item each node forcing is \(<\theta\)-closed,
\item for every nonempty \(u\in[I]^{<\theta}\) the full product
\(\prod_{i\in u}T_i\) has the \(\rho\)-chain condition.
\end{enumerate}
\end{lemma}
\begin{proof}
At each coordinate take normal splitting trees of successor height
below \(\rho\) ordered by end-extension. Level \(\alpha\) has labels
in \(\{\alpha\}\times\theta\). Use a single root, unique predecessors
at each lower level, distinct predecessor paths at limits, extensions
of each node to every higher level present, and splitting below the
top. Require a node at the supremum level above each increasing chain
of length less than \(\theta\). The labels may be recoded into \(\rho\)
by the tuple ranks of Section~\ref{sec:logic}.

Heights can be raised arbitrarily. At successor levels split all
nodes. At a limit of cofinality less than \(\theta\), take all paths
as the new level. There are at most \(\theta^{<\theta}=\theta\),
by restricting to a fixed cofinal sequence of levels. At a limit of
cofinality \(\theta\), select at most \(\theta\) paths covering all
nodes so far. For each node such a path is built along a cofinal
sequence, using the required closure at intermediate limits.
These operations also give the missing last level for a descending
sequence of conditions of length less than \(\rho\).

Let \(\JJ\) be the product of these forcings with supports of size less
than \(\rho\). Taking unions of supports gives \(<\rho\)-closure.
Each coordinate has at most \(2^\theta=\rho\) possible conditions,
since each height has size at most \(\theta\). A \(\Delta\)-system of
supports with identical conditions on its root proves the
\(\rho^+\)-Knaster property. The generic trees have the stipulated
closure since \(\JJ\) adds no sequences of ordinals of length less
than \(\rho\) and every such chain is contained in a sufficiently
tall approximation.

It remains to bound antichains. Since \(\JJ\) adds no short sequences,
fix \(u\) in the ground model. It suffices to consider nonempty \(u\).
In the full product, tuples at a common height form a dense suborder
by regularity and normality. Let \(p\in\JJ\) force \(\name A\) to be
a maximal antichain in this suborder. We will find a stronger condition
forcing \(\name A\) bounded in height.

For clarity, the following is the extension step in the sealing
argument. Suppose that the trees on \(u\) are displayed to a common
top, with a specified tuple of nodes there. In the \(\JJ\)-extension
maximality of \(\name A\) gives a member compatible with that tuple
and a common extension in the synchronized product. Strengthen the
\(\JJ\)-condition to decide both tuples, using \(\abs u<\rho\) and
closure. Raise the trees to cover the nodes decided, then extend
the common extension to a still higher common top. This ensures that
the \(\JJ\)-condition itself forces membership of the decided member
in \(\name A\). No branch forcing has been performed.

Build a decreasing sequence of \(\JJ\)-conditions below \(p\) for
\(\theta\) stages, with strictly increasing common top heights on
\(u\). At each coordinate in \(u\) keep a list of at most \(\theta\)
labeled paths ending at the present top, continuing each as the
construction proceeds. At every stage introduce enough new labels
that every node yet present is on a labeled path. Use potential labels
in \(\theta\times\theta\) with first entry the stage of introduction.

Schedule every tuple of potential labels, one per coordinate of \(u\),
at a stage strictly after all its introduction stages. This is
possible because there are just \(\theta^{|u|}=\theta\) tuples and
the introduction stages of any one tuple are bounded in \(\theta\).
Enumerate the tuples in order type \(\theta\) and assign each a fresh
sufficiently late stage. Ignore a tuple if one of its labels was
never introduced.

At a scheduled stage apply the extension step to the top nodes on
the indicated paths. Continue those paths through the new tuple and
all others by normality. Raise the height also at stages where no
tuple is handled. At intermediate limits include all paths at the
supremum level as required. Coordinates outside \(u\) can be
continued by closure.

At the final supremum of cofinality \(\theta\), use \emph{exactly}
the tracked paths for the last levels on \(u\), removing repetitions.
They cover every earlier node. For each tuple of last-level nodes
choose a label for each constituent path. Its tuple of labels has
size less than \(\theta\), so the introduction stages are bounded.
The schedule handled precisely this tuple at a later stage.
All possible last-level tuples are covered by this argument, since
\(\JJ\) adds no sequences of ordinals of length less than \(\rho\).
Consequently every last-level tuple extends a member of \(\name A\)
strictly below that level. No member of the antichain can occur at
or above the last level. The earlier levels together have size at
most \(\theta\) since each has size at most \(\theta^{|u|}\).
This proves the chain condition below a dense set of conditions,
as required.
\end{proof}

\subsection{Selecting branches}

For the next lemma we need the properties of the family and
\(\theta^{<\theta}=\theta\). The value of \(2^\theta\) may already
have changed. Supports in the following product are smaller than
the supports used in \(\JJ\).

\begin{lemma}\label{lem:branches}
Suppose the family satisfies the conclusions of
Lemma~\ref{lem:trees} and \(\theta^{<\theta}=\theta\). For \(B\subseteq I\)
let \(\TT_B\) be the product on \(B\) with supports of size less than
\(\theta\). It is \(<\theta\)-closed and \(\rho\)-cc. It adds cofinal
branches through all trees in \(B\), and every product on fewer than
\(\theta\) distinct unused indices remains \(\rho\)-cc.
\end{lemma}
\begin{proof}
Closure follows coordinatewise. For \(u\in[I\setminus B]^{<\theta}\)
consider \(\TT_B\times\prod_{i\in u}T_i\), allowing \(u=\varnothing\).
Thin any \(\rho\) conditions to a \(\Delta\)-system of supports including
\(u\) in its root. Two restrictions to the root are compatible by
independence. The disjoint remainders combine freely. Thus the product
is \(\rho\)-cc, which gives preservation of the fixed unused product.
No new sequences of length less than \(\theta\) appear, so these
products are unchanged as posets. The branch assertions follow by
density on selected coordinates and splitting on unused coordinates.
\end{proof}

\section{The forcing induction through finitely many heights}\label{sec:prep}

We prepare the model in which Theorem~\ref{thm:prescribe} will be
applied. Its job is to supply the key and the trees for the final
iteration. The iteration will decide which branches to add at the
lowest height only after names for the sets to be enumerated are
available.

\subsection{Arithmetic and size bounds}

Start in an arbitrary universe of \(\ZFC\). For \(i=0,\ldots,m\)
in increasing order, let \(\nu\) be the \emph{current} \(\omega_i\).
Force with partial functions from \(\nu^+\) into the current
\(\pow(\nu)\) of size less than \(\nu^+\), ordered by extension.
This forcing is \(<\nu^+\)-closed by unions. It preserves the
cardinals through \(\nu^+\) and adds no subsets of \(\nu\).
Each argument can be included and each old subset hit by density.
Thus \(2^\nu=\nu^+\), and later adjustments preserve this equality.
Larger cardinals may change. Fix~\eqref{eq:heights} in the adjusted
universe. We have
\begin{equation}\label{eq:arith}
    2^{r_i}=r_{i+1}\ (0\le i\le m),\qquad
    r_i^{<r_i}=r_i\ (0\le i\le m+1),\qquad
    \lambda^K=\lambda .
\end{equation}
For the exponent identities use
\((2^\nu)^\nu=2^\nu\) at every infinite predecessor.

We will maintain \(2^K=\lambda\) through the entire construction.
If this holds in a model, a cardinal-preserving, \(\lambda\)-cc
forcing with a dense suborder of size at most \(\lambda\) preserves
it. A nice name for a subset of \(K\) uses at most \(K\) pairs of
indices and conditions, since each deciding antichain has size at
most \(K\). The number of such names is at most \(\lambda^K=\lambda\).
In particular we may use the size estimate again at the next step.

Write \(\JJ_\rho\) for the forcing of Lemma~\ref{lem:trees} at
height \(\rho\) with \(\lambda\) indices, and \(\mathbb L_\rho\)
for the table forcing of Lemma~\ref{lem:table} with the bits specified
at that step. For a family at height \(\rho=\theta^+\) let
\(\TT^\rho_B\) denote the branch forcing from Lemma~\ref{lem:branches}
on an index set \(B\). Each of these forcings has size at most
\(\lambda\) at the stage where it is used. A tree approximation
is coded on a subset of \(\rho\), a table condition uses fewer
than \(\rho\) indices and local data, and a branch condition is a
list of fewer than \(\theta\) nodes with their indices. The products
of approximations have supports of size less than \(\rho\).
All these descriptions use at most \(K\) ordinals below \(\lambda\),
with the family of bijections for a table fixed in advance.

\subsection{The first additional height}

Consider \(n=4\), with \(K=\omega_3\) and \(\lambda=\omega_4\).
The families have heights \(\omega_3,\omega_2,\omega_1\).
In Table~\ref{tab:descent}, \(B_i\) selects exactly the indices
of the true predicate bits of the family one height lower,
using~\eqref{eq:between}. Each selection is made in the model
of the preceding row. A row containing two forcings lists them
in order.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Steps after adjustment & Properties used & What becomes available\\
\midrule
\(\JJ_{\omega_3},\,\mathbb L_{\omega_3}\)
 & \(<\omega_3\)-closed, \(\omega_4\)-Knaster & \(\TreeFam_3\) and its table \(P_3\)\\
\(\mathbb L_{\omega_2},\,\JJ_{\omega_2}\)
 & \(<\omega_2\)-closed, \(\omega_3\)-Knaster & \(P_2\) reading \(P_3\), then \(\TreeFam_2\)\\
\(\TT^{\omega_3}_{B_3}\)
 & \(<\omega_2\)-closed, \(\omega_3\)-cc & Branches describing \(\TreeFam_2\)\\
\midrule
\(\mathbb L_{\omega_1},\,\JJ_{\omega_1}\)
 & Countably closed, \(\omega_2\)-Knaster & \(P_1\) reading \(P_2\), then \(\TreeFam_1\)\\
\(\TT^{\omega_2}_{B_2}\)
 & Countably closed, \(\omega_2\)-cc & Branches describing \(\TreeFam_1\)\\
\bottomrule
\end{tabular*}
\caption{Preparation for \(H(\omega_4)\). The horizontal division
marks the point at which the full products at height \(\omega_3\)
are no longer needed.}\label{tab:descent}
\end{table}

To apply the first selection we need the \(\omega_3\)-cc of products
on as many as \(\aleph_1\) coordinates. The second row adds no
sequences of that length. The fourth row has only countable closure,
so the same reasoning would be unavailable if we postponed the first
selection until after that row. Once the selection has been made, an
\(\omega_2\)-cc forcing cannot add a first branch to the unselected
trees at height \(\omega_3\). This is the reason for interleaving
tables, new trees and branch selections.

\subsection{Reading a bit when \(n=4\)}

The forcing in Table~\ref{tab:descent} proceeds from the top down.
A certificate can instead be verified by following the arrows in
Figure~\ref{fig:four}. The left column recovers small tables.
The right column recovers only the trees requested for one output.
Each downward arrow uses positive branch witnesses in addition to
the data above it.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 box/.style={draw=grayline,fill=grayline!9,line width=.45pt,
 minimum height=.76cm,inner sep=2pt,align=center,font=\small},
 flow/.style={-{Stealth[length=2mm]},line width=.75pt,draw=accent},
 note/.style={font=\footnotesize,text=ink,fill=white,inner sep=2pt}]
\foreach \ix/\y in {1/0,2/1.55,3/3.1}{
 \node[box,minimum width=3.35cm] (p\ix) at (0,\y)
   {\(P_{\ix}\) on \(\omega_{\ix}\times\omega_{\ix}\)};
 \node[box,minimum width=4.55cm] (t\ix) at (7.55,\y)
   {Requested trees of height \(\omega_{\ix}\)};
}
\node[box,minimum width=3.35cm,fill=accent!7,draw=accent] (a) at (0,-1.55)
   {Key \(a_*\subseteq\omega_1\)};
\node[box,minimum width=4.55cm,fill=accent!7,draw=accent] (v) at (7.55,-1.55)
   {Output \((X_b,d_b)\)};
\draw[flow] (a) -- node[note,right=2pt] {tuple ranks} (p1);
\draw[flow] (p1) -- node[note,right=2pt] {club readings} (p2);
\draw[flow] (p2) -- node[note,right=2pt] {club readings} (p3);
\draw[flow] (p3) -- node[note,above=1pt] {top predicates} (t3);
\draw[flow] (t3) -- node[note,left=2pt] {branches} (t2);
\draw[flow] (t2) -- node[note,left=2pt] {branches} (t1);
\draw[flow] (t1) -- node[note,left=2pt] {branches} (v);
\end{tikzpicture}
\caption{Data for one ordinal \(b<\omega_4\). The key is certified by
the tests of Theorem~\ref{thm:prescribe}. A certificate can contain
\(\aleph_3\) many trees, while each family has \(\aleph_4\) members.}
\label{fig:four}
\end{figure}

For example, take a proposed bit \(s\) at position \(\eta\) of
the output for \(b\). Starting with the request for that bit and
working backwards up the right column, one chain of requests has
the form
\[
 \begin{aligned}
 j_1&=\pi_{\omega_3}(b,\eta,s),\\
 j_2&=\pi_{\omega_3}(j_1,h_1,u_1,v_1,e_1),\\
 j_3&=\pi_{\omega_3}(j_2,h_2,u_2,v_2,e_2).
 \end{aligned}
\]
The assertion \(e_i=M_{h_i}^{T^i_{j_i}}(u_i,v_i)\) for \(i=1,2\)
requires a branch through \(T^{i+1}_{j_{i+1}}\). The final tree is
read from \(P_3\). Take all such requests at each step, including
those for false predicate bits. Since \(u_i,v_i<\omega_i\), the
number of positions, multiplied by the number of top table readings
for each last tree, is still at most \(\aleph_3\) for one output.
The tree indices can range throughout \(\omega_4\), even though
\(P_1\) itself reads indices only below \(\omega_2\).

\subsection{The induction}

\begin{proposition}\label{prop:prep}
After the adjustment there is a cardinal-preserving further extension
\(W\) satisfying \(\CH\) and \(2^K=\lambda\) with a key
\(a_*\subseteq\mu\), tables \(P_1,\ldots,P_m\) and families
\(\TreeFam_1,\ldots,\TreeFam_m\) as follows.
\begin{enumerate}
\item The tables satisfy Definition~\ref{def:graph}\textup{(ii)}
for \(a_*\). The top readings and all branch decisions between
successive heights satisfy Lemma~\ref{lem:decode}\textup{(ii)}.
\item The unselected trees at height \(\kappa\) are \(\kappa\)-cc.
\item Every tree in \(\TreeFam_1\) is normal and splitting with countable
levels, and every finite product on distinct indices is ccc.
\end{enumerate}
\end{proposition}

\begin{proof}
Descend from \(i=m\) to \(i=1\). The following are the induction
hypotheses at the end of step \(i\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item All adjusted cardinals are preserved. We have \(2^K=\lambda\)
and \(2^{r_l}=r_{l+1}\) for \(l<i\).
\item The tables and families at heights \(r_i,\ldots,r_m\)
exist, with the top table reading all the top predicates and
each \(P_l\), \(i\le l<m\), reading the graph of \(P_{l+1}\).
\item At the current height \(r_i\) the family has all the properties
of Lemma~\ref{lem:trees} with \(\theta=r_{i-1}\), including
independence of full products on fewer than \(r_{i-1}\) indices.
\item At every height \(r_l>r_i\), the pairs coding the predicates
at \(r_{l-1}\) have branches on exactly the correct sides.
\end{enumerate}

\headerline{Top step}
Force first with \(\JJ_K\) and then with \(\mathbb L_K\) coding all
bits~\eqref{eq:upper}. At this and every subsequent table step, set
the unused bits in the interval of readings to zero. Both forcings are
\(<K\)-closed and \(\lambda\)-Knaster. The first preserves the
arithmetic needed by the second. The second preserves the \(K\)-cc
of the required products by Lemma~\ref{lem:preserve}(i) and adds no
new short tuples. In particular the node closure of the top trees
survives. The size estimate after~\eqref{eq:arith} applies to each
forcing, giving the hypotheses at \(m\).

\headerline{One descent}
Suppose \(i\ge2\). Set \(\rho=r_i\), \(\theta=r_{i-1}\),
\(\beta=r_{i-2}\), so \(\rho=\theta^+\) and \(\theta=\beta^+\).
In this order perform
\begin{equation}\label{eq:step}
             \mathbb L_\theta,\qquad
             \JJ_\theta,\qquad
             \TT^\rho_{B_i}.
\end{equation}
Use \(\mathbb L_\theta\) to code the graph of \(P_i\) as
in~\eqref{eq:tableaddress}. This is possible by
\(\theta^{<\theta}=\theta\). Its closure preserves
\(\beta^{<\beta}=\beta\) and \(2^\beta=\theta\), so \(\JJ_\theta\)
can add the new family \(\TreeFam_{i-1}\). In that extension take
\begin{equation}\label{eq:select}
 B_i=\bigl\{\pi_K(j,h,u,v,e):
  j<\lambda,\ h<3,\ u,v<\theta,\ e=M_h^{T^{i-1}_j}(u,v)\bigr\}.
\end{equation}
Injectivity at the indicated arity gives distinct sides for each
pair, with no collision between different predicate positions.

\headerline{Before selection}
The first two forcings in~\eqref{eq:step} are \(<\theta\)-closed
and \(\rho\)-Knaster. No new index sets or tuples of nodes of length
less than \(\theta\) occur. Thus the relevant products of \(\rho\)-trees
are still the same posets, and the individual node forcings are
still \(<\theta\)-closed. The \(\rho\)-cc of each product follows
by Lemma~\ref{lem:preserve}(i). Moreover
\(\theta^{<\theta}=\theta\) still holds. These are exactly the
hypotheses of Lemma~\ref{lem:branches}, whether or not
\(2^\theta=\rho\) still holds.

\headerline{After selection}
The third forcing is \(<\theta\)-closed and \(\rho\)-cc. The selected
trees acquire branches and each unselected tree stays \(\rho\)-cc.
Closure preserves the \(\theta\)-cc of the products in the new
family on fewer than \(\beta\) indices. These products, too, are
unchanged as posets and the required node closure persists.
All three forcings are \(\rho\)-cc, so by
Lemma~\ref{lem:preserve}(iii) none can add a first branch at a
height strictly above \(\rho\). Positive branches remain branches.

Each step preserves all cardinals by \(<\theta\)-closure and the
\(\theta^+\)-cc. The lower arithmetic required at \(i-1\) is
preserved by closure, and \(2^K=\lambda\) by the size estimate.
All older table readings remain unique since the table cardinals
remain regular. This completes the induction.

At \(i=1\) take
\[
      a_*=\{\pi(u,v,s):(u,v,s)\in\gr(P_1)\}\subseteq\mu .
\]
The last descent, from \(i=2\), gives the extra
\(\kappa\)-cc assertion directly at the moment of its selection.
We will use it once, for the forcing \(\AAp\) of
Theorem~\ref{thm:prescribe}.
\end{proof}

\section{Enumerating all subsets in the final model}\label{sec:assembly}

Work in \(W\) from Proposition~\ref{prop:prep}. The key is now fixed
but at this point many of the sets to be enumerated do not exist.
We describe the iteration for arbitrary choices at the starts of its
blocks, prove preservation independently of those choices, and then
choose the names.

\subsection{Writing the key and adding reals}

Use Theorem~\ref{thm:prescribe} in \(W\) with
\[
             S=\{\pi(l,\chi_{a_*}(l)):l<\mu\}.
\]
The first forcing \(\AAp\) gives \(N\). It is countably closed,
so preserves \(\CH\) and the ccc of all finite products of distinct
bottom trees. Its \(\kappa\)-Knaster property preserves the
\(\kappa\)-cc of each opposite tree at \(\kappa\). At strictly
higher heights it is \(\kappa\)-cc, which suffices to preserve
absence of a branch. This uses both parts (i) and (iii) of
Lemma~\ref{lem:preserve}. Since \(\abs{\AAp}\le\kappa\),
the size argument in Section~\ref{sec:prep} gives
\[
                       N\models 2^K=\lambda=\lambda^K .
\]
Over \(N\) force with
\(\PP=\QQ\times\Add(\omega,\lambda)\), using finite partial
functions on \(\lambda\times\omega\) into \(2\) in the second factor.
This product is Knaster by the finite \(\Delta\)-system argument.
It preserves the ccc of the bottom products, and the Cohen coordinates
give \(\lambda\) distinct reals. Denote the extension by \(M\).
All forcing over \(N\) will be ccc, so no unselected upper tree
will acquire a first branch.

\subsection{One tree at a time}

In \(M\) perform a finite-support iteration \(\RR\) on
\[
        I=\sum_{b<\lambda} D,\qquad D=K+1 ,
\]
with coordinates \((b,\eta)\) in lexicographic order, where \(\eta<D\).
Identify \(I\) with its ordinal order type, fixed in \(N\).
Indeed \(D\cdot\lambda=\lambda\), since each proper block prefix
has cardinality at most \(K\) and the order has at least \(\lambda\)
elements. At the beginning of block \(b\) choose a subset \(X_b\)
of \(K\) in the current extension, by a prefix name. In that extension
put \(d_b=1\) if \(X_b\) is stationary in \(K\), and \(d_b=0\)
otherwise. This rule gives a prefix name for the bit, whether or not
the trivial condition decides it. At \((b,\eta)\) use the tree
\begin{equation}\label{eq:choice}
            T^1_{\pi_K(b,\eta,y_{X_b,d_b}(\eta))} .
\end{equation}
All pairs of possible indices at different coordinates are disjoint.
The two trees in a pair belong to \(M\). Every infinite level is
countably infinite, using the bound on level size, splitting at
finite levels and normality. Thus each coordinate is exactly a choice
of the kind allowed by Theorem~\ref{thm:prescribe}. No projection of
an entire subset of \(K\) to a single countable height is needed.

\begin{lemma}\label{lem:iteration}
For arbitrary such names, each prefix of the iteration, including
the full iteration, is ccc. In its extension every finite product of
distinct unused bottom trees remains ccc. This includes the unchosen
sides of all earlier pairs.
\end{lemma}
\begin{proof}
We induct on the prefix length. At zero use the preservation under
\(\PP\). At a successor, in the preceding extension the selected
tree is unused. Its product with every fixed finite product on other
unused indices is ccc by induction. By Lemma~\ref{lem:preserve}(ii)
this preserves the required finite products, and the two-step
forcing is ccc. A finite set of indices in the new model was already
in the preceding one.

At a limit let \(p\) force that the finite set \(u\) of indices
is unused, deciding any name for it by strengthening first.
Let \(U\) be the fixed product on \(u\). Consider the limit forcing
below \(p\) times \(U\). To obtain the ccc of the limit itself,
take \(p=\mathbf1\) and \(u=\varnothing\). In a proposed uncountable
antichain thin the finite iteration supports to a \(\Delta\)-system.
Take a prefix below the limit past the common root, the support
of \(p\) and all earlier coordinates whose pairs meet \(u\).
There are only finitely many of the latter by the disjointness of
the pairs. In the prefix \(p\) already forces that \(u\) is unused,
since any earlier selection persists.

By induction and the product criterion, the prefix forcing below
\(p\) times \(U\) is ccc. Two pairs have compatible restrictions
there. Over a common strengthening unite their remaining disjoint
iteration supports. At each remaining coordinate the stronger
restriction preserves the validity and order of the one entry used
there. This contradicts incompatibility. Applying the product
criterion again gives preservation of \(U\) below \(p\).
\end{proof}

\subsection{The names seen by a block}

\begin{lemma}\label{lem:schedule}
The prefix names can be chosen in \(N\) so that every subset of
\(K\) in the final extension occurs as some \(X_b\).
\end{lemma}
\begin{proof}
At the beginning of each block consider the combined forcing
consisting of \(\PP\) followed by the iteration up to that block.
It has a dense presentation of size at most \(\lambda\) in \(N\).
In fact this holds at any prefix irrespective of later choices.

For the tree part use the dense conditions of
Lemma~\ref{lem:level} consisting of actual nodes with sides decided
by their earlier restrictions. This density was proved by induction
on the length, using that a finite support is bounded at a limit.
In the two-step forcing first take a name for such a stronger
tree condition, then strengthen the \(\PP\)-part to decide the finite
list of coordinates, sides and ordinal node labels. For each such
list take the canonical interpretation with constant node names when
it is valid, and the empty condition otherwise. Below the deciding
\(\PP\)-condition this is equivalent to the named condition. There is
therefore one representative per first condition and finite list,
giving the claimed bound. The same presentation works at the end.

By the ccc, a nice name on this presentation for a subset of \(K\)
uses at most \(K\) pairs of ordinals and conditions. There are at
most \(\lambda^K=\lambda\) such names in \(N\). In advance assign
each \((\alpha,\zeta)\in\lambda^2\) to a distinct block \(b>\alpha\).
This is possible by a recursion of length \(\lambda\), since at
each stage fewer than \(\lambda\) positions have been occupied.
When the prefix of \(\alpha\) complete blocks is constructed, enumerate
its combined nice names with indices below \(\lambda\), allowing
repetitions. At a scheduled block use the corresponding name lifted
along the complete prefix inclusions. At any other block use the
empty set. A combined name can equivalently be taken as a \(\PP\)-name
for a prefix name by the two-step forcing theorem.

Finally take a nice name on the dense presentation of the full
forcing. The union of the finite iteration supports of its at most
\(K\) conditions lies in a bounded block prefix, since
\(\cf(\lambda)>K\). The \(\PP\)-part is included in every combined
prefix. Validity of a finite list supported in the prefix only
involves names from earlier coordinates. It is therefore already
a condition there below the same deciding \(\PP\)-condition.
The complete prefix inclusion gives an equivalent name on that
prefix, and hence one on its dense presentation. This name was
scheduled. The argument covers subsets added during the coding
iteration itself.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Why the additional bit stays correct}

\begin{lemma}\label{lem:tag}
For every \(b<\lambda\), \(d_b=1\) if and only if \(X_b\)
is stationary in \(K\) in the final model.
\end{lemma}
\begin{proof}
The quotient from the start of the block is ccc, by the iteration
factorization and the ccc of the full forcing. A club witnessing
nonstationarity remains club. For the other direction work in the
prefix model. Below a condition forcing \(\name C\) club, for
each \(\alpha<K\) take a maximal antichain deciding the next member
of \(\name C\) strictly above \(\alpha\). By regularity and the ccc
there is \(f(\alpha)<K\) strictly above all these possible values.
The nonzero limit closure points of \(f\) form a club forced by that
condition to lie in \(\name C\). This club meets any stationary
\(X_b\) in the prefix model, proving the claim.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:iteration} the final iteration satisfies the
hypotheses of Theorem~\ref{thm:prescribe}. Thus the true instances
of \(E\) over \(H(\lambda)\) are exactly the prescribed ones.
The tables keep all readings since every \(r_i\) remains regular
uncountable. Earlier selected branches persist, and the ccc forcing
over \(N\) adds no first branch through any unselected upper tree
by Lemma~\ref{lem:preserve}(iii).

At the bottom, each selected tree in~\eqref{eq:choice} receives a
cofinal branch by density. The opposite tree remains ccc and
splitting, so it has no cofinal branch. Lemma~\ref{lem:decode} now gives
\[
      H(\lambda)\models G_n(\vec r,b,X,d)
          \quad\Longleftrightarrow\quad
                        (X,d)=(X_b,d_b)
          \qquad (b<\lambda).
\]
Lemmas~\ref{lem:schedule} and~\ref{lem:tag} give coverage and
correctness. The Cohen reals witness the lower bound. Apply
Proposition~\ref{prop:bound} to obtain \(H(\lambda)\models\sigma_n\).

Each step is set forcing, and the choices at each step can be made
by names over the previous ones. The argument holds below the
trivial condition. This proves forceability in \(\ZFC\). The ZFC
implication was proved in Proposition~\ref{prop:bound}.
\end{proof}

\section{Preserving a supercompact and applications}\label{sec:large}

The logical part of Theorem~\ref{thm:good} already follows from
Proposition~\ref{prop:good}. We show that the same forcing has
the promised preservation property. This will also clarify the
consistency strength of the well-ordering conclusions.

\subsection{Small forcing}

\begin{lemma}\label{lem:small}
Let \(\Delta\) be supercompact. Forcing with a poset having a dense
suborder of size less than \(\Delta\) preserves its supercompactness.
\end{lemma}
\begin{proof}
We include the standard lifting argument, in particular the set
existence for the new measures. Replace the dense suborder by an
isomorphic poset \(P\) on an ordinal below \(\Delta\), so \(P\in
V_\Delta\). Cardinals at and above \(\Delta\) are preserved by size.
For each cardinal \(\zeta\ge\Delta\) take a ground-model
supercompactness ultrapower \(j:V\to M\) with critical point
\(\Delta\), \(j(\Delta)>\zeta\) and \(s=j[\zeta]\in M\). The
order type of \(s\) is \(\zeta\) in \(M\).
The embedding fixes \(P\) and its elements, and a \(V\)-generic
filter \(g\) on \(P\) is \(M\)-generic. The forcing theorem therefore
gives an elementary lift
\[
  j^*:V[g]\longrightarrow M[g],\qquad
            j^*(\tau^g)=j(\tau)^g .
\]
In \(V[g]\) let \(D_\zeta=\{x\subseteq\zeta:\abs x<\Delta\}\).
The seed \(s\) belongs to \(j^*(D_\zeta)\). Define
\[
           U_\zeta=\{A\subseteq D_\zeta:s\in j^*(A)\}.
\]

To see that \(U_\zeta\) is a set in the extension, let \(L\) be the
ground set of nice names for subsets of \(\zeta\). In the ground
model consider all names \(a\subseteq L\times P\), with pairs written
in name-condition order. These suffice for subsets of \(D_\zeta\).
Indeed, given a name for such a set, take all pairs \((\tau,p)\)
with \(\tau\in L\) and \(p\) forcing membership of \(\tau\) in
the named set. The truth lemma gives the required evaluation.
On the indicated set of names the map \(a\mapsto j(a)\) is a
ground-model set, by definability of the ultrapower from the ground
measure. Evaluate both columns by \(g\), retain first values contained
in \(D_\zeta\), and test membership of \(s\) in the second column.
This produces \(U_\zeta\) in \(V[g]\).

Elementarity makes this an ultrafilter, complete for intersections
of length below \(\Delta\) since their indices are fixed. Fineness
follows from \(j(\alpha)\in s\) for every \(\alpha<\zeta\).
If \(f(x)\in x\) on a measure-one set, then \(j^*(f)(s)\in s\)
is \(j(\alpha)\) for some \(\alpha<\zeta\), so the corresponding
fiber of \(f\) has measure one. This is normality. We have obtained
the required normal fine measures for every \(\zeta\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:good}]
At each preliminary adjustment, strong inaccessibility of \(\Delta\)
bounds the cardinal being adjusted, its power set and the entire
partial-function forcing below \(\Delta\). Apply
Lemma~\ref{lem:small} at each of the finitely many steps. In the
adjusted universe \(\lambda<\Delta\). Every subsequent preparatory
step has size at most \(\lambda\) by Section~\ref{sec:prep}, and
\(\AAp\) has size at most \(\kappa\). Finally the entire forcing
\(\PP*\name\RR\) over \(N\) has a dense presentation of size at most
\(\lambda\) by Lemma~\ref{lem:schedule}. Lemma~\ref{lem:small}
applies once to that whole forcing. The surviving cardinal is the
original \(\Delta\). Together with Proposition~\ref{prop:good}
this proves the theorem.
\end{proof}

\subsection{The consistency statements}

\begin{corollary}\label{cor:ls}
Fix any finite \(m\ge2\), and put \(K=\omega_m\). The following
theories are equiconsistent.
\begin{enumerate}
\item \(\ZFC\) with a supercompact cardinal.
\item The theory in \textup{(i)} together with the existence of a
good \(\Sigma_1(K)\) well-order of \(\pow(K)\).
\item The theory in \textup{(i)} together with
\(H(K^+)\models\sigma_{m+1}\).
\end{enumerate}
In \textup{(iii)} the analogous good well-order of \(H(K^+)\)
exists as well.
\end{corollary}
\begin{proof}
Starting with (i), force (iii) by Theorems~\ref{thm:main}
and~\ref{thm:good}. In (iii) the definition of good well-order
is satisfied in the universe by~\eqref{eq:initial} and
Lemma~\ref{lem:sole}, giving (ii). Forgetting the extra assertion
gives (i).
\end{proof}

The case \(m=2\) answers \cite[Question~3]{LuS}. Two features are
essential here. The domain is the entire power set, and the definition
of the collection of segments in \(V\) has just one ordinal parameter.
The fact that \(F\) itself has domain of size \(K^+\) causes no
problem for this definition, since a segment has an enumeration of
length less than \(K^+\).

\begin{corollary}\label{cor:hl}
For each fixed finite \(m\ge2\) there is a \(\Sigma_1\) formula
\(\varphi_m(x,y,z)\) such that, starting with a supercompact
\(\Delta\), one can force the following while preserving \(\Delta\).
For \(K=\omega_m<\Delta\) the relation
\[
       \{(x,y)\in H(K^+)^2:H(K^+)\models\varphi_m(x,y,K)\}
\]
is a well-order of \(H(K^+)\).
\end{corollary}
\begin{proof}
Use the enumeration by pointed relations in Proposition~\ref{prop:good}
and let \(\varphi_m\) ask for a certified segment containing \(x\)
and omitting \(y\). Its witnesses belong to \(H(K^+)\), and
bounded absoluteness rules out additional successes there.
\end{proof}

Thus, relative to a supercompact, the proposed universal exclusion
in \cite[Question~1.10]{HL} fails even for \(K=\omega_2\).
The counterexample uses a fixed formula at a fixed height.
Corollary~\ref{cor:hl} does not assert that the models for
different \(m\) coincide.

\subsection{Stationarity at a successor}

\begin{corollary}\label{cor:ns}
Fix a finite \(m\ge2\) and let \(\gamma=\omega_{m-1}\).
Over any ground, including \(L\), one can force
\[
      2^\omega=2^\gamma=2^{\gamma^+}=\gamma^{++}
      \quad\text{and}\quad
      \ns_{\gamma^+}\text{ is }\Delta_1(\gamma^+)
                             \text{ over }H(\gamma^{++}).
\]
Over \(L\) the forcing may be taken cardinal-preserving.
\end{corollary}
\begin{proof}
Use \(K=\gamma^+\) and \(n=m+1\). Lemma~\ref{lem:tag} supplies
exactly the bit used in~\eqref{eq:pos} and~\eqref{eq:neg}.
Apply Theorems~\ref{thm:main} and~\ref{thm:good}. In \(L\) the
arithmetic~\eqref{eq:arith} already holds, so omit the preliminary
adjustment.
\end{proof}

With the cardinal parameter \(\gamma^+\), this gives the instances
\(\gamma=\omega_i\), \(1\le i<\omega\), of the first question in
Friedman, Wu and Zdomskyy~\cite[Problem~3.4]{FWZ}, including
forcing over \(L\). The large
power set here is already at the predecessor of the cardinal
carrying the ideal. For comparison, Cox and L\"ucke
\cite[Theorem~1.3]{CL} treat large values of \(2^{\omega_2}\)
with \(\Delta_1\)-definability of the ideal on \(\omega_2\) and
forcing axioms compatible with \(\CH\), starting with
\(2^{\omega_1}=\omega_2\). We make no claim concerning the
\(\gamma=\omega\) or Martin's axiom clauses of Problem~3.4.

\section{Limits of the method}\label{sec:cohen}

\subsection{A terminal Cohen product}

Lemma~\ref{lem:level} reads individual reals at countable levels.
The next argument explains why a terminal Cohen product cannot
do the work of the last iteration.

\begin{proposition}\label{prop:cohen}
Suppose \(I\subseteq J\), \(\abs I\ge K\), and
\(p\in\Add(\omega,I)\) forces a parameter-free \(\Pi_2\) sentence
\(\psi\) over \(H\). Then \(p\), viewed in \(\Add(\omega,J)\),
forces the same assertion.
\end{proposition}
\begin{proof}
Use finite conditions and write \(\psi\) as
\(\forall x\,\exists y\,\vartheta(x,y)\) with bounded matrix,
allowing finite tuples. Here \(V\) denotes the ground universe. Let \(G\) be generic
on \(J\) with \(p\in G\).
Each \(x\in H^{V[G]}\) belongs to the corresponding \(H\) of a
subextension on at most \(K\) ground coordinates. Indeed code
membership on the transitive closure of \(\{x\}\) by a relation on
an ordinal of size at most \(K\) with a distinguished element.
A nice name for the relation uses at most \(K\) coordinates by
the ccc. The relation is well-founded and extensional in the
subextension, and its transitive collapse agrees with that in the
full extension.

Enlarge this support in the ground model to \(I'\subseteq J\) of
size \(\abs I\) containing the support of \(p\). A bijection
\(I\to I'\) fixing the support of \(p\) transfers the forcing assertion.
The restricted generic on \(I'\) therefore gives a witness \(y\)
for \(x\). It remains in \(H^{V[G]}\), and the bounded matrix is
absolute between the two transitive structures. This works separately
for each \(x\).
\end{proof}

Taking \(\abs J>\lambda\) rules out a terminal product of at least
\(K\) Cohen coordinates for any such \(\psi\) implying \(2^\omega=\lambda\)
in \(\ZFC\). The iteration instead adds branches of height \(\mu\).
Reading a real at a countable height need not recover a full branch.

\subsection{Further Knaster forcing}

Even one additional Knaster forcing can destroy a prescribed negative
answer in Theorem~\ref{thm:prescribe}.

\begin{proposition}\label{prop:ma}
Suppose there are \(\kappa\) distinct functions from \(\mu\)
to \(\mu\) with at most \(\mu\) distinct initial segments at each
countable height. For any \(i<\mu\) a Knaster forcing of size
at most \(\kappa\) makes \(E(i,\mu,\kappa)\) true.
Under \(\mathrm{MA}_{\aleph_2}\) all these tests already hold.
\end{proposition}
\begin{proof}
Use the given functions for a single tag \(i\). Choose real codes
for all countable ordinals. Label a nonfree triple by the code of
its splitting height and a free triple by the code for zero. Apply
the finite-string construction of Section~\ref{sec:pos}.
The proof of Lemma~\ref{lem:Q} uses no \(\CH\) assumption. The old
prefix lists suffice after the forcing, so
Lemma~\ref{lem:positive} gives the desired witness.

For the second assertion require every vertex to occur, lengths
to be unbounded, and, for every triple and every column in its
label, a simultaneous one beyond each prescribed natural number.
These are at most \(\kappa\) dense requirements. In any filter meeting
them, absent columns have only finitely many earlier exceptions
once the triple occurs. Thus the same proof applies to that filter.
\end{proof}

In the \(\CH\) model any \(\kappa\) distinct functions have the
prefix bound, which persists for that family. Thus in our extensions
the coding of a proper \(S\) precludes \(\mathrm{MA}_{\aleph_2}\).

\Needspace{8\baselineskip}
\subsection{Two questions about the finite argument}

Can a good \(\Sigma_1(\omega_2)\) well-order of \(\pow(\omega_2)\)
coexist with a supercompact cardinal, Martin's axiom and
\(2^\omega=\aleph_3\)? Proposition~\ref{prop:ma} concerns this
particular test, so it does not settle that question.

The second question asks whether a parameter-free \(\Pi_2\)
sentence over \(H(\aleph_{\omega+1})\) can be forced to determine
\(2^\omega=\aleph_{\omega+1}\). The next section answers it and
determines the higher powers through \(\aleph_\omega\) as well.

\section{Counting through the first singular cardinal}\label{sec:singular}

We now let \(K=\aleph_\omega\), \(\lambda=K^+\), \(H=H(\lambda)\),
\(\mu=\omega_1\) and \(\kappa=\omega_2\). In
Definition~\ref{def:graph} the top table lives on \(K^2\).
Here there is no preceding cardinal from which to recover it by
\eqref{eq:tableaddress}. Even with the table in hand, the
uniqueness proof for \eqref{eq:read} would fail. Exchange each
\(n<\omega\) with \(\aleph_n\) and fix all other ordinals below
\(K\). For \(\omega\le\xi<K\) the image of \(\xi\) under this
permutation is unbounded in \(K\), whereas its image under
the identity is bounded.

We put the positions on branches instead. A single level of the
tree can see only countably many nodes. A finite tuple of indices, however, will eventually be
represented by distinct nodes for distinct indices, and from then on
can carry its own information. We use two kinds of trees. A branch
of \(U\) identifies a position. A branch of one of two trees
assigned to a cell at that position certifies the bit in the cell.
We must exclude extra branches of \(U\) and branches on the wrong
side of a cell. The two exclusions have different proofs.

\subsection{A finite test for the height}\label{sec:height}

We describe once how to remove the parameters \(K,\mu,\kappa\)
and the set of finite alephs from a universal-existential assertion.
Universally present \(o,S,k,U\), asking by a bounded test for
\(o=\omega\), \(o\in S\), \(S\) a set of ordinals and \(k=\bigcup S\).
Write \(a\to b\) when \(a<b\) and some list in \(U\) supplies for
each \(\gamma<b\) an injection of \(\gamma\) into \(a\).
Each member of \(S\) must have an outgoing step in \(S\), and each
other than \(o\) an incoming step there. If needed, also challenge
the first two steps \(o\to u\to v\) with \(u,v\in S\).

Accept failed preliminaries, or allow an existential reply injecting
some larger member of \(S\) into a smaller one. Otherwise require
the given matrix with the challenged parameters. Without such an
escape each step from a cardinal is to its successor cardinal.
Every member is reached in finitely many steps from \(o\), since
following incoming steps backwards must terminate. Conversely the
outgoing steps starting at \(o\) give every finite aleph. Thus \(S\)
consists exactly of the finite alephs, \(k=K\), \(u=\mu\) and
\(v=\kappa\). Any possible escape is small enough to be in \(H\),
and the true challenge exists there since \(K\cdot K=K\).
This proves equivalence at the intended height. In particular no
infinitary conjunction has been used.

\subsection{Putting labels on exactly the branches}

\begin{lemma}\label{lem:labels}
Assume \(\CH\), let \(I\) be an infinite set of size at least
\(\aleph_1\), and fix \(\ell:I^4\to 2^\omega\). A countably closed
\(\aleph_2\)-Knaster order of size at most \(|I|^\omega\) adds
a tree \(U\) of height \(\mu\) with countable levels and a list
\((B_i:i\in I)\) of distinct branches. Each ordered quadruple of
nodes at a common level has a real label. Along any four listed
branches the labels are eventually constant with value the
prescribed \(\ell\), allowing repetitions.

The list exhausts the cofinal branches even after a subsequent
countably closed forcing followed by a ccc forcing. These two
forcings may be names over their respective prefixes.
\end{lemma}
\begin{proof}
Use a nonempty countable support \(s\subseteq I\) and a countable
ordinal \(h\). For each \(i\in s\) specify \(b_i:h\to\omega\).
Equality of values at a level implies equality at every earlier
level. Nodes at \(\alpha<h\) are the attained values there tagged
with \(\alpha\). Give labels to all quadruples on each such level.
A stronger condition may enlarge the support and height, preserves
the old histories, adds no nodes on old levels and leaves their
labels unchanged. On every new level the quadruples of \emph{old}
indices must have their prescribed labels.

To add indices copy an existing history. To raise the height,
at each new level assign distinct integers to all indices now
present and use the prescribed labels. Both operations are dense,
as is separation of each pair. A countable decreasing sequence has
a lower bound by union, extending each history along the tail on
which it is present. For the chain condition take a \(\Delta\)-system
of supports of size \(\aleph_2\). Thin to the same height, the same
set of histories and labels, and agreement on the root. There are
only \(\aleph_1\) possibilities by \(\CH\), since even the set
of histories is countable. The union of two conditions at this
height is a common extension. This proves the forcing bounds and
also explains why coincident histories are permitted until a
later extension separates them. In the limit the predecessor relation
is given by the histories. The assertion about eventual labels
follows as soon as the four indices are present.

We prove exhaustiveness with the later forcings included. Denote
the first order by \(D\), the next by \(\dot A\), and the ccc
order by \(\dot R\). Suppose \((p,\dot a,\dot r)\) forces a new
branch distinct from all \(B_i\). In the \(D*\dot A\) extension,
for each \(i\) a countable maximal antichain below \(r\) deciding
a disagreement bounds its level by some countable ordinal.
Strengthen in \(D*\dot A\) to bound all these ordinals for
\(i\in s_p\) by a single ground ordinal. Raise the first height
above the bound. Keep the same name \(\dot r\) throughout. We have
bounded all possible first disagreements below it, without having
to choose a descending sequence in the ccc order. Repeat for the
new support, making the heights strictly increase, for \(\omega\)
rounds.

At their supremum add one level with precisely the histories of
the union support, separated and labelled as above. This particular
lower bound in \(D\) forces that the second coordinates form a
decreasing sequence, so we may choose a name for a lower bound
in \(\dot A\). Every possible node of the proposed branch at the
new level belongs to a history from one of the rounds. Agreement
there implies agreement below the associated disagreement bound,
a contradiction. In particular we never have to decide which of
the countably many top nodes the ccc name will use. The argument includes either later forcing trivial.
\end{proof}

A ccc forcing can add a branch to an \(\omega_1\)-tree. In this proof
the level excluding all possibilities
is constructed while the tree is still being built.

\subsection{Recognizing a position without listing the indices}

Use \(I=\lambda\). For each \(b<\lambda\) put \(d_b=|b|\), including finite \(b\),
and choose a surjection \(e_b:d_b\to b\), using the empty function
for zero. What the labels will remember about \(e_b\) is just the
order it induces on the indices, with ties allowed. Also suppose
that we have trees \(T_{b,x,j}\) of height \(\mu\) for \(b<\lambda\),
\(x<K\), \(j<2\), coded by the three predicates of
Section~\ref{sec:tables}. Prescribe the following bits of the label
at \((b,x,y,z)\), setting unused bits to zero.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Bit & Assertion encoded\\
\midrule
\(0,1,2\) & \(d_b=0,\ d_b=\omega,\ d_b=K\), respectively\\
\(3\) & \(d_b=|x|^+\), with ordinary successor at finite cardinals\\
\(4\) & \(x,y<d_b\) and \(e_b(x)<e_b(y)\)\\
\(5+2t+j\) & \(M_t^{T_{b,x,j}}(y,z)\), for \(x<K,\ y,z<\mu,\ t<3,\ j<2\)\\
\bottomrule
\end{tabular}
\end{center}
We read a bit by supplying a threshold below \(\mu\) and testing its
value at every later level. Fill unused arguments by repeating
the first branch. The following procedure uses the branches for
positions below \(K\) and just one further requested branch.

For an ordinal \(a<\lambda\), ask for a branch, a width
\(d\le\min(a,K)\) from \(\omega\cup S\cup\{K\}\), and a surjection
\(f:d\to a\). Check the appropriate positive bit among \(0,1,2\)
at a distinguished width. Otherwise take the preceding cardinal \(x\)
in this displayed set and test bit \(3\) with the branch for \(x\).
For each \(x,y<d\) use the branches for \(x,y\) and require the
eventual value of bit \(4\) to be the truth value of \(f(x)<f(y)\).

\begin{lemma}\label{lem:locate}
If the branch list is exact and the labels have the indicated
eventual values, these tests identify every position below \(K\)
and then any one requested position below \(\lambda\).
\end{lemma}
\begin{proof}
Induct on \(a<K\). All auxiliary positions are below \(a\).
If the branch is \(B_b\), the first test forces \(d=d_b\).
The strict comparisons then give an order isomorphism
\(e_b(t)\mapsto f(t)\) from \(b\) to \(a\). Indeed equality
is failure of both strict comparisons, and both maps are onto.
Thus \(a=b\). This also covers the empty domain. The same proof
applies to the extra request since the auxiliary positions are
all below \(K\). The prescribed data themselves pass.
\end{proof}

For example, to identify a position of size \(\aleph_4\) one
uses the already identified position \(\aleph_3\) to name the
width. For a position of size \(K\) there is no preceding
cardinal. Bit \(2\) replaces that step. For instance, every
\(b\) in \([K,\lambda)\) has that same width. It is the comparison
on \(K\), with tied indices identified, that distinguishes \(K\)
from \(K+1\) and from every other position in this interval.

\Needspace{13\baselineskip}
\subsection{The sentence and its realization}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,thick,
 box/.style={draw=grayline,fill=accent!3,inner xsep=7pt,inner ysep=4pt},
 flow/.style={->,draw=accent},note/.style={font=\footnotesize,text=ink}]
\node[box] (b) at (0,1.35) {\(B_b\)};
\node[box] (x) at (0,.45) {\(B_x\)};
\node[box] (u) at (0,-.45) {\(B_u\)};
\node[box] (v) at (0,-1.35) {\(B_v\)};
\node[box,align=center] (l) at (3.2,0) {eventual label\\\(\ell(b,x,u,v)\)};
\foreach \i in {b,x,u,v}{\draw[flow] (\i.east) -- (l.west);}
\node[box,align=center] (t0) at (7.6,1) {predicates of \(T_{b,x,0}\)};
\node[box,align=center] (t1) at (7.6,-1) {predicates of \(T_{b,x,1}\)};
\draw[flow] (l.east) -- node[note,above,sloped]{even offset} (t0.west);
\draw[flow] (l.east) -- node[note,below,sloped]{odd offset} (t1.west);
\node[box,draw=accent] (s0) at (11.65,1) {\(x\notin X_b\)};
\node[box,draw=accent] (s1) at (11.65,-1) {\(x\in X_b\)};
\draw[flow] (t0.east) -- node[note,above]{branch} (s0.west);
\draw[flow] (t1.east) -- node[note,above]{branch} (s1.west);
\end{tikzpicture}
\caption{Reading position \(x\) of entry \(b\). Vary \(u,v<\mu\)
to recover the tree predicates from offsets \(2t+j\) after the
first five bits. In the forcing extension exactly one of the
two trees has a cofinal branch. A certificate supplies that branch.}
\label{fig:bit}
\end{figure}

The edge relation of \(U\) (include equality of present nodes)
and the level labels together can be stored in a subset of \(\mu\).
Use the tuple ranks of Section~\ref{sec:logic} with finitely many
tags, arities padded to one fixed length, for level numbers, node
numbers and label positions. For a proposed code \(a\subseteq\mu\) require
\(\ksel(a)\) as in~\eqref{eq:key}. A branch is a function from
\(\mu\) to \(\omega\) satisfying the edge test at every pair
of levels, including equal levels.

Define \(R(b,X,w)\) by requiring an ordinal \(b\), \(X\subseteq K\),
and the following data in \(w\).
\begin{enumerate}
\item Supply the code and the positive evidence for its bits.
Give the list of branches and tests of Lemma~\ref{lem:locate}
for all \(a<K\) and for \(b\).
\item For every \(x<K\) supply a cofinal path of nodes in \(\mu\)
through the tree at \((b,x,\chi_X(x))\). Test levels and strict
predecessors by the corresponding eventual bits in the last line
of the table, using the identified branches for the arguments.
\end{enumerate}
For a path \(p\) the level test at \(\alpha\) reads the height
predicate on \((p(\alpha),\alpha)\). For \(\alpha<\beta\) the order
test reads the predecessor predicate on \((p(\alpha),p(\beta))\).
Use the same list for repeated requests below \(K\).
Once these data are supplied, all remaining searches are bounded. In particular
all occurrences of eventual agreement have their thresholds in a
supplied list, and there is a separate requirement of totality over
the indicated tuples. There are at most \(K\) tests and each
individual witness is in \(H\). The list observation of
Section~\ref{sec:logic} applies at this singular \(K\) as well.
Figure~\ref{fig:bit} illustrates the path test.
Use clauses \eqref{eq:L}, \eqref{eq:T}, \eqref{eq:S} and
\eqref{eq:U} with this \(R\), omitting the stationarity bit and
its variables. Apply Section~\ref{sec:height}. This gives the single sentence \(\sigma\).

In every universe satisfying it, the graph is a function from
\(\lambda\) onto \(\pow(K)\). The fresh real clause gives
\(2^\omega>K\). As in Proposition~\ref{prop:bound}, these two facts
give the plateau independently of how the graph was realized.

\begin{proof}[Proof of the forcing assertions of Theorem~\ref{thm:singular}]
First assume \(\CH\) and \(2^K=\lambda\). Hence \(\lambda^K=\lambda\).
Use Lemma~\ref{lem:trees} at \((\theta,\rho)=(\omega,\mu)\)
to add the \(T_{b,x,j}\) with all finite products on distinct
indices ccc. Next apply Lemma~\ref{lem:labels} with the specified
labels. In that extension prescribe the signed bits of the code
of \(U\) by Theorem~\ref{thm:prescribe}, using its countably
closed \(\AAp\) followed by
\(\QQ\times\Add(\omega,\lambda)\). Finally, in blocks \(b<\lambda\)
of length \(K\), choose the tree \(T_{b,x,\chi_{X_b}(x)}\)
at step \(x\), with finite supports. Here \(X_b\) is given by
a name over the preceding blocks and the initial product.
The ordinal length \(K\cdot\lambda=\lambda\) is fixed in advance.

The closed stages are countably closed, \(\aleph_2\)-cc and of
size at most \(\lambda\) in their respective grounds. For the first
use countable supports and \(\lambda^\omega=\lambda\).
They preserve cardinals, cofinalities, \(\CH\) and \(2^K=\lambda\).
Indeed each nice subset name uses at most \(K\) entries, and
\(\lambda^K=\lambda\) counts the names. The finite tree products
stay ccc through these steps and the Knaster product by
Lemma~\ref{lem:preserve}. The proof of Lemma~\ref{lem:iteration}
now applies verbatim to any choices. It preserves ccc of all
unused finite products, including the opposite sides. Thus the
entire forcing after \(\AAp\) is ccc. In particular the last
assertion of Lemma~\ref{lem:labels} applies to exactly this tail.
The prescribed code is unique by Theorem~\ref{thm:prescribe}.
Each chosen tree has a branch, and an opposite tree cannot have
one by splitting and ccc.

Schedule the \(X_b\)'s by Lemma~\ref{lem:schedule}, with \(K\)
positions per block. Its proof uses \(K<\cf(\lambda)\) and
\(\lambda^K=\lambda\) in the model just before the ccc forcing.
In particular the support of every final nice name is bounded in
the block index even though it need not be bounded in a block.
Indeed it mentions at most \(K\) finite supports. Its restriction
to an earlier complete prefix is therefore the very same name
once the prefix contains all those supports. A later block writes
its value, so the schedule also catches subsets added by the
tree iteration itself.
Together with Lemma~\ref{lem:locate} we obtain in the final model
\[
              H\models\exists w\,R(b,X,w)
                       \quad\Longleftrightarrow\quad X=X_b
            \qquad(b<\lambda,\ X\subseteq K).
\]
The Cohen reals give freshness. The iteration admits a dense
presentation of size at most \(\lambda\), by deciding the finite
lists of nodes as in Lemma~\ref{lem:schedule}. At each of the
finitely many earlier steps use a name for an enumeration of the
next order and strengthen to decide an index. This gives the same
size bound for a presentation of the whole forcing.

Conversely, if all cardinals are preserved, the old \(2^K\)
distinct subsets remain distinct and their number cannot exceed
\(K^+\). This proves the criterion, including necessity without
\(\CH\).

Over an arbitrary ground first force \(\CH\), if needed, by
countable partial functions from \(\omega_1\) to the old continuum.
The generic union is onto by density, and closure adds no reals.
Recompute \(K,\lambda\). If needed collapse the current \(2^K\)
onto size \(\lambda\) by partial functions from \(\lambda\) to
\(2^K\) of size less than \(\lambda\). Closure preserves cardinals
through \(\lambda\) and adds no subsets of \(K\). The preceding
construction now works and uses the very same sentence.
\end{proof}

One can specify the ground ordinal that becomes the first singular.
Put \(c=2^\omega\), \(d=2^c=\aleph_\delta\) and
\(T=\aleph_{\delta+\omega}\) in the original ground. Use successive
collapses onto \(\omega_1,c^+,T^+\) of \(c,d,2^T\), respectively,
with partial functions of size below the corresponding domain,
omitting trivial collapses. The first has size at most \(c\)
since \(c^\omega=c\). It preserves \(c^+\) and above.
The second has size at most \(d\) since \(d^c=d\) in the ground
and a name for a sequence of length at most \(c\) of ordinals
below \(d\) uses at most \(c\) decisions per entry. It preserves
\(d^+\) and above. The same count using the first two orders,
of combined density at most \(d\), bounds the number of subsets
of \(T\) before the last collapse by the old \(2^T\).
The infinite cardinals of finite index now begin
\(\omega,\omega_1,c^+,d^+,d^{++},\ldots\), so \(K=T\) and
\(\lambda=T^+\). The last collapse adds no subsets of \(T\).
Thus the preserving construction starts with \(\CH\) and
\(2^T=T^+\). The indices of \(T,T^+\) may have changed. Neither
this preparation nor the shorter one asserts full preservation
over an arbitrary ground.

\section{Well-orders from constructible names}\label{sec:names}

Given the list of Theorem~\ref{thm:singular}, why not order its
entries by first occurrence? This gives a well-order, but a good
order requires an existential definition of \emph{all} proper cuts
from \(K\) alone. The test of Section~\ref{sec:singular} used the
finite alephs in addition to \(K\). To verify them there we could
challenge every proposed list of cardinals. The definition of a
cut has no such universal block.

For Theorem~\ref{thm:tau} we instead put descriptions in a canonical
order and evaluate every one, even a malformed description. A
single subset \(A\) of \(K\) supplies the instructions. A witness
for a cut can then exhibit the entire computation up to the
first entry outside the cut.

\subsection{A small piece of the constructible universe}

We use an elementary observation repeatedly. A true existential
statement with bounded matrix and finitely many parameters in
\(H(k^+)\), for \(k\) infinite, has witnesses there. Take a
sufficiently large transitive rank containing the witnesses.
Collapse an elementary substructure of size at most \(k\) containing
them and the transitive closures of the parameters pointwise,
including the parameters themselves. The collapse fixes the
parameters and bounded absoluteness applies.

Here are details of a canonical enumeration, so that statements
about which descriptions come earlier can be checked by bounded
quantifiers. Use the ten G\"odel operations of
\cite[Definition~13.6]{Jech} on sets \(u,v\). They form the
unordered pair, the product, membership restricted to the product,
difference, intersection, union of \(u\), domain, inverse and two
permutations of triples (exchange the last two entries and cycle the
entries). Number these operations from \(0\) to \(9\) in this
order. We use Kuratowski pairs and left-associated triples, with
the cycle sending \((v,w,u)\) to \((u,v,w)\). Define
\[
 \begin{aligned}
 D(M)&=M\cup\{M,\varnothing\}\cup\bigcup M
               \cup\{G_i(u,v):i<10,\ u,v\in M\},\\
 J_\alpha&=\bigcup_{\beta<\alpha} D(J_\beta).
 \end{aligned}
\]
These \(J_\alpha\) denote just this recursion. Its union over all
ordinals is transitive, closed under the ten operations and almost
universal, since a set of admission stages is bounded and each
stage is itself admitted. By \cite[Theorem~13.9]{Jech} the union
is an inner model of \(\mathsf{ZF}\). It contains \(L\) by minimality
and is contained in \(L\) by absoluteness of the recursion.

A trace through a given ordinal is verified by checking a function
on the indicated initial segment and both inclusions at each step.
Use a supplied transitive set closed under ordered pairs and
containing all the stages. In the operation tests every required
element lies in this set by transitivity and pairing, including
the permuted tuples. Conversely every element of an output must
have the prescribed origin. These are bounded conditions.
Induction gives the unique correct stages. For every uncountable
cardinal \(\chi\), including singular ones,
\begin{equation}\label{eq:site}
                       J_\chi=L\cap H(\chi).
\end{equation}
Indeed for \(\beta<\chi\) shrink a trace through \(\beta\) fixing
\(\beta\) to size at most \(\max(\aleph_0,|\beta|)\). Conversely,
for \(x\in L\cap H(\chi)\) shrink a trace admitting \(x\), fixing
\(x\) and allowing its admission ordinal to shrink with the trace.
If the transitive closure of \(\{x\}\) has size \(\nu\), use a
hull of size at most \(\max(\aleph_0,\nu)\). The collapsed trace
passes the same bounded checks, so its admission ordinal is below
\(\chi\). This argument needs no bound on a union of \(\chi\)
many smaller sets. In particular the computation
of \(J_K\) fits in \(H(K^+)\) and gives the same set in any forcing
extension at the same ordinal \(K\).

For clarity we describe one enumeration with repetitions. At
\(i=\pi(a,b,x,y)<\chi\) put
\[
 r_i=
 \begin{cases}
 G_a(r_x,r_y)&x,y<i,\ a\ne10,\\
 J_x&\text{otherwise},
 \end{cases}
\]
where indices larger than \(10\) mean pairing. The rank of a tuple
is at least its maximum, by induction using the earlier diagonal
tuples. Every stage below \(\chi\) occurs with tag \(10\), and
the unused coordinate \(b\) can delay any operation until both
arguments have appeared. The range is precisely \(J_\chi\).
For the less immediate inclusion, induction shows that the stage
sets and all their descendants occur. Applying an operation to two
objects already represented together with their descendants
introduces only the output and, among its descendants, possibly
new finite pair constructions on old components. These are also
represented. Taking \(\bigcup M\) in the step needs only descendants
of elements of \(M\). This proves the induction. The reverse
inclusion uses closure of \(J_\chi\) under the operations.

A proposed initial computation through \(i\) is checked using tuple
ranks, stage traces and the recursion above. In particular these
computations agree on overlaps. In \(L\) each one for \(i<K\)
belongs, with suitable witnesses, to \(H(K)\) by shrinking while
fixing \(i\). Thus when \(J_K=H(K)^L\), first occurrence in this
enumeration gives a first-order way inside \(J_K\) of selecting an
object satisfying any specified first-order test there. The selection
is used only for individual objects at a time.

\subsection{An evaluator and two universal challenges}

A clause \((B,D)\) is true at \(A\subseteq K\) if
\(B\cap A\ne\varnothing\) or \(D\setminus A\ne\varnothing\).
A set \(c\) of clauses is true if all its pair entries are true.
For every set \(r\) define
\begin{equation}\label{eq:eval}
 v_A(r)=\{v_A(s): (s,c)\in r\text{ for some }c\text{ true at }A\}.
\end{equation}
Ignore nonpairs. Rank decreases at every recursive call, so the
evaluation is total. A bounded certificate supplies a graph on a
transitive set containing \(r\), checking both directions of this
equation at every argument. For \(r\in H(K^+)\) its recursive
descendants and all their values together have hereditary size
at most \(K\), since every member of a value is itself such a value.
In particular evaluation has small certificates.

Fix a bounded test \(B(K,M,A)\) requiring \(A\subseteq K\).
In the intended models it will check a record of bits and branches
using \(M=J_K\). For the moment it can be any such test. Over
\(H(K^+)\) use freshness \eqref{eq:L} with \(r_0=\omega\) and
the following instruction for arbitrary \(x,y\).
Supply \(M,A,r\), with a trace for \(M=J_K\), and require
\begin{align*}
 &B(K,M,A),\qquad
 B(K,M,x)\land B(K,M,y)\ \Longrightarrow\ x=y,\\
 &r\in L,\qquad v_A(r)=x .
\end{align*}
Certify \(r\in L\) by a trace admitting it. All existential data
come after the challenge. This is a \(\Pi_2\) formula with
parameter \(K\), since the test of \(M\) fixes its value before
the comparison is interpreted. Although \(A\) is supplied afresh
for each \(x,y\), the comparison makes it unique.

\begin{proposition}\label{prop:recipe}
For every infinite \(K\), this formula implies the plateau and
good \(\Sigma_1(K)\) orders of \(H(K^+)\) and \(\pow(K)\) of type
\(K^+\). Both comparisons are \(\Delta_1(K)\) over \(H(K^+)\).
\end{proposition}
\begin{proof}
At \(\chi=K^+\) the sequence \(v_A(r_i)\), \(i<\chi\), is onto
\(H(\chi)\) by~\eqref{eq:site}. For \(\pow(K)\) replace ineligible
values by \(\varnothing\). This bounds \(2^K\) by \(\chi\), so
freshness gives the plateau. Order each domain by first occurrence.
Both order types are \(\chi\), by Cantor's theorem and initiality
of \(\chi\).

For an arbitrary ambient set \(s\), supply the trace for \(J_K\),
a passing record and an ordinal \(i\) with an injection into \(K\).
Compute the enumeration and values through \(i\). Require \(s\)
to be exactly the range strictly before \(i\), with the value at
\(i\) outside \(s\). This proves that \(i\) is a first occurrence. The injection
certifies \(i<K^+\) even when the certificate is tested in the
universe. It is essential to check the values at \emph{every}
earlier index, including repetitions and defaults.
All tests after the witnesses are supplied are bounded. A purported
record is a subset of \(K\) and the trace fixes \(M\), so the
uniqueness in \(H(\chi)\) applies even to ambient witnesses.
Every proper cut has such a certificate by the construction.
Separating cuts witness comparison, and equality, reverse comparison
or ineligibility witness its complement. Shrinking witnesses gives
both definitions over \(H(\chi)\).
\end{proof}

The name clause implies \(H(K^+)\subseteq L[A]\), by absolute
recursion in~\eqref{eq:eval}. We will prove the clause directly.
This avoids assuming that membership in \(L[A]\) alone supplies
an evaluation of the specified form.

\section{Selecting branches at cofinally many heights}\label{sec:forest}

The forcing for Theorem~\ref{thm:tau} has two levels of description.
In a larger extension both sides of every binary choice have
branches. We keep only the bits and their selected branches.
The smaller extension must lose every opposite branch and retain
enough information to evaluate every small name.

\subsection{The forests in the ground}

For now work in \(L\). Let \(\theta\) be a regular uncountable
cardinal and \(\rho=\theta^+\). We need \(\theta\) normal splitting
trees of height \(\rho\) on ordinal labels below \(\rho\), with
levels of size at most \(\theta\) and upper bounds for chains of
length less than \(\theta\). Require the \(\rho\)-chain condition for
each full product of fewer than \(\theta\) distinct trees and also
when one factor is replaced by two cones of that tree above
incompatible nodes. Call such a family a forest.

Here is the precise tree input. Jensen's diamond in \(L\)
\cite[Theorem~1.2]{Rinot} applies to the stationary set of ordinals
of cofinality \(\theta\) below \(\rho\). Together with GCH this
gives the Hausdorff, \(\theta\)-complete, \(\theta\)-free
\(\rho\)-Suslin tree constructed in the proof of
\cite[Corollary~1.11]{BR}. We use the normal splitting construction
with the completeness modification there
\cite[\S4.2 and Theorem~6.2]{BR}. The intermediate tree is what
is needed here. Freedom concerns synchronized tuples above
\emph{distinct} roots on a common level
\cite[Definition~1.3]{BR}.

Take \(\theta\) distinct roots on one level and use their cones,
reindexing heights in order. Such a level exists by splitting
off a path to level \(\theta\) at each earlier step and extending
the alternatives to that level. In the two-cone test all roots
in the original tree are still pairwise incompatible. To see the
product conclusion, strengthen the members of a proposed antichain
of size \(\rho\) to reach a common lower bound on heights above
all roots. Thin to fixed projections there, using
\(\theta^{<\theta}=\theta\). Those projections are distinct in
different positions. Raise each tuple to synchronized height
by normality and regularity. This contradicts freedom.

For completeness the same forest can be obtained directly by
sealing products with diamond. Build the \(\theta\) trees of
binary strings together. Split at successors and include all branch
unions at limits of cofinality \(<\theta\). The width bound follows
by restriction to a cofinal sequence. At a stage \(\alpha\) of
cofinality \(\theta\) give every earlier node its own label in its
tree. Each label follows an increasing path starting there. All labels
are fixed before any paths are extended at this stage.
Decode the guess as a product specification and a maximal antichain
in its synchronized restriction below \(\alpha\). For a valid guess
schedule all assignments of labels to the positions, injective
within each repeated tree. Also schedule every path to reach
cofinally many heights below \(\alpha\). There are at most \(\theta\)
tasks. At a tuple task raise the paths to a common height above
the roots. If they are in the specified cones, extend them together
through a compatible member of the antichain. Otherwise they can
never realize the tuple. At proper limit rounds use the earlier
short unions. At the end take exactly the resulting endpoints.
Every eligible tuple of endpoints has representatives distinct
within a repeated tree, so it extends an antichain member.

To justify the guesses number each level during the construction
by ordinals below \(\theta\). A synchronized tuple is coded by
its height and one ordinal below \(\theta\), using
\(\theta^{<\theta}=\theta\) for the indices and level numbers.
Include the specification and roots with separate tags. On a club
the coding and inverse maps respect restriction. For a maximal
antichain of the final synchronized product choose a compatible
member for every tuple. At each height the chosen heights are
bounded below \(\rho\). On a club closed under these bounds the
restriction is maximal, since compatible synchronized tuples are
comparable. A correct guess there seals the antichain below
\(\alpha\), bounding its size by \(\theta\). This proves the same
input without using a reduced-power conclusion.

\subsection{The record at the first singular}

Write
\[
 \theta_n=\aleph_{2n+1},\qquad \rho_n=\theta_n^+,\qquad
 I_n=[\sup_{j<n}\theta_j,\theta_n).
\]
At each width \(\theta_n\) use the first forest in the enumeration
of Section~\ref{sec:names} at \(K\), indexed by
\((\xi,i)\in I_n\times2\). Code the levels and predecessor
relations as sets of triples. Everything needed to select a
particular forest is first-order over \(M=J_K\). In the ground
\(M=H(K)\). A failure of any required property has a witness of
hereditary size at most \(\rho_n<K\), including a proposed
antichain in one of the short products. To locate \(\xi\) use
the least odd finite aleph above it, recognized by finite
successor steps inside \(M\). These computations are unchanged
when \(J_K\) is computed in the extension.

Use address \(\pi(0,\xi,0,0)\) for the one bit at \(\xi\), and
\(\pi(1,\xi,\gamma,v)\) for the node \(v\) at level \(\gamma\)
in its selected tree. For each \(\xi\in I_n\) the bit \(i\)
selects the tree indexed by \((\xi,i)\). Require exactly one
correctly levelled node at each \(\gamma<\rho_n\), with strict
predecessors in the indicated order. Prohibit every extraneous
address. This defines the bounded test \(B(K,M,A)\).
Indeed address calculations and forest lookups are fixed formulas
relativized to \(M\), and the remaining variables range over
\(K,M,A\) and their elements. One can require a response at every
level and reject conflicting pairs of cells, including an individual
cell compared with itself to check its level. No test asks that
the other tree lack a branch. Apply Section~\ref{sec:height} to
the formula of Proposition~\ref{prop:recipe} with this \(B\).
The resulting sentence is \(\tau\).

\subsection{The full product}

We give the estimates also for later use. Let \(K\) be singular of
countable cofinality in \(L\), and take increasing uncountable
successor cardinals \(\theta_n\) cofinal in \(K\), with
\(\rho_n=\theta_n^+<\theta_{n+1}\). At width \(\theta_n\) use
any chosen collection of at most \(\theta_n\) distinct trees in
one forest there. Let \(P_n\) be their product with supports of
size \(<\theta_n\) and take the \emph{full} product
\(P=\prod_{n<\omega}P_n\).

\begin{lemma}\label{lem:product}
The forcing \(P\) has size at most \(K^+\) and full preservation.
The same holds with any one coordinate deleted. An omitted tree
at a used width has no cofinal branch in the extension, and an
included tree has precisely its generic branch. These branch
conclusions persist after taking a product with any forcing \(Q\)
of size \(<\theta_0\) and finite Cohen forcing on any set.
\end{lemma}
\begin{proof}
Each \(P_n\) is \(<\theta_n\)-closed and has size
\(\le\rho_n^{<\theta_n}=\rho_n\) by GCH. It is \(\rho_n\)-cc.
Thin a proposed antichain to a \(\Delta\)-system of supports and
use the product property on the root. Compatible root restrictions
amalgamate on the disjoint remainders. The same proof, including
specified coordinates in the root, works with an extra omitted
tree or with a second incompatible cone opposite a specified
coordinate restricted to its first cone. The full size is at
most \(K^\omega\le 2^K=K^+\).

For a regular uncountable \(\nu<K\) cut just before the first
width at least \(\nu\). The tail adds no sequences of lengths below
that width. If the head is nonempty, its last height \(\rho\)
is at most \(\nu\). It is \(\rho\)-cc by the size of the earlier
factors and the last chain condition, and remains so after the
tail. Indeed a new antichain of length \(\rho\) would be a new
sequence of ground elements of length less than the first tail
width. Thus \(\nu\) stays regular. The cofinal sequence of preserved
cardinals keeps \(K\) a cardinal of cofinality \(\omega\).

At \(\lambda=K^+\) consider a name for a function \(f:K\to\lambda\).
For a fixed \(n\) take the tail strictly above \(n\) first.
It adds no \(\rho_n\)-sequences of ordinals. The head through \(n\)
has size at most \(\rho_n\), so the possible values for
\(f\restr\rho_n\) below a condition forcing the asserted type
are covered by a list of length \(\rho_n\), indexed by arguments
and deciding conditions. The list is in the ground and has a
strict bound below \(\lambda\). This argument does not presuppose
regularity of \(\lambda\) after the tail. In the full extension
take the least strict bounds for the actual restrictions. Their
countable sequence belongs to the ground by countable closure of
\(P\), hence is bounded in \(\lambda\). Thus \(f\) is bounded.
This preserves regularity and cardinality of \(\lambda\), since
every smaller nonempty ordinal is a ground image of \(K\).
Higher regulars are preserved by size. Preservation of infinite
regular cardinals preserves all cardinals by taking limits, and
all ordinal cofinalities by comparison with ground cofinal maps.

At a used width the upper tail preserves the chain condition
calculations just made. By Lemma~\ref{lem:preserve} the omitted
tree stays \(\rho_n\)-cc, as does a cone incompatible with the
generic path below a condition fixing its divergence. Earlier
factors and \(Q\) together have size \(<\rho_n\), and finite Cohen
forcing is \(\rho_n\)-Knaster. Thus neither protected tree can
acquire a branch, since splitting would give an antichain. A
second branch in a used tree would diverge into just such a cone.
\end{proof}

\subsection{What the selected branches reveal}

We spell out the recovery of names. This will also allow starting
grounds which agree with \(L\) only on small sets. Use the full
product \(P\), a possibly trivial separative \(Q\) of size
\(<\theta_0\) on an ordinal, and \(C=\Fn(K,2,{<}\omega)\).
For the moment put \(Q=1\) and take both sides of every tree pair
in the fixed record. Store the Cohen bits and the corresponding
selected branches in \(A\). In the later application interleave
the bits of the \(Q\)-generic, padded by zeros, with the Cohen
bits by a fixed constructible bijection. A selector bit there may
control several pairs.

In the completion of \(P\times Q\times C\) take the complete
subalgebra \(\mathbb B\) generated by the Boolean values of the
individual bits of \(A\). Write \(\pi_{\mathbb B}(q)\) for the
least member of this algebra above the Boolean cone of an outer
condition \(q\). Such projections are dense in \(\mathbb B^+\),
since below any positive member we can take an outer condition.
This fixes a forcing of size at most \(K^+\) in the ground. We
call its extension \(N\). Every such generic lifts to an outer
generic in a further quotient extension.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:cone}
The projection \(\pi_{\mathbb B}(q)\) is the Boolean value of
the conjunction of the following tests on the record.
\begin{enumerate}
\item The specified Cohen bits and, when present, the membership
of the \(Q\)-condition in the \(Q\)-generic hold.
\item At each supported tree coordinate of \(q\), if its side
is selected, the recorded branch passes through its specified node.
\end{enumerate}
Any further fixed fields, such as the absence indicators used
below, have ground values.
\end{lemma}
\begin{proof}
Let \(c_q\) be the conjunction. It belongs to \(\mathbb B\), and
\(q\) forces it, so \(\pi_{\mathbb B}(q)\le c_q\).
For the converse take any outer condition \(r\) forcing \(c_q\).
Its Cohen part extends that of \(q\). Its \(Q\) part forces the
condition \(q_Q\) into the generic, so we can strengthen that
part to extend \(q_Q\). Denote the refinement again by \(r\).
Replace the \(Q,C\) parts of \(q\) by those of \(r\) and delete
from its tree support all coordinates whose sides are now forced
unselected by these parts.

The deletion preserves every assertion in \(\mathbb B\) forced
before deletion. Indeed below the fixed \(Q,C\) parts split the
ground product into the deleted coordinates and the remaining
ones. Restriction of every generator depends only on the remaining
ones, including \(Q,C\). The range of the complete embedding of
the remaining algebra is closed under complements and ground
joins, so the assertion holds for the whole generated algebra.
In particular the trimmed condition still forces
\(\pi_{\mathbb B}(q)\).

At any retained common coordinate the nodes of \(q\) and \(r\)
are compatible. Extend the bit factors to select just this side.
The conditional test then forces the generic through the node
of \(q\), while \(r\) places it through its own node. These extensions of the bit factors are tests of compatibility
one coordinate at a time. They need never be combined. With the
original bit factors of \(r\) unchanged, take the stronger node
at each common coordinate and the union of the two supports.
At each width this union is still small. The result extends \(r\)
and the trimmed condition, so it forces \(\pi_{\mathbb B}(q)\).
This proves \(c_q\le\pi_{\mathbb B}(q)\) by density.
\end{proof}

\begin{lemma}\label{lem:smallnames}
Suppose the projected order has size at most \(\lambda=K^+\)
and preserves \(K\) and regularity of \(\lambda\). If ground sets
of hereditary size at most \(K\) are constructible, each
\(x\in H(\lambda)^N\) has the form \(v_A(r)\) for a constructible
\(r\in H(\lambda)^N\).
\end{lemma}
\begin{proof}
First observe that a list of at most \(K\) antichains can be
reduced, below a stronger condition, to subfamilies of size at
most \(K\) with the same predensity where applicable. Number the
conditions by ordinals below \(\lambda\). In the extension the
labels of the antichain members hit by the generic are bounded
in \(\lambda\). Strengthen once to force a ground bound and keep
only earlier labels. This works for nonmaximal antichains as
well, taking a default for no hit.

More precisely, if a discarded member were compatible with the
strengthening, their common extension would force a hit beyond
the bound. We are reducing the antichains only below this one
condition. There is no chain condition assumption at \(\lambda\).

Densely below any condition forcing a name to have hereditary
size at most \(K\), it has an equivalent name with at most \(K\)
nodes, counting conditions as labels. To see this, induct on the
rank of the name. Enumerate its interpreted members by a partial
list on \(K\). For each position use a maximal antichain deciding
absence or identifying its value with the interpretation of an
immediate subname. A condition identifying a member forces that member to have
hereditary size at most \(K\). Thus while forming the antichain we
can refine to obtain a small equivalent name for the immediate
subname by the induction hypothesis. Apply the preceding bound to
these \(K\) antichains. Use the retained positive entries and their
small subnames. Below the
strengthening this gives exactly the required set. There are at
most \(K\) nodes in total, and the empty case is included.

A condition used as a label may itself have large transitive
closure. Choose one outer representative \(q\) per label in the
ground and replace the label by the tests of Lemma~\ref{lem:cone}. A bit \(i\) or its negative is coded by
\((\{i\},\varnothing)\) or \((\varnothing,\{i\})\). The implication
from bit \(i\) having value one to cell \(j\) uses
\((\{j\},\{i\})\), and from value zero uses
\((\{i,j\},\varnothing)\). A condition thus becomes a set of
at most \(K\) clauses on ordinals below \(K\). Translate all
pairs recursively. The resulting ground set has hereditary size
at most \(K\), so is constructible. Induction using~\eqref{eq:eval}
gives the original value. The truth lemma now gives the claim
for every \(x\) in the asserted domain.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:tau}]
For \(Q=1\), Lemma~\ref{lem:product} and ccc of \(C\) give full
preservation, which descends to \(N\) since any collapsing or
cofinal map would persist in the outer extension. The record
recovers \(K\) distinct Cohen reals by using a ground bijection
between \(K\times\omega\) and \(K\). They are distinct by dense
disagreements. The continuum cannot be \(K\), so freshness holds.

For a fixed \(\xi\), decide its bit \(i\) and consider the ground
subproduct omitting only the coordinate \((\xi,1-i)\), keeping
\(C\). On this event every field of the record is already in that
subextension. By Lemma~\ref{lem:cone} it can determine from the
record exactly which projected conditions are in the restricted
generic. These form a dense part of that filter, so the filter
itself belongs to the subextension. Hence the subextension
contains \(N\). The omitted tree
has no branch there by Lemma~\ref{lem:product}. The selected branch
belongs to \(N\) and is unique even in the outer model. This fixes
all the record fields. The argument deletes one coordinate at a time
and never requires a ground product indexed by a new subset of \(K\).
Lemma~\ref{lem:smallnames} supplies the remaining clause. Apply
Proposition~\ref{prop:recipe}.

If \(\pow(K)\subseteq L\), every set of hereditary size at most
\(K\) is constructible. Code the membership relation on a transitive
cover with a distinguished point by a subset of \(K\), using a
constructible pairing. Its well-founded collapse in \(L\) recovers
the point. The same coding of well-orders gives agreement on
cardinals through \(K^+\), and on cofinalities through \(K\).
All local computations of the forests, their short products and
witnesses against their properties are therefore unchanged. GCH
through \(K\) holds. The preceding proof takes the completion and
the generated subalgebra in the actual ground and uses no
agreement on subsets of \(K^+\).

Finally the whole Cohen algebra embeds completely into
\(\mathbb B\) by the recorded bits. For at most \(K\) Cohen reals
use any ground injection of their bit positions into \(K\).
Every intermediate ZFC universe of this Cohen extension is given
by a complete subalgebra of that Cohen algebra with the restricted
generic \cite[Fact~11]{FHR}. In that very universe take the quotient
of the projected order by the given generic. Its presentation
consists of conditions whose projections belong to the generic,
so still has size at most \(K^+\). The final extension is a
\(\mathbb B\)-extension of the original ground. Since both
extensions preserve all cardinals and cofinalities of that ground,
the quotient has full preservation as well.
\end{proof}

\section{A variable singular cardinal}\label{sec:variable}

For Theorem~\ref{thm:uniform} one must choose heights cofinal in
\(K\). No such sequence belongs to \(H(K)\), since its transitive
closure has size at least \(K\). There is
also a second constraint. To factor over a given small forcing we
want to start \emph{above} its size. We give every finite beginning
of a possible sequence its own trees. A branch at a high level
will certify all earlier choices.

\subsection{Recording the earlier widths}

Use the same \(M=J_K\) and evaluator as before. The following
instructions inside \(M\) define one test, independently of
\(K\). At each infinite successor cardinal \(\theta=a^+\) with
\(a\) infinite and \(\rho=\theta^+<K\), choose the first forest
on labels \((x,i)\), \(x<\theta,\ i<2\). A position
\(p=(\theta,x)\) has a selector \(\xi_p<\theta\) and a set
\(s_p\subseteq\theta\) of earlier ordinals. Decode
\(x=\pi(t,\xi_p,u,v)\) and let \(s_p=\theta\cap r_t\) using
the enumeration at \(\theta\). For each prescribed finite subset
of \(\theta\) and selector there is such a position. Equal
descriptions on distinct labels still have separate trees.

Write \(p\sqsubseteq q\) when, with respective widths \(\theta,\eta\),
\[
       (\theta=\eta\ \lor\ (\theta<\eta\land\theta\in s_q))
            \quad\text{and}\quad s_p=s_q\cap\theta.
\]
A record has a bit for each \(\xi<K\), an absence indicator for
each position, and cells for its nodes at indicated levels.
Put \(j_p=\pi(\theta,x,0,0)\). Use the addresses
\(\pi(0,\xi,0,0)\), \(\pi(1,j_p,0,0)\) and
\(\pi(2,j_p,\gamma,v)\) for a one bit, absence and a cell with
node \(v\) at level \(\gamma\), respectively. They lie below \(K\).
Forbid extraneous entries and impose these conditions.
\begin{enumerate}
\item At each position and level there is an absence indicator
for the position or a cell at that level. Widths with cells are
unbounded in \(K\).
\item A cell at \(q\) forbids absence at every \(p\sqsubseteq q\).
Positions with cells must be pairwise comparable.
\item At each position the cells must give correct levels,
agree at equal levels and be strictly increasing in the tree
on the side of the bit at \(\xi_p\).
\end{enumerate}
All lookups are relativized to \(M\), with the displayed field
checks bounded by \(K,M,A\). Formally a lookup uses the first
passing description where it exists, checking existence for
required data. Only the interpretation when \(M=H(K)^L\) is
needed for the construction. In other universes
Proposition~\ref{prop:recipe} applies to the fixed test regardless
of the quality of this internal catalogue. Its formula for this
test is \(\Phi(K)\).

\subsection{Starting after small forcing}

Let \(Q\in L\) have a dense presentation on an ordinal
\(\delta<K\) in \(L\). Pass to a separative presentation of this
size or smaller. Choose in \(L\) a cofinal sequence of widths
as in Lemma~\ref{lem:product} starting above \(\delta\).
At \(\theta_n\) use exactly the positions \(p\) with
\(s_p=\{\theta_j:j<n\}\), taking both sides. Call them the
chosen positions. Take \(P\times Q\times C\) as before and record
the interleaved bits, the selected branches at chosen positions,
and absence elsewhere. This record passes all checks, since
every predecessor of a chosen position is chosen. Indeed, a
strictly smaller predecessor width must occur in the finite
history, and agreement below it then fixes its own history.
At equal widths the relation allows all positions with that
history. Every selector occurs at some chosen position.

\begin{lemma}\label{lem:gaps}
In the outer extension, positions of width \(\theta>\delta\)
outside the chosen positions have no cofinal branch on either side.
\end{lemma}
\begin{proof}
At a chosen width this is the omitted tree assertion of
Lemma~\ref{lem:product} for the common forest. At a skipped width
put \(\rho=\theta^+\) and cut \(P\) just before the first larger
width. The head has size at most \(\theta\). Together with \(Q\),
the Cohen factor and the tested tree it has the \(\rho\)-chain
condition by size, Knaster and the forest property. The tail is
\(<\rho\)-closed and so preserves this chain condition by
Lemma~\ref{lem:preserve}. In particular the product criterion keeps
the tested tree \(\rho\)-cc. This uses lower bounds only at proper
initial stages, even if the next width is exactly \(\rho\).
Splitting excludes a branch.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
Take the generated subalgebra as before. In a passing record every
position with a cell has cells on all levels by the first two
conditions. Thus above \(\delta\) such positions must be chosen.
They occur cofinally. Every other position with a cell lies below
a higher one of these by comparability, so is chosen too.
Conversely every chosen position is a predecessor of a sufficiently
high one of these and cannot be marked absent. This recovers the
entire set of positions even if some low trees acquired unwanted
branches. For each chosen position the single-coordinate deletion
and the incompatible-cone argument of Theorem~\ref{thm:tau} apply
after deciding its selector. They determine all selector bits
and cells. Repetitions of a selector cause no ambiguity. This
proves uniqueness.

We check preservation relative to \(L[g]\) for the given
\(Q\)-generic \(g\). First take the tree product in \(L\).
It adds no sequences of ordinals of length \(<\theta_0\).
After \(Q\), any such sequence has a table of deciding antichains
on \(Q\) with \(<\theta_0\) entries in total, hence a table already
in \(L\). Consequently the tree product over \(L[g]\) adds no
such sequences. At and above \(\theta_0\), ground regular
cardinals are preserved by the product lemma followed by the
small forcing \(Q\). Every regular cardinal there in \(L[g]\)
was already regular in \(L\), since an old witness to failure
would persist. This proves full relative preservation, including
cofinalities. Finally \(C\) is ccc.

The algebra of \(Q\) embeds completely in the generated algebra
by the recorded generic. Use the quotient at \(g\), of size at
most \(K^+\) on the projected presentation. The intermediate
extension inherits full relative preservation. The total order
over \(L\) preserves \(K\) and regularity of \(K^+\), which suffice
for Lemma~\ref{lem:smallnames}. Thus coverage holds, and the
Cohen bits give freshness as before. Proposition~\ref{prop:recipe}
finishes the proof, taking \(Q\) trivial for \(L\) itself.
If every subset of \(K\) in the initial ground is constructible,
the same proof applies there. The initial dense presentation of
\(Q\) is coded below \(K\), and the local argument of
Theorem~\ref{thm:tau} supplies both the original forests and
constructibility of the translated names. No agreement on subsets
of \(K^+\) is needed.
\end{proof}

\section{Other grounds and the role of the parameter}\label{sec:bounds}

\subsection{A first limit after set forcing}

There is a simple way to remove \(k\) from \(\Phi(k)\) when \(K\)
is the first uncountable limit cardinal. Challenge every ordinal
\(k>\omega\). Accept an existential witness that some \(b<k\)
bounds the sizes of all \(\gamma<k\), given by a set of injections
\(\gamma\to b\), one for each \(\gamma\). Otherwise require the
matrix of \(\Phi(k)\), sharing the universal block. Within
\(H(K^+)\) this escape is available except at \(K\) itself.
A noninitial ordinal has its cardinal as a bound, and a successor
cardinal has its predecessor. Above \(K\) in the structure use
\(K\) as the bound. All lists fit. Denote the resulting sentence
by \(\psi\). Thus \(\psi\) has the same implications at this
height as \(\tau\), using the variable forest test.

\begin{corollary}\label{cor:other}
Let \(W\) be any set-generic extension of \(L\). If its forcing
has a dense presentation in \(L\) on an ordinal below
\(\aleph_\omega^W\), then \(\psi\) is forceable over \(W\) with
full preservation by an order of size at most \(\aleph_{\omega+1}^W\).
In general, given \(j<\omega\), one may preserve the cardinals
through \(\aleph_j^W\) and all sufficiently large cardinals and
cofinalities.
\end{corollary}
\begin{proof}
In the first case choose a finite aleph of \(W\) strictly above
the presentation ordinal. It is an \(L\)-cardinal and successors
from there agree by smallness. Hence \(K=\aleph_\omega^W\) is
already singular of countable cofinality in \(L\), though its
aleph index there need not be \(\omega\). Apply
Theorem~\ref{thm:uniform} and the preceding test.

For the general case present \(W=L[g]\) by an order of \(L\)-size
\(\delta\), restricting to a condition deciding \(\nu=\aleph_j^W\).
Choose \(\Delta=\eta^+\) in \(L\) with
\(\eta\ge\max(\nu,\delta)\). In \(W\) force with partial functions
from \(\nu\) to \(\Delta\) of size \(<\nu\). This order is
\(<\nu\)-closed and the union maps onto \(\Delta\).
The combined forcing has density at most \(\Delta\) in \(L\).
Indeed a name for an enumeration of length \(\gamma<\nu\) of
one such condition uses deciding antichains with at most
\(\max(\delta,|\gamma|,\aleph_0)<\Delta\) entries in total,
and \(\Delta^{<\Delta}=\Delta\) in \(L\). In particular the
second forcing has size at most \(\Delta\) in \(W\).
Exactly the \(W\)-cardinals in \((\nu,\Delta]\) fall to \(\nu\).
An ordinal whose \emph{old cofinality} lies in this interval now
has cofinality \(\nu\), by closure and the new surjection. Smaller and larger cofinalities are
preserved by closure and size. The new first singular is
\((\Delta^{+\omega})^L\). The first case now gives full
preservation after this preparation.
\end{proof}

\headerline{Further fixed heights}
The same device gives a separate finite sentence for every fixed
height \(K_n=\aleph_{\omega\cdot(n+1)}\), \(n<\omega\).
Let escape zero be the size bound above. Escape \(n+1\) at \(k\)
allows that bound or a set supplying escape \(n\) at every
\(\omega<\gamma<k\). Expand this finite recursion in the matrix.
The least failure of escape zero is \(K_0\). Inductively the next
least failure is the first limit cardinal strictly above the
previous least failure. Below or at that earlier failure all the
smaller replies can be collected, and between successive limits
the size bound works. At \(K_n\) escape \(n\) fails and above it
in \(H(K_n^+)\) the bound works again. Apply
Theorem~\ref{thm:uniform} at \(K_n\) to get full preservation
over \(L\), also under the local hypothesis of constructibility
of every subset of \(K_n\).

\subsection{Three restrictions}

\headerline{Descent}
If \(k<K\) are infinite cardinals, then
\(H(k^+)\prec_{\Sigma_1} H(K^+)\) by the witness collapse of
Section~\ref{sec:names}. Apply it to the reply for each challenge
in \(H(k^+)\). Every parameter-free \(\Pi_2\) sentence true in
\(H(K^+)\) holds in \(H(k^+)\). If the same sentence implied
\(2^\omega=k^+\) and \(2^\omega=K^+\) at the respective heights,
truth at the larger one would contradict the two implications
in that very universe. Separate forcing extensions do not help.
In particular no single parameter-free \(\Pi_2\) sentence can do the work
of \(\Phi\) for all singular cardinals of countable cofinality.

\headerline{Changing enumerations}
For singular \(K\) of countable cofinality let
\(\mathcal F\subseteq[K]^{<K}\) have size at most \(K\).
There is an involution \(h\) of \(K\) with \(h[X]\ne X\)
for every \(X\in\mathcal F\) containing \(\omega\). Index the
family injectively in \(K\). Take infinite \(\nu_n<K\)
increasing to \(K\) and let \(\mathcal F_n\) include just the
sets of index \(<\nu_n\) and size \(\le\nu_n\). Pick distinct
\(a_n\) outside \(\omega\cup\bigcup\mathcal F_n\) and exchange
\(n\) with \(a_n\). Every \(X\) occurs in some \(\mathcal F_n\),
which proves the assertion and also shows that the family misses
a countable set under inclusion. For any bijection \(e:K\to b\)
the images under \(e\) and \(e\circ h\) therefore disagree on
all the indicated \(X\). A fixed small family cannot replace the
club comparison of Section~\ref{sec:tables} in this way.

\headerline{Coverage by one predicate}
If a measurable cardinal lies above \(K\), no \(A\subseteq K\)
has \(\pow(K)\subseteq L[A]\). Indeed \(A\in L[A]\) and has
rank at most \(K\). By Martin
\cite[Theorem~3.4.18 and Corollaries~3.4.19--20]{Martin},
\(A^\#\) exists and \(L_{K^+}[A]\prec L[A]\). Here \(K^+\)
is the actual uncountable cardinal above the parameter bound.
Since \(K\) belongs to this transitive level, elementarity puts
the internal power set of \(K\) in \(L[A]\) there as well. Every member of the level has size at most \(K\),
by the bound \(\max(\aleph_0,|\alpha|)\) on the size of
\(L_\alpha[A]\) obtained by counting definitions. Cantor's
theorem gives the contradiction if all subsets were present.
By~\eqref{eq:eval} this rules out the constructible-name witnesses.
A ground with unboundedly many measurables retains measurables
arbitrarily high after any set forcing, by the lift in
Section~\ref{sec:consequences}. Thus even preparatory collapses
cannot make this method universal. The labelled branches of
Theorem~\ref{thm:singular} have no such coverage requirement.

\section{Stationary almost disjoint families}\label{sec:ad}

Put \(\kappa=\omega_1\) through Section~\ref{sec:consequences}.
We start again in a ground \(W\) for the coding forcing. Neither
of the continuum constructions is used. In a list, two witnesses
at position \(b\) had to agree on its entry. Here we want to read
two sets of ordinals as paths through the \emph{same} binary tree.
Distinct paths share only an initial segment. This tells us little
about the sets of ordinals coding the paths unless the two readings
assign the same ordinal to the same node.

There are two constraints in Question~10.5(i) of \cite{LM}.
The numbering is too large to be an allowed parameter. And a
\(\Pi_1\) test in the universe cannot begin by asking for a
numbering that works. We therefore put a description of the
numbering into each member. Universal tests can reject a description,
for instance by exhibiting an uncountable antichain. The main
proof will show that all descriptions surviving these tests agree
on the numbering, even when the descriptions themselves differ.

Under \(\diamondsuit_\kappa\) choose in \(W\) a bijection
\[
 e:\kappa\longrightarrow\bigcup_{\alpha<\kappa}{}^\alpha 2
\]
and a diamond sequence \(D_\delta\in{}^\delta 2\). Thus for every
ground \(z\in{}^\kappa 2\), the set of \(\delta\) where
\(D_\delta=z\restr\delta\) is stationary. Diamond implies \(\CH\)
by guessing all reals above \(\omega\), so the displayed bijection
exists. We arrange that the numbering and guesses can be read
from each proposed member, and that different successful readings
necessarily agree.

\subsection{The role of earlier results}

Schlutzenberg~\cite[Theorem~7.2 and Remark~7.3]{Sch} obtains
maximal almost disjoint families of size \(\kappa^+\) inside a
\((0,\omega_1+1)\)-iterable premouse \(M\) at internally regular
uncountable \(\kappa\) with a successor there. The general
definition uses \(\kappa,M|\omega_1^M\). In the tame case the
second parameter can be a real, and in the specified minimal mice,
including the minimal proper class mouse for a Woodin limit of
Woodins, \(\kappa\) suffices. At the internal \(\omega_1\) the
last two parameter ranges already give instances relevant to
\cite[Question~10.5(i)]{LM}. The full initial segment in the
general statement is too large to count as hereditarily countable.
Here we can start over arbitrary backgrounds with the preparation
of Section~\ref{sec:consequences}. The second family consists
entirely of stationary sets. Both families are nonmaximal.

We use the tree patterns of Abraham and Shelah~\cite{AbSh}. Their
purpose was to control models in a language with a generalized
quantifier. We need agreement on a table indexed by the actual
ordinal \(\omega_1\). This narrower task permits a direct
finite-support forcing. We give the tree arguments, including
the comparison for new descriptions, and a second proof with
countable support to retain all countable binary strings.

\subsection{The markers}

Use maximum-then-lexicographic ranks as in Section~\ref{sec:logic}.
In this section write \([a,b]=\pi(a,b)\) for the rank of a pair.
It is a bijection \(\kappa^2\to\kappa\), also on \(\omega^2\)
with range \(\omega\). This ranking is unchanged when \(\omega_1\) is preserved.
Use nested pairs with finite tags to code fixed lists of relations.
Our dictionary consists of the following three tables.
\[
 \begin{aligned}
 L(i,\alpha)&\iff \operatorname{lh}(e(i))=\alpha,\\
 B(i,\xi)&\iff \xi<\operatorname{lh}(e(i))\ \land\ e(i)(\xi)=1,\\
 F(\delta,\xi)&\iff \xi<\delta\ \land\ D_\delta(\xi)=1 .
 \end{aligned}
\]
Store these bits as \(X\subseteq(6,\kappa)\) at the distinct
positions \([\mathrm{tag},[a,b]]+7\) for tags \(0,1,2\), with
other positions zero. Neither \(X\) nor its contents are parameters.

We will prove the following facts in each of two extensions.
There is a test on binary strings \(C\) of length \(\kappa\),
given below, using bounded checks and universal challenges.
One fixed \(C_0\in W\) passes in the extension. Every passing
\(C\), even a new one, reads exactly the three ground tables.
We do not need uniqueness of \(C\).

For a string \(z\) write \(C(\xi)=z([\xi,0])\) and
\(b(\xi)=z([\xi,1])\). Require \(C\) to pass and every proper
prefix of \(z\) to occur in \(e\). Other positions of \(z\)
are free. For such \(z\) put
\begin{align*}
 m(\alpha,i,t)&=[\alpha,[i,t]]+1,\\
 M(z)&=\{m(\alpha,e^{-1}(z\restr\alpha),z(\alpha)):\alpha<\kappa\},\\
 S(z)&=\{\delta<\kappa:\delta\text{ is a nonzero limit and }
                            D_\delta=z\restr\delta\}.
\end{align*}
The first family consists of the \(M(z)\). The second consists of
the stationary sets of the form \(M(z)\cup S(z)\). We next give
the universal definitions, which do not quantify existentially over
these strings.

\begin{enumerate}
\item For a proposed \(A\subseteq\kappa\) demand in each row
\(\alpha<\kappa\) exactly one pair \(i<\kappa,t<2\) such that
\(m(\alpha,i,t)\in A\). Read \(Z(\alpha)\) as its last bit.
In all tests of \(C(\xi)\) use \(Z([\xi,0])\).
\item Require this certificate to pass. For each marked triple
check \(L(i,\alpha)\) and
\(B(i,\xi)\leftrightarrow Z(\xi)=1\) for every \(\xi<\alpha\).
\item Outside the marker range allow no points for the first
family. For the second allow exactly the nonzero limits \(\delta\)
with \(F(\delta,\xi)\leftrightarrow Z(\xi)=1\) for every
\(\xi<\delta\). Also require \(A\cap E\ne\varnothing\) for
every club \(E\subseteq\kappa\).
\end{enumerate}
In particular the rule covers zero and unused successors. It
checks all rows, including ones with no purported marker.
With the common dictionary the middle coordinate is uniquely
determined by the prefix, giving exactly the descriptions above.

\begin{lemma}\label{lem:markers}
Assume agreement of the readings, survival of \(C_0\), preservation
of ground stationary subsets of \(\kappa\), and preservation of
\(\kappa\) and of the value of \(2^\kappa\). Both families are
almost disjoint of size \(2^\kappa\) and neither is maximal.
\end{lemma}
\begin{proof}
Distinct outputs within either family have strings differing first
at some \(\gamma\). Row \(\gamma\) differs in its last bit.
Every later row differs in its middle coordinate, since both
prefixes are read in the same dictionary. Thus the common successors
lie in countably many earlier rows and are bounded. A common guess
at a limit must be at most \(\gamma\). Each output is unbounded
since the markers are distinct. The set \(\{m(0,i,t):i<\kappa,\ t<2\}\), allowing even indices
that do not code the empty string, is unbounded and meets each
output in exactly one point. This proves nonmaximality.

For size, take just \(C_0\) and the \emph{ground} strings \(b\),
putting zeros in the remaining positions. Each resulting \(z\)
belongs to \(W\) and all its proper prefixes have indices.
Its correct guesses at nonzero limits form a ground stationary
set and remain stationary. The markers recover \(b\).
The old strings suffice by preservation of the power. There is
no need for \(D\) to guess any new string. The explicit club
test is essential for the second definition.
\end{proof}

\subsection{What a certificate must prove}

All trees in this application have height \(\kappa\), one root,
nonempty countable levels, unique predecessors at all lower levels,
extensions to every higher level, infinitely many immediate
successors and distinct predecessor histories at limit levels.
Products use common levels. An \emph{Aronszajn} tree has no cofinal branch. A tree is \emph{Suslin} if it has
no uncountable chain or antichain, and \emph{special} if it admits
a coloring by integers separating strictly comparable nodes.
The two properties are incompatible even on a club of levels.

A block starts at zero or a nonzero limit. Write \(\mathrm E\)
and \(\mathrm O\) for parity of the finite offset in a block.
At every nonzero block start \(\delta\), choose a bijection
\(u_\delta:\omega\to\delta\). Let \(E_\delta\subseteq\omega\)
record the pairs \([i,j]\) with \(u_\delta(i)<u_\delta(j)\).
Put \(E_0=\varnothing\), distinct from every positive code.

We specify a pattern of Suslin and special level products.
Nonempty sets of at most three indices are Suslin, and sets of at
least five are special. Use Table~\ref{tab:pattern} for increasing
quadruples, assigning unlisted cases to the special column.
The two last lines both start \(\mathrm{OOE}\) and are disjoint
because \(3\) is not one above a block start. In the last line
\(X\) specifies the ground pattern. In a proposed certificate
that line is read as data.

\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ll@{}}
\toprule
Increasing quadruple & Condition for the Suslin column\\
\midrule
\(\mathrm{EEEE},\mathrm{OOOO},\mathrm{OEOE},\mathrm{OEEO}\)& Always\\
\(\mathrm{EOEO},\mathrm{OEEE}\)& Never\\
\(\mathrm{EEOO}\)& First index starts a block\\
Opposite first parities, last two odd & Second immediately succeeds first\\
\((\delta+1,\delta+3,\delta+4,\delta+(5+i))\)& \(i\in E_\delta\), for a block start \(\delta\)\\
\((3,5,6,\zeta)\), \(\zeta>6\)& \(\zeta\in X\)\\
\bottomrule
\end{tabular}
\caption{The first four rules recover the order and its blocks.
The fifth fixes each block. The last transmits the dictionary.}
\label{tab:pattern}
\end{table}

A certificate \(C\) codes a sequence of trees indexed by the
actual \(\kappa\), one column for each increasing tuple of one
to five distinct indices, the presentations \(u_\delta\), and a special
coloring for each ordinary product assigned that column. Require
all the displayed rules. Use ordinal node labels, order and level
relations, injections of levels into \(\omega\) and explicit lists
of distinct immediate successors. Require all the tree properties,
checking totality, uniqueness and exact domains of the recorded
functions. Check the length and bit ranges of the dictionary
and distinctness of the strings at distinct indices. The column of \((3,5,6,\zeta)\) gives the bit at \(\zeta\).
Require zero off the three address ranges, and require each
bit table to vanish outside its stated length. There is no
surjectivity test on \(e\) or diamond test on \(D\).

For each Suslin tuple challenge with an arbitrary set \(Y\).
If it is an unbounded subset of \(\kappa\) coding nodes of that
ordinary level product, require both a distinct comparable pair
and a distinct incomparable pair in it. This is exact since the
node tuple coding is injective and uncountability and unboundedness
agree for subsets of \(\kappa\). The same universal variable can
be used for all tuples and the club test.

\headerline{The quantifiers}
Universally present the fixed arithmetic graphs, including the
pair ranks, finite successor iteration, parity and the candidate
for \(\omega\). The antecedent checks just this arithmetic.
For instance require the pair graph to be a total bijection
preserving the maximum-then-lexicographic order, and check
\(\delta+n\) by the initial value and successor rule. These
graphs exist and their relevant entries are unique. Tuple
membership, with a graph given, uses bounded tests as in
Section~\ref{sec:logic}. Each of the five arities has a fixed
clause. Under this antecedent require \emph{all} row, certificate,
product and output tests. A missing coloring or a defective tree
cannot falsify the antecedent. Every reference to a coded table
is a bounded bit test on \(A\), even under negation. Thus there
is one universal block followed by a bounded matrix in the
universe, with just \(A,\kappa\) free. In particular we never put
correctness of \(C\) in the antecedent. A false arithmetic graph
is an irrelevant challenge. A missing row of \(C\) is a reason
to reject \(A\).

\section{Rigidity and the finite-support construction}\label{sec:rigidity}

A \emph{protected product} of the ground sequence \((T_i:i<\kappa)\)
is a finite nonempty product of cones whose roots are distinct
tagged nodes on one level, with the set of tree indices in the
Suslin column. A tag includes the tree index. Several distinct
roots may come from one tree. We need more preservation for this
sequence than we demand of a candidate in a certificate.

\subsection{Realizing the pattern}

\begin{lemma}\label{lem:pattern}
Under \(\diamondsuit_\kappa\) there is a sequence realizing the
pattern with every protected product Suslin.
\end{lemma}
\begin{proof}
We give details of the construction behind
\cite[Theorem~2.2 and \S2.3]{AbSh}. The Suslin column is closed
under taking nonempty subsets, as required there. For a special
set \(s\) of four or five indices construct a strictly increasing rational
function \(f_s\) on its level product above \(\max s\).
Enumerate the rationals to obtain a specializing coloring.
Below that tail the product is countable and can be colored
injectively with a disjoint palette. Larger special products
project onto five factors. The same construction works for any
downward closed Suslin column containing all singletons, using
every minimal finite special set in place of our special fours
and fives. Only finitely many such sets occur on any given finite
support.

At height \(\alpha\) build levels for \(i<\alpha\). When
\(T_i\) enters at \(i+1\), give it all its levels through that
height, for example finite-support functions to \(\omega\) on
the level ordinals ordered by extension. Give nodes permanent
labels by tree, height and integer.

Maintain the following extension property for
\(\beta<\gamma\) and finite \(d\subseteq\beta\).
In each tree of \(d\) take a finite list of distinct nodes at
\(\beta\). For every special tuple on four or five of these
indices prescribe a rational upper bound strictly above its
current value. If arbitrary extensions to \(\gamma\) are fixed
on a Suslin subset \(e\subseteq d\), possibly empty, one can
extend all lists to \(\gamma\) respecting the strict bounds.

At a successor give each old node countably many children.
Use a countable construction of finite configurations of children.
On adding a fresh child, every newly completed special tuple can
be given any rational value above its predecessor value, or any
value at its first height. Realize every finite request of this
kind over already present children infinitely often, introducing
all labels eventually. This is possible by enumerating requests
on integer labels with repetitions and acting when their
parameters are present. Include the top nodes of the newly
introduced tree, whose new tuple values are unrestricted.
To prove the extension property across this step start with the
prescribed children on \(e\). No special tuple lies entirely
there. Add the other children one at a time, choosing values
inside the required rational intervals. For earlier starting
levels first project the prescribed nodes to the preceding level
and use the induction hypothesis.

At a limit \(\alpha\), choose the new branches and their top
values by a countable auxiliary order. At a common height
\(\mu<\alpha\) keep finitely many trees of index below \(\mu\),
each with finitely many numbered places occupied by distinct nodes.
Each special tuple of places carries a rational target strictly
above its current value. Extensions raise the height, extend old
nodes, retain places and targets, and may add further places
and permissible targets. The extension property with empty
\(e\) allows raising the height. On a Suslin subset one may
prescribe the extensions. Meet three countable lists of dense
requirements.

\begin{enumerate}
\item Make heights cofinal, include all places and cover every
earlier node. For coverage raise the height above the given
node and its tree index, adding a fresh extension if necessary.
\item For any data of the extension property below \(\alpha\)
and specified places on \(e\), either witness that those places
miss the given lower nodes, or supply places on the remaining
indices with targets below the required bounds. Indeed include
the specified places and lift the lower data to the current
height with them fixed. The provisional witnesses elsewhere
may coincide with old places. Extend the old configuration by
one level respecting its targets, then choose fresh children
above the provisional witnesses with the extended \(e\) places
fixed. The successor construction allows avoiding finitely many
old children while meeting all bounds. Every constrained special
tuple involves a new place, so give it a target between its
value and its bound.
\item For a valid diamond guess of tagged roots and a maximal
antichain of their protected product below \(\alpha\), take
each tuple of places for those roots. Force it either to miss
the roots or to pass through the antichain. In the compatible
case extend the tuple through a compatible antichain member.
Extend the other places on its support by normality and use the
extension property with this Suslin support to lift the remaining
places without losing their targets.
\end{enumerate}

At the end add precisely the branches determined by the places,
with the recorded targets as new values. For each special tuple
of top nodes the corresponding finite list of places appeared
together at some stage. Its fixed target exceeds every later
approximation and hence every predecessor value. Distinct places
in a tree eventually separate. The second requirement gives the extension
property, and the third seals the guessed antichain. As in
Section~\ref{sec:forest}, encode finite records by ordinals.
Close a club under coding, decoding and choice of a compatible
antichain element for each product node. A correct limit guess
there, above all indices and roots, seals any proposed final
maximal antichain at a countable height. Splitting excludes chains.
\end{proof}

\subsection{From a branch to a club embedding}

\begin{lemma}\label{lem:copy}
Suppose all protected products are Suslin. Let \(A\) be a tree
as in Section~\ref{sec:ad} with no cofinal branch. If some condition
in some protected product forces a cofinal branch in \(A\), then
a protected product embeds in \(A\) on a club of levels, preserving
heights and preserving and reflecting strict order.
\end{lemma}
\begin{proof}
This is the form of \cite[Lemma~6.1]{AbSh} needed here.
Fix the set of permitted tree indices to be the support of the
given product. Among products using a subset of these indices,
restrict to a cone forcing the branch and minimize the positive
number \(n\) of factors. Call the resulting product \(R\).
The proof will embed this very cone. Minimality is by number
of tagged roots, even when several come from the same tree. On a club of limit levels \(\delta\) every \(x\in R_\delta\)
decides the branch node at \(\delta\). Indeed close under height
bounds of countable maximal antichains deciding each earlier
node. The decided history has a unique continuation at that limit.
Write \(h(x)\) for the decision. It respects levels and order.

For injectivity take two tuples of roots in \(R\) at a common
level agreeing exactly on coordinates \(J\subsetneq n\).
Merge the copies, using their common coordinates just once.
The resulting product is protected. Different positions already
had distinct tagged roots, and merging uses no new tree index.
In this product the extensions giving different decisions at
some common height are dense. Otherwise restrict to a pair
below which no such decisions occur. On the common coordinates
alone consider decisions possible from the first copy, allowing
its private coordinates to vary. These are dense to obtain at
each height and agree for compatible common parts. Otherwise
strengthen the common parts together and extend the second
copy to decide there. Combine it separately with the two first
copies, raising to common heights. One combination disagrees.
For coherence at heights \(\eta<\gamma\), extend the common
part and the second copy to decide the higher node. Its
predecessor at \(\eta\) must agree with every compatible first
decision there, by the same argument. Thus the common coordinates
alone force a branch,
contrary to minimality, or give an existing branch if \(J\)
is empty.

Take countable maximal antichains of these separating decisions,
recording the disagreement heights. Close the club further under
the bounds for all pairs on earlier levels. At a remaining limit
level two distinct tuples already have their final agreement
pattern at an earlier level by finiteness and distinct limit
histories. Their merged tuple extends a separating decision,
so their images are distinct. Levelwise injectivity and
predecessors give order reflection.
\end{proof}

\subsection{Why every successful certificate reads the same tables}

\begin{lemma}\label{lem:rigid}
Suppose the protected products remain Suslin and every Suslin
tree of the specified kind admits a club embedding as in
Lemma~\ref{lem:copy}. Then every passing certificate reads the
ground dictionary.
\end{lemma}
\begin{proof}
We give the ordinal-indexed comparison, following
\cite[Theorem~7.4]{AbSh}. For each candidate tree \(A_\xi\)
choose such an embedding and write \(d_\xi\) for the nonempty
set of indices in its source. For \(0<|a|\le5\),
\begin{equation}\label{eq:merge}
 a\text{ is Suslin for }A\quad\Longleftrightarrow\quad
       \bigcup_{\xi\in a} d_\xi\text{ is Suslin for }T .
\end{equation}
Raise the finitely many source roots to a common level and choose
distinct extensions within each tree, even for overlapping sources.
Infinite splitting permits this. Intersect the clubs above that
level. If the union is Suslin, the merged product is protected
and cannot embed on the club into a special product. If the
union is special, project onto one coordinate for each index
(or just five when there are more). A ground coloring specializes
the merged product. Its restriction to the club contains an
uncountable antichain, which cannot embed in a Suslin product.
This proves~\eqref{eq:merge}.

No support occurs five times, by~\eqref{eq:merge} applied to
a quintuple. For any fixed \(\xi\) choose
successively three more indices of its parity, each with support
adding a new element to the union so far. Only finitely many
indices can have support inside a fixed finite set. The four
indices are Suslin, so their union has size at most four. Hence
\(d_\xi=\{d(\xi)\}\). Every pair occurs in a special quadruple.
For two evens insert an odd between and an odd after. For two
odds insert an even before and an even between. After an even
and an odd append an even and an odd, and after an odd and an
even append two evens. Equal images of the pair would give at
most three images, impossible. Thus \(d\) is injective.

Thin each parity to an uncountable set of constant image parity.
If the two image parities coincide or both swap, choose a tuple
\(\mathrm{EOEO}\) from these sets with increasing images.
This is possible by injectivity. Its image has constant parity
or pattern \(\mathrm{OEOE}\), a contradiction. Thus there are
uncountably many correct indices of each parity. An exceptional
odd followed by three sufficiently late correct evens with
increasing images would map \(\mathrm{OEEE}\) to \(\mathrm{EEEE}\).
An exceptional even followed by three such odds, the first beyond
its immediate successor, would map a special \(\mathrm{EOOO}\)
to \(\mathrm{OOOO}\). Hence all parities are correct.

Append an even and an odd sufficiently far out with images above
both images of any opposite-parity pair and in increasing order.
Reversing the pair interchanges \(\mathrm{EOEO}\) and
\(\mathrm{OEEO}\), so order is preserved. The successor of the
smaller member of any same-parity pair lies between them, proving
increase everywhere. Appending \(\mathrm{EOO}\) to an even index
now detects block starts, and appending two odds to an adjacent
pair detects immediate succession. Thus all finite offsets are
preserved. The fifth line of Table~\ref{tab:pattern} identifies
the candidate code at \(\delta\) with the ground code at
\(d(\delta)\). The empty code fixes zero and equality of order
types fixes each positive block start. Thus \(d\) is the identity.
The last line recovers exactly \(X\). We have identified the
ordinal indices on which the tables are read. We have not needed
isomorphisms between the individual candidate and ground trees.
\end{proof}

\subsection{A ccc construction}

\begin{proof}[Proof of Theorem~\ref{thm:ad}(i)]
In \(W\) put \(\lambda=2^\kappa\) and choose the sequence of
Lemma~\ref{lem:pattern}. Choose once and for all a certificate
\(C_0\) for it, including its colorings. The ground tables and
level properties persist as long as \(\kappa\) is preserved.
The universal product tests persist because the ordinary
Suslin products are protected by using roots at zero.

For a normal Aronszajn tree \(A\) use the order of finite
partial maps from \(A\) to \(\omega\) separating strictly comparable
nodes, ordered by extension. Every node enters the domain densely.
Recall the ccc argument and preservation criterion
\cite[Theorems~3.3--3.4]{Kr}. Thin an uncountable family to a
\(\Delta\)-system of domains agreeing on the root with fixed
petal length. Arrange nonempty petals in strictly successive
height intervals using countable levels. Fix a uniform
ultrafilter on \(\kappa\). For each position in a petal, the
nodes lying below the entry at that position for a set of
indices in the ultrafilter form a chain, hence are bounded in height.
Choose a petal above all these finitely many bounds.
On an ultrafilter-large set of later indices none of its nodes
lies below any later petal entry. Thus two maps have compatible
union. If a protected \(R\) forces \(A\) to remain Aronszajn,
it forces this same order ccc, since finite maps are absolute.
Reversing the factors shows the specializing order preserves
\(R\) Suslin.

Iterate with finite support for \(\lambda\) blocks, scheduling
normal tree names on \(\kappa\). Specialize the scheduled tree
if it is Aronszajn and every protected product forces it to
remain so. Otherwise do nothing. Insert a Cohen real in each
block. Each step preserves every protected product, and at
limits the proof of Lemma~\ref{lem:iteration} with a fixed
additional product gives the same conclusion.

Each iterand has a presentation on at most \(\kappa\) indices.
Conditions with the finitely many indices decided are dense.
Thus each prefix has density at most \(\lambda\), and the
number of nice names for tree codes is at most
\(\lambda^\kappa=\lambda\). Assign each pair of a prefix
and a name number a distinct later slot as in
Lemma~\ref{lem:schedule}. Even if \(\lambda\) is singular,
\(\cf(\lambda)>\kappa\) by K\"onig's theorem. Thus every final
tree code occurs at a bounded stage.

A final Suslin tree was Aronszajn when considered, and could
not have been specialized, as the coloring would persist.
Some protected condition therefore forced a branch at that
stage. Lemma~\ref{lem:copy} gives the embedding there, and it
persists on its club. Lemma~\ref{lem:rigid} now applies even
to new certificates. The ccc preserves stationary sets, and
the count of names gives \(2^\kappa\le\lambda\). The Cohen
reals give \(2^\omega\ge\lambda\). Hence both powers are
\(\lambda\), and Lemma~\ref{lem:markers} proves both assertions.
In this model even \(\CH\) fails, so the original diamond
sequence cannot guess all new inputs.
\end{proof}

\section{The construction preserving the continuum hypothesis}\label{sec:proper}

To retain the initial segments of \emph{every} new binary string
we replace finite specialization by a forcing adding no reals.
The crucial issue is to maintain enough room above a countable
partial specialization to continue it at a limit. We detail a
variant of \cite[\S\S4--6]{AbSh}. A condition carries a countable
set of promises, each of its own fixed dimension. This allows
combining promises of different dimensions without changing
the tuples on which they impose requirements.

\subsection{Functions and promises}

Let \(A\) be a normal Aronszajn tree as above in the current
universe. A labelled tuple at height \(\gamma\) is a finite
nonempty ordered list of distinct nodes of \(A_\gamma\), each
with a rational label. Projection keeps the labels and takes
predecessors. When a labelled projection is required the
projected nodes must still be distinct. A requirement \(H\)
at \(\gamma\) is a set of such tuples of one length which is
\emph{dispersed}, meaning that some tuple misses each given
finite subset of the level. A promise \(\Gamma\) starts at
\(\beta<\kappa\). For every \(\beta\le\gamma<\kappa\) it
gives a nonempty countable family of requirements of the
same dimension throughout this promise, satisfying
\[
 \Gamma(\eta)=\{H\restr\eta:H\in\Gamma(\gamma)\}
                \qquad(\beta\le\eta\le\gamma).
\]
All indicated projections must be defined.

A condition \(p\) of height \(\mu_p\) consists of a strictly
increasing rational function \(f_p\) on the tree through that
level and a countable set of promises starting by then.
For every \(H\in\Gamma(\mu_p)\) of every included promise,
require that the tuples whose labels strictly exceed \(f_p\)
on their nodes are dispersed. Say that \(p\) fulfills \(H\).
End-extend \(f_p\) and enlarge the set of promises. Include
\(A\) as a fixed tag of the order. Each promise can be coded
by a subset of \(\kappa\), since the possible labelled tuples
at a level form a countable set. The order has size at most
\(2^\kappa\).

A finite list of rational ceilings at nodes of level
\(\delta\ge\mu_p\) bounds \(p\) if each ceiling exceeds
\(f_p\) at the corresponding predecessor at \(\mu_p\).
Use minima at coincident projections.

\begin{lemma}\label{lem:extend}
One may extend to any higher countable level respecting any
finite bounding list there and keeping all promises. One may
also add a promise starting later if all its tuples project
at the present height to one labelled tuple bounding the condition.
\end{lemma}
\begin{proof}
Induct on the target height. First construct an extension without
prescribed ceilings. At the next level alternate assigning values
to nodes and fulfilling the countably many new requirements,
each infinitely often. For a requirement choose a tuple avoiding
the projections of previously assigned nodes by fulfillment
at the old level, and lift it in the given requirement.
Assign values strictly between the old ones and the labels.
Repetition gives dispersion. For a successor above a gap
first reach its predecessor.

At a limit choose intermediate heights increasing to the target.
Keep finitely many rational target values at the final level
strictly bounding the functions on the corresponding paths.
Add a value for another node or attend to a final requirement,
again with infinite repetitions. For a requirement project to
the present level, avoid the predecessors of nodes already
assigned, and choose a tuple whose labels bound the present
function. Give those final nodes values strictly between.
Extend to the next intermediate height by induction with the
projected finite ceilings. At the end the union with the target
values works.

At each induction step to impose the original ceilings compress
all new values \(v\) above each old top node \(x\) by replacing
them by
\[
 f_p(x)+\epsilon\,\frac{v-f_p(x)}{1+v-f_p(x)}
\]
for positive rational \(\epsilon\le1\) smaller than all the
specified positive margins. The map is increasing and lowers
new values, preserving fulfillment. For the additional promise
extend to its start and compress below the finitely many labels
at the common projection. Dispersion now gives fulfillment.
\end{proof}

Heights are therefore dense and the generic union specializes
\(A\). The next lemma is what permits this forcing to be used
in place of finite conditions.

\subsection{Meeting dense sets under finite bounds}

\begin{lemma}\label{lem:meet}
Take a countable \(M\prec H(\chi)\) for sufficiently large regular
\(\chi\) containing the data, with \(p\in M\) and
\(\delta=M\cap\kappa\). Fix finitely many ceilings at \(A_\delta\)
bounding \(p\).
\begin{enumerate}
\item For a dense open set \(D\in M\) there is \(q\le p\)
in \(M\cap D\) still bounded by the ceilings.
\item Suppose \(R\in M\) is a normal Suslin tree forcing that
\(A\) remains Aronszajn, and \(\dot U\in M\) is a specialization
name for a dense open set of \(R\). For any \(b\in R_\delta\)
there is such a bounded \(q\le p\) in \(M\) forcing
\(b\in\dot U\).
\end{enumerate}
\end{lemma}
\begin{proof}
Combine repeated ceilings by minima. For an empty list add one
ceiling above the current value on a path to the cut. By distinct
limit histories a level strictly below \(\delta\) separates the
finitely many remaining nodes. All nodes below the cut belong to
\(M\) because levels are countable. Hence the finite projected
list there belongs to \(M\). Apply Lemma~\ref{lem:extend} in
\(M\) at this level, retaining the strict bounds.
Let \(v\) be the labelled projection at the resulting height
\(\mu\), still writing \(p\) for this condition.

In (ii) work temporarily with an auxiliary \(R\)-generic
branch \(g\) through \(b\). The order of specializations and
the relation \(q\forces\check t\in\dot U\) in what follows
are the original ground objects. The tree \(R\) adds no
countable ordinal sequences, since a node above the heights
of countably many countable deciding antichains meets them
all. The lifted model \(M[g]\) is elementary in the corresponding
\(H(\chi)\), has the same cut, and intersects the ground on
the relevant objects in \(M\). Indeed the forcing theorem gives
elementarity by taking witness names in \(M\), and countable
deciding antichains in \(M\) for ground values give the last
assertion. In (i) simply use \(M\).

At \(\gamma\ge\mu\) call a labelled tuple projecting to \(v\)
bad if there is no ground \(q\le p\) of height at most
\(\gamma\) bounded by it that succeeds. Success means
\(q\in D\) in (i) and \(q\forces\check g_\gamma\in\dot U\)
in (ii), where \(g_\gamma\) is the node on \(g\) at \(\gamma\).
Badness projects downwards by openness. If the conclusion fails,
the projected original ceilings are bad at every height
\(\mu\le\gamma<\delta\). Otherwise elementarity gives a witness
in \(M\), using \(M[g]\) first in (ii), and openness gives
success also at \(b\). The bad tree is defined from parameters
in the relevant model, using the finite projection \(v\), with no
reference to the original nodes at the cut. A bound on its height
could therefore be chosen in that model, strictly below \(\delta\).
Hence it is unbounded in \(\kappa\).

Retain just the tuples with unboundedly high bad extensions.
By countability of levels each retained tuple has retained
extensions at every higher level. Some level of this pruned tree
is dispersed. Indeed choose a retained tuple at each height and
a uniform ultrafilter on \(\kappa\). For each coordinate the
nodes below the chosen coordinate on an ultrafilter-large set
of heights form a chain in \(A\), hence have bounded heights.
This uses the hypothesis on \(R\) in (ii). Above all these
bounds any finite set of nodes is avoided by some later tuple
projected down. Thus from some \(\beta>\mu\) the retained levels
\(H_\gamma\) are dispersed, with exact projections. In (i) they
give a promise with singleton families. Add it, meet \(D\),
and take a fulfilling tuple at the resulting height. It is bad
and bounds a successful condition, a contradiction.

In (ii) choose \(\beta\) and a name for the system in the lifted
model, so \(\beta<\delta\) and the name can be taken in \(M\).
A deciding maximal antichain in \(M\) gives \(b_0\in g\) below
height \(\delta\) forcing the properties just obtained, including
badness. Back in the ground let \(\Gamma(\gamma)\) consist of
all possible values of \(\dot H_\gamma\) \emph{below \(b_0\)}.
They are ground sets because \(R\) adds no reals, and there are
countably many by ccc. To project a possible later value, strengthen its deciding
condition to decide the earlier one as well. Conversely, below a
condition deciding any earlier value we may decide a later one.
In both cases the forced projection identity holds of the decided
ground sets. This gives a promise with common projection \(v\).
It is important to take possible \emph{requirements} as a family.
Taking their union would allow a fulfilling tuple from the wrong
branch of \(R\).
Adjoin it. Strengthen to a \(q\) forcing some ground
\(t\) extending \(b_0\) into \(\dot U\), by density.
Raise \(q\) to a height \(\gamma\ge\operatorname{ht}(t)\).
Strengthen \(t\) in \(R\) to decide \(\dot H_\gamma=H\).
Fulfillment supplies a tuple in \(H\) bounding \(q\), whereas
the deciding condition forces \(g_\gamma\) to extend \(t\).
The ground \(q\) therefore witnesses success, contradicting
forced badness.
\end{proof}

\subsection{The hypotheses of the iteration theorems}

\headerline{Single models and Suslin trees}
Construct a decreasing sequence in \(M\) meeting its dense sets
and reaching cofinally many heights below \(\delta\). As in the
limit proof of Lemma~\ref{lem:extend} assign rational target
values at \(A_\delta\), respecting any prescribed finite ceilings.
Value every node and attend infinitely often to each requirement
at \(\delta\) of each promise as it enters the sequence.
Projection and finite avoidance give these choices, and
Lemma~\ref{lem:meet} permits meeting dense sets under all bounds
so far. The union, the target values and all promises form a
master condition at \(\delta\). This proves properness. Include
also part (ii) for every \(b\in R_\delta\) for the name of the
open set of extensions of members of a maximal antichain of \(R\).
The master forces that each node on the level extends a member
of the antichain. A member strictly higher than the cut would
have a predecessor there and so would be comparable with an
earlier member. The antichain is therefore countable, proving
preservation of \(R\).

\headerline{Towers}
For a countable continuous increasing tower
\((M_i:i\le\alpha)\) with each initial segment through \(i\)
in \(M_{i+1}\), obtain a simultaneous master from \(p\in M_0\)
under arbitrary finite bounding ceilings at the last cut.
Induct on \(\alpha\). At a successor project the ceilings to
the preceding cut, taking minima. Those data and the earlier
tower are in the last model, so an earlier master can be
chosen there by elementarity. Finish with the single-model
argument. At a limit take \(i_n\) strictly increasing to
\(\alpha\). Apply induction first through \(i_0\), then to
the segments \([i_n+1,i_{n+1}]\), choosing the master ending
at \(i_n\) inside \(M_{i_n+1}\). Carry finite target values at
the last cut, projecting them before each segment to its end
cut. These projections belong to the model just beyond the
segment. As before assign all top values and fulfill the
requirements of all promises in these masters by dovetailing
with repetitions. The union with the top values and promises
extends every master. Every dense set in the last model occurs
earlier by continuity. For a tower of limit length with no last
model, append its union and use the same argument. This gives
\(<\omega_1\)-properness.

\headerline{Simple completeness}
We verify the simple countably complete system of
\cite[Definitions~2.1--2.3]{Sw}. In the transitive collapse
of \(M\) its tree is the actual tree below \(\delta\).
A hereditarily countable parameter gives a countable set \(B\)
of branches cofinal in that tree and countably many triples
\((r,\Gamma,H)\). Here \(r\) is a collapsed condition,
\(\Gamma\) one of its promises and \(H\) a set of finite labelled
tuples on distinct branches in \(B\) projecting to a member of
\(\Gamma(\gamma)\) at every level from its start to the cut,
excluding the cut. Require all these projections to be defined.
For this parameter take the generic filters over the collapse
containing the starting condition for which rational values
on \(B\) exist strictly above all the filter values on their
branches and fulfilling each listed \(H\) with \(r\) in the
filter, using finite avoidance on \(B\). Malformed parameters
impose no additional test. This prescription is definable over
\(H(\omega_1)\) from the collapse and the parameter, since all
its objects, including the proposed filter and top values,
are hereditarily countable.

For countably many parameters use the union of the branch sets,
identifying equal branches. Build one generic as in the
single-model construction. Before a dense task separate any
finite list of distinct branches at a level below the cut.
The proof of Lemma~\ref{lem:meet}(i) uses only their projections
below the cut and thus also applies to branches without a node
at the cut. In particular a projected requirement fulfilled by
the current condition gives a tuple on the named branches avoiding
all previously valued branches. Avoid their finitely many projected
nodes first, then lift a tuple in the projection back to \(H\). Once a listed \(r\) enters the generated filter,
a condition in the sequence extends it. Its promise is active,
so projection and avoidance supply the required fresh tuples.
Dovetail all tasks. This gives nonempty countable intersections.

For the designated parameter take the actual branches reaching
\(A_\delta\) and all requirements at \(\delta\) of all promises
from all conditions in \(M\), represented on these branches.
This is countable and coherent. Every generic passing that test
has a lower bound in the original order. Use the uncollapsed
union below the cut, the supplied top values and the union of
the uncollapsed promises. Dense height requirements and the
listed top requirements give precisely the condition tests.
This proves completeness for the system.

\headerline{Isomorphic models}
We use the \(\aleph_2\) proper isomorphism condition in
\cite[Definition~2.12]{MS}. For an isomorphism \(h:M\to N\)
in that definition, the cuts agree and \(h\) fixes
the hereditarily countable objects of \(M\). In particular
it fixes the countable function and height of each condition,
since the tree tag is fixed and the node labels are countable
ordinals. Promises may move. Build the descending sequence in
\(M\), taking its images simultaneously in \(N\), and fulfill
at the common cut the top requirements of \emph{both} sets
of promises. Projections of the copied promises are fulfilled
by the same functions. Dense tasks on the first side suffice
because their images meet the corresponding dense sets in \(N\).
The union with both sets of promises gives a common master below
the starting condition and its image. For each \(r\in M\) the
dense decision by extension or incompatibility with \(r\)
was met. The master thus extends both \(r,h(r)\) or is
incompatible with both, giving the required synchronization
also for all stronger conditions.

\subsection{The countable-support iteration}

\begin{proof}[Proof of Theorem~\ref{thm:ad}(ii)]
In \(W\) let \(\lambda=2^\kappa=\aleph_2\) and use the same
ground data as in (i). Iterate for \(\lambda\) stages with
countable support. At the scheduled stage use the preceding
specialization if the named tree is normal Aronszajn of our kind
and remains Aronszajn after each protected product. Otherwise
use the trivial order. These choices are evaluated in the
current extension. We use the following general iteration results.
\begin{enumerate}
\item The proper iteration theorem gives properness. The tower
and completeness arguments give no new reals by Shelah's
iteration theorem \cite[Ch.~V, Theorem~7.1]{Shelah}, in the
form \cite[Theorem~2.5]{Sw}.
\item Under \(\CH\) the proper isomorphism condition gives the
\(\aleph_2\)-chain condition at length \(\omega_2\)
\cite[Ch.~VIII, \S2]{Shelah}, as applied immediately before
\cite[Definition~2.12]{MS}. Apply also to prefixes by padding
with trivial forcing. Inductively the earlier prefixes preserve
\(\aleph_2\) and \(\CH\), as required.
\item Preservation of a fixed Suslin tree at the successor
steps of a proper countable-support iteration gives preservation
at limits \cite[Theorem~3.1]{AbSh}, \cite[Theorem~2.2]{Kr}.
Apply this separately to each protected product, reindexing
the levels above the roots in order.
\end{enumerate}

It remains to check the size of the iteration and the schedule. Inductively at density
\(\le\lambda\), nice names for subsets of \(\kappa\) number at
most \(\lambda^\kappa=\lambda\), since the deciding antichains
have size at most \(\kappa\). Thus \(2^\kappa=\lambda\) there,
and the next order has size at most \(\lambda\). Take a name
for an enumeration by \(\lambda\). For each coordinate allow
names mixing its entries on maximal antichains from the preceding
dense presentation. There are at most \(\lambda\) such names.
Any coordinate name can be replaced by one of them by deciding
an index on an antichain below the preceding condition and
filling in a default elsewhere. Replace coordinates in increasing
order on the countable support. Equivalent preceding restrictions
give mutual extension at the next coordinate and the limit
comparison is coordinatewise. This avoids trying to decide
countably many indices at once. There are at most
\(\lambda^\omega=\lambda\) conditions in the presentation.
One may pad to size \(\lambda\) by a factor with a strongest
point.

As in (i), every tree code is seen in a bounded prefix, since
at most \(\kappa\) countable supports occur. Reserve later slots
for all prefix names. A final Suslin tree could not have been
specialized, so the same argument at its scheduled stage gives
a club embedding. The ground certificate survives and all readings
agree. Properness preserves \(\kappa\) and ground stationary
sets. Indeed for a club name choose a countable model with cut
in the stationary set and a master forcing points of the club
cofinal below the cut. Closedness puts the cut in the club.
The chain condition preserves cardinals from \(\aleph_2\) up.
The name count keeps \(2^\kappa=\lambda\), and there are no new
reals. Lemma~\ref{lem:markers} gives both families. The closed
copy assertion follows next.
\end{proof}

\section{Closed copies, projections and large cardinals}\label{sec:consequences}

\subsection{Two consequences of retaining the reals}

In the proper extension every binary string of countable length
is in \(W\), by coding along a ground enumeration of its length.
Thus \(e\) is still onto. Identify subsets of \(\kappa\) with
their characteristic functions and give \({}^\kappa2\) the
bounded topology, whose basic neighborhoods prescribe an initial
segment of length below \(\kappa\).

\begin{proposition}\label{prop:closed}
In the extension of Theorem~\ref{thm:ad}(ii) the first family
contains a closed subspace homeomorphic to \({}^\kappa 2\).
\end{proposition}
\begin{proof}
Use \(C_0\) and arbitrary \(b\), fixing all unused coordinates
of \(z\) to zero, and send \(b\) to \(M(z)\). To decide countably
many output bits one needs only the corresponding rows and their
countable prefixes, hence a bounded part of the input. For inverse
continuity at an image point, the actual markers of the required
rows form a bounded set of positions.

If \(A\) is in the closure, reconstruct the rows by induction.
An entire row need not be bounded, so one cannot demand agreement
on the whole row in a single neighborhood.
Once earlier markers are in \(A\), any image point agreeing
there has the same prefix. This prefix has an index, so there
are only two possible next markers. All previous markers together
with these two positions form a bounded test. Thus exactly one
of the two belongs to \(A\), with the forced bit wherever a
coordinate is fixed. Every other marker in that row is excluded
by testing it together with the chosen one. Positions outside
the range are excluded one at a time. This gives an actual
preimage, proving closedness.
\end{proof}

\begin{proposition}\label{prop:proj}
In the same extension let \(R(b,h,\kappa)\) be any \(\Pi_1\)
formula. There is a \(\Pi_1(\kappa)\) almost disjoint family
with a uniformly readable coordinate whose range is
\[
       \{b\subseteq\kappa:\exists h\subseteq\kappa\ R(b,h,\kappa)\}.
\]
Each nonempty fiber has size \(2^\kappa\).
\end{proposition}
\begin{proof}
Inside the first family use the bits of \(z\) at
\([\xi,j]\) for \(j=0,1,2,3\) as the certificate, \(b,h\)
and a free string. Impose \(R\) on the decoded sets. More
precisely universally present two proposed subsets \(b',h'\)
and the universal variables of \(R\). Whenever the subsets
agree pointwise with the indicated bits, require the bounded
matrix of \(R\) on them. Keep the original membership test
as a separate conjunct. This substitution handles even atoms
with a decoded set on the left of membership. The actual
decoded sets exist by separation. Conversely for each witness
\(h\) use \(C_0\) and vary the free string. All prefixes have
indices and the markers recover every bit.
\end{proof}

Both arguments use the first family, before the stationarity test.
We make no closed-copy claim for the second family, and the
projection gives no rule for selecting a witness in each fiber.

\subsection{Preparation and preservation}

We finish the large-cardinal assertion in Theorem~\ref{thm:ad}.
Starting from an arbitrary ground, arrange \(\CH\) by the countably
closed collapse of the old continuum to \(\omega_1\) if necessary.
For the proper version use also the \(<\omega_2\)-closed collapse
of the current \(2^{\aleph_1}\) to \(\omega_2\), recomputed after
the first step. It adds no subsets of \(\omega_1\). To obtain
diamond force by end extension of countable initial sequences
of guesses, allowing any subset of \(\alpha\) at position
\(\alpha\). This order is countably closed and has size
\(\aleph_1\) under \(\CH\), preserving the indicated arithmetic
by the name count. For a subset name and a club name successively
force club points above the previous lengths and points, decide
the subset up to the current length and extend the length beyond
the point. After \(\omega\) rounds the supremum of lengths
is forced into the club. Append the decided initial segment
there. Starting arbitrarily high proves the guessing assertion.

Each step including the final coding has size below every
inaccessible \(\Delta\) of the original ground. Indeed small
forcing preserves regularity there and the strong limit property
by bounding subset names at every smaller ordinal. For finitely
many stages bound the names for the sizes by deciding antichains
and take presentations on bounded ordinals. Deciding indices
one stage at a time gives a dense presentation of the composite
of size \(<\Delta\). The preparation may collapse small cardinals.
Both coding orders preserve all cardinals of their respective
prepared grounds.

For a Woodin cardinal apply small-forcing preservation
\cite[Corollary]{HW}. For a measurable or supercompact \(\theta\)
present the forcing on an ordinal below \(\theta\), so it is
fixed pointwise by the corresponding ground ultrapower
\(j:V\to M\). A generic \(G\) over \(V\) is generic over \(M\)
and \(j\) lifts by \(\dot x_G\mapsto j(\dot x)_G\).
At a measurable derive the measure from the seed \(\theta\).
For supercompactness take, for each final cardinal
\(\rho\ge\theta\), a ground \(\rho\)-supercompactness embedding
with \(j(\theta)>\rho\). The seed \(j[\rho]\) remains in the
target, of order type \(\rho<j(\theta)\), and yields a normal
fine measure on the final \(\pow_\theta(\rho)\). The measures
are sets by using a ground set of names for the relevant subsets
and the original set ultrapower. These arguments apply at each
of the indicated cardinals to the same small forcing.

Thus the two models exhibit the same definability separation
with different values of the continuum. The input common to
the size proofs is a preserved set of correct ground guesses
for each old string. The stronger conclusion about arbitrary
new strings uses the separate no-new-reals argument.

\section{Verification in Lean}\label{sec:lean}

We used Lean~4.36.0, mathlib and an adaptation of the
\href{https://github.com/ianklatzco/flypitch/tree/ad649f89e9f3107b7e2ea97a58b2eafdfc80b815/flypitch4}{Lean~4 port}
of Flypitch~\cite{HanDoorn}. The verification of Theorem~\ref{thm:main}
is complete in its semantic and Boolean-valued formulation.
The proofs above are ordinary set-theoretic arguments. In Lean the
two main questions are what follows from satisfaction in the
membership structure on hereditary sets, and what has Boolean
value one for a specified forcing. We identify the hypotheses of
these results below. An axiom audit of a conditional theorem
cannot establish its hypotheses.

\subsection{One sentence for both parts of Theorem~\ref{thm:main}}

The arguments of \href{https://github.com/SerafimBatzoglou/continuum-coding/blob/ddf3471b53b88560989629cc37bd0b21e9f6662e/TheoremA.lean#L18}{\texttt{TheoremA.verified}}
are a natural number \(n\) and a proof of \(3\le n\).
The program \texttt{Executable.generate} takes these same two arguments.
It returns a sentence with \(2n+8\) universal variables, nine existential
variables and a bounded matrix. The atomic formulas compare variables
by membership or equality. In particular the construction supplies no
set or ordinal constant. At \(n=3\) the blocks have lengths 14 and 9.

For precision, the six separately displayed challenges in
Section~\ref{sec:logic} share variables in the program. Beside
the \(m+1\) ordinals and \(m\) lists, take a collection for
\eqref{eq:L}, the seven variables \(b,X,d,w,Y,e,u\) of
\eqref{eq:U} and a club candidate. Reuse \(b\) in \eqref{eq:T}
and \(X\) in \eqref{eq:S}. Test \eqref{eq:pos} and \eqref{eq:neg}
on the first quadruple, conditional on its bit. The replies
are the escape, a fresh real, two triples and a club.
This sharing leaves the conditions unchanged because each
individual challenge still ranges over all its inputs and
its witnesses have separate slots.

\headerline{Ordinary satisfaction}
In the first conjunct, satisfaction is evaluated on the membership
structure of sets of hereditary size less than \(\aleph_n\).
The lemma \texttt{TheoremA.actualH} identifies this evaluation with
relativization to a single transitive set. The conclusion gives
\(2^{\aleph_j}=\aleph_n\) for every \(j<n\).

\headerline{Boolean truth}
The second conjunct constructs a nonempty forcing preorder. Write \(B\)
for its complete Boolean algebra of regular open sets. In the universe
of \(B\)-valued names the proof gives
\[
 \bigl\Vert H(\omega_n)\models\sigma_n\bigr\Vert_B=1,
 \qquad
 \bigl\Vert 2^{\aleph_j}=\aleph_n\bigr\Vert_B=1\quad(j<n).
\]
The occurrence of \(\sigma_n\) here is the very same output of the
program as in the first conjunct. The ordinal levels, the hereditary
domain and the power sets in these equations are internal to one Boolean
model. Thus the preliminary collapses do not require us to identify
ground cardinals with the cardinals at the same indices in that model.
The theorem \texttt{TheoremA.explicitModel} includes \(0_B<1_B\)
and truth of every axiom of Flypitch's \(\ZFC\) at value one.
The specialization \texttt{TheoremA.question53} answers
Asper\'o and Schindler~\cite[Question~5.3]{AS} with no hypotheses.

\subsection{Four proofs for the forcing argument}

In \href{https://hexagonmath.org/2612.07785v1}{version~1},
\texttt{Raised.generated} took four further arguments. The proof supplies
all four. For Cantor--Bernstein on names a least fixed point selects
the part on which to use the forward injection. Mixing gives a single
name from the two choices. For Mostowski collapse, failure of induction
would give a name for a descending sequence. Local representations of
predecessors by membership agree on overlaps and hence assemble into
the unique collapse.

The two remaining proofs concern the quotient over an intermediate
model. For preservation of cardinals we use regularity at the chain
condition threshold. Above it, an enumeration of possible images pulls
a putative small surjection back to the intermediate order. For club
containment, bounds on the possible first points of a named club give
a club in the intermediate model contained in it. See
\cite[Chapters 3, 6 and 15]{Jech} and \cite[Theorem 1.13(a)]{JechStat}.

\subsection{A consistency consequence}

Let \(T_n\) consist of Flypitch's \(\ZFC\), the sentence \(\sigma_n\)
relativized to \(H(\omega_n)\), and the \(n\) power equalities above.
The proof of \texttt{TheoremA.jointModel} puts all of \(T_n\) at value
one. By Boolean soundness,
\href{https://github.com/SerafimBatzoglou/continuum-coding/blob/ddf3471b53b88560989629cc37bd0b21e9f6662e/TheoremAConsistency.lean#L30}{\texttt{TheoremA.consistent}}
excludes a derivation of contradiction from \(T_n\) in the Flypitch
calculus. This proof takes place in Lean's metatheory.

\subsection{The other finite results}

\noindent\textbf{Theorem~\ref{thm:prescribe}.}
The proof of \texttt{Prescribe.localized\_prescription} treats both
directions of the coding test. It allows names for the iteration length
and the subsequent choices. The chain condition is required of the
quotient where the given length is selected. The field
\texttt{Prescribed.sets} gives the equality in~\eqref{eq:target}
for arbitrary names for the hereditary height in the stated range.

\headerline{Theorem~\ref{thm:good} and its applications}
The theorem \texttt{Unified.consequences} derives the two good
well-orders and the definitions of the ideal from satisfaction.
In particular the test for a proper initial segment ranges over all sets.
The proof of \texttt{Raised.force\_all} puts the sentence, the orders,
the ideal and the conditional preservation assertion on one forcing order.
Finally, \texttt{Relative.reduction} gives the Boolean model
used for the consistency argument of Section~\ref{sec:large}.

\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.23}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Result & Remaining background results\\
\midrule
Theorem~\ref{thm:main} and consistency of \(T_n\) & None\\
Theorem~\ref{thm:prescribe} under \(\CH\) & \texttt{Fact3}\\
Theorem~\ref{thm:good} from satisfaction & None\\
Preservation of a supercompact & \texttt{Fact3}, \texttt{Inamdar23}, \texttt{Inamdar29}\\
Supercompact clause of \texttt{Relative.reduction} & \texttt{Inamdar23}, \texttt{InamdarClosed}\\
Cardinal preservation over \(L\) & \texttt{Fact3}, \texttt{GCH}\\
Club arguments in the prepared model & \texttt{Jech113a}\\
\bottomrule
\end{tabular*}
\caption{Additional background results after supplying the four proofs.
The hypotheses of the mathematical statements themselves are understood.}
\label{tab:scope}
\end{table}

In Table~\ref{tab:scope}, \texttt{Fact3} combines the preservation rules
for chain conditions and closure. The ground-model club theorem
\texttt{Jech113a} is separate from its quotient form proved above.
The construction over \(L\) uses \(\mathsf{GCH}\)~\cite[Chapter 13]{Jech}.
The three remaining inputs concern inaccessibility of a supercompact
and small-forcing preservation in two forms, one for measures and one
for the closed sentence~\cite[Lemmas 23--24 and Theorem 29]{Inamdar}.
Lean checks the required size bound for our forcing.

\subsection{The singular and almost disjoint results}

\headerline{Theorem~\ref{thm:singular}}
The result \href{https://github.com/SerafimBatzoglou/continuum-coding/blob/ddf3471b53b88560989629cc37bd0b21e9f6662e/Singular/SingularRelease.lean#L50}{\texttt{Singular.Signal.Release.joint}} uses one
\texttt{Sentence.sigma} in the ordinary implication, the
construction with collapses and the preserving criterion under
\(\CH\). The existential version binds the syntax before the
ground hypotheses. The checked orders include nontriviality,
Boolean \(\ZFC\), identification of the hereditary domain,
truth of the relativized sentence and both power comparisons
at the finite stages and the limit. The unrestricted construction
uses the three adjustments at the end of
Section~\ref{sec:singular}, allowing the labels to be names
for diagrams of surjections. It verifies the adjusted successor
levels on this same order. No tree-existence or constructibility
hypothesis enters this result.

In Section~\ref{sec:singular} a witness includes the signed
code of \(U\). The compiled graph asks only for the signed tests
it reads, using nested pair ranks and a tag separating edges from
labels. The construction settles each test. In the converse direction
totality, coverage and agreement give the enumeration without
identifying the presentations on arbitrary structures.
\texttt{Release.necessary} uses the preservation and power fields
of a forcing witness. Section~\ref{sec:singular} argues directly
from old subsets in any preserving extension satisfying the sentence.

\headerline{Theorems~\ref{thm:tau} and~\ref{thm:uniform}}
The statements \href{https://github.com/SerafimBatzoglou/continuum-coding/blob/ddf3471b53b88560989629cc37bd0b21e9f6662e/Singular/SingularMain.lean#L48}{\texttt{SingularHeight.main}} and
\href{https://github.com/SerafimBatzoglou/continuum-coding/blob/ddf3471b53b88560989629cc37bd0b21e9f6662e/Singular/SingularUniform.lean#L71}{\texttt{Wide.BooleanOrders.uniform}}, in the namespace
\texttt{Singular}, use the evaluator \eqref{eq:eval}, including
the clauses recovering projected conditions. They verify both well-orders in ordinary
and Boolean semantics. The
first fixes \texttt{SingularHeight.tau}. In the second,
\texttt{Wide.Param.phi} has an actual parameter. Its ordinary
implication ranges over all infinite cardinals. The forcing
assertion fixes a singular cardinal of countable cofinality
before choosing a scale above the given small forcing.

The forcing parts take the single-tree hypothesis
\texttt{Published} at the odd finite widths for
Theorem~\ref{thm:tau}, and at every uncountable successor width
below \(K\) for Theorem~\ref{thm:uniform}. This is the intermediate
tree in the proof cited in Section~\ref{sec:forest}. Lean derives
the forest properties, including the test with two incompatible
cones.
Identifying the empty-predicate class with \(L\) uses the
inner-model criterion and minimality in \cite[Chapter~13]{Jech}. The local form uses pairing of infinite ordinals
and well-founded recursion in the inner model. The relative
results use projections and quotient orders.
\href{https://github.com/SerafimBatzoglou/continuum-coding/blob/ddf3471b53b88560989629cc37bd0b21e9f6662e/Singular/SingularCohenResult.lean#L71}{\texttt{Factors.cohenIntermediate}} treats closed Boolean
subalgebras of the Cohen algebra. The identification of an
arbitrary intermediate ZFC model with such an extension is
external~\cite[Fact~11]{FHR}. For
the measurable obstruction the inner-model and sharp consequences
in Section~\ref{sec:bounds} are inputs. Survival of higher
measurables is a separate Boolean result.

\headerline{Theorem~\ref{thm:ad}}
\href{https://github.com/SerafimBatzoglou/continuum-coding/blob/ddf3471b53b88560989629cc37bd0b21e9f6662e/OmegaAD/Answer.lean#L37}{\texttt{OmegaAD.answer}} gives the ordinary interpretation of
the two formulas with six universal auxiliary sets, the preparation
in steps and two forcing conclusions. Both assume
\href{https://github.com/SerafimBatzoglou/continuum-coding/blob/ddf3471b53b88560989629cc37bd0b21e9f6662e/OmegaAD/PatternInput.lean#L27}{\texttt{Tail.AS22}} and \href{https://github.com/SerafimBatzoglou/continuum-coding/blob/ddf3471b53b88560989629cc37bd0b21e9f6662e/OmegaAD/Least.lean#L13}{\texttt{Tree.AS61}}. The first asks for the
pattern on strict tails above the tree indices, with splitting
and distinct limit histories (Lemma~\ref{lem:pattern}). The second
compares a target tree name with a product forcing a branch,
minimal in the number of tagged roots even under strengthening.
Apply Lemma~\ref{lem:copy} in the intermediate model within the
given support. Any smaller counterexample can be named below a
strengthening deciding the finite roots. The forcing theorem then
supplies a name for the club map.

The \href{https://github.com/SerafimBatzoglou/continuum-coding/blob/ddf3471b53b88560989629cc37bd0b21e9f6662e/OmegaAD/Ccc.lean#L31}{ccc result} needs no countable-support iteration hypothesis.
For the proper forcing, \texttt{Spec.local\_step} checks the
specialization, tower, completeness, isomorphism and
tree-preservation arguments for the stated model data.
Interpreting countable traces as elementary submodels and the
local predicate on their collapses over \(H(\omega_1)\) is part
of the mathematical argument.
The four general iteration conclusions used in
Section~\ref{sec:proper} are the explicit hypotheses of
\href{https://github.com/SerafimBatzoglou/continuum-coding/blob/ddf3471b53b88560989629cc37bd0b21e9f6662e/OmegaAD/CSTheorems.lean#L15}{\texttt{CS.Preservation}}. The closed copy and the projection
with full nonempty fibers are included in the second result.

The presentations in Lean combine the finite maps with free
coordinates for the added reals, and use a countable partial
function presentation for guessing. In both formal constructions
the active case is a normal Suslin target with no protected
copy available below the condition. This suffices because a final
Suslin tree was Suslin at its scheduled stage. At block zero a
constant presentation gives the empty strict comparison relation
of Section~\ref{sec:ad}. Agreement of the
dictionary is proved for arbitrary passing names. The measurable
lift is checked on Boolean subsets. Supercompact preservation
uses the normal fine measure inputs of Table~\ref{tab:scope}.
For Woodin cardinals the checked size bounds permit the
external application of~\cite{HW}. The successive interpretations
of the preparation and coding results use the forcing theorem.

The audits cover 24,995 declarations for
\texttt{SingularRelease}, 35,124 for \texttt{OmegaAD.Answer} and
32,999 for \texttt{OmegaAD.Ccc}. The three counts overlap one another
and the count for the finite development. The checks establish the stated
implications. The tree and iteration hypotheses require separate
justification.

\subsection{Interpretation and checks}

We use the forcing theorem externally to read Boolean value one as
truth in a generic extension~\cite[Chapter 14]{Jech}. The usual
relative-consistency inference in Section~\ref{sec:large} also uses
external metatheory. A proof in the ground theory of a nontrivial
Boolean model of the target theory transfers consistency. The
separate proof for \(T_n\) above uses Lean as the ambient theory.
These semantic results do not constitute formal derivations of
the theorems inside object \(\ZFC\), or a proof by \(\ZFC\) of its
own consistency.

\headerline{Lean sources and checks}
\href{https://github.com/SerafimBatzoglou/continuum-coding/tree/ddf3471b53b88560989629cc37bd0b21e9f6662e}{\texttt{SerafimBatzoglou/continuum-coding} at \texttt{ddf3471b53b8}}
contains the proofs, a \href{https://github.com/SerafimBatzoglou/continuum-coding/blob/ddf3471b53b88560989629cc37bd0b21e9f6662e/VERIFICATION.md}{guide to the finite results},
a \href{https://github.com/SerafimBatzoglou/continuum-coding/blob/ddf3471b53b88560989629cc37bd0b21e9f6662e/SUPPLEMENT.md}{guide to Theorems~\ref*{thm:singular}--\ref*{thm:ad}}
and the \href{https://github.com/SerafimBatzoglou/continuum-coding/blob/ddf3471b53b88560989629cc37bd0b21e9f6662e/REPLAY.txt}{replay record}. The finite audit covers
19,383 declarations in 918 modules, including 18,476 in the 842
modules of Theorem~\ref{thm:main} and its imports.
The audits found only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. All six roots passed fresh kernel replay
after a clean build.

\headerline{Contributions}
Serafim Batzoglou selected the problem, directed the investigation and
requested the formalization. OpenAI Codex, including GPT~6.3 Astra for the
finite development, assisted with the literature search, developed
the arguments, wrote the Lean proofs and drafted the manuscript.
Independent human verification of the proofs
is not claimed.

\end{document}